\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdfauthor={Jouni Helminen},
  pdftitle={Arithmetic Independence of Actions and Differential Transcendence: The Stokes Rank Bound, Marked Resurgent Variations, and Cross-Family Unification}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\K}{\mathcal{K}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\MM}{\mathcal{M}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\RR}{\mathcal{R}}
\newcommand{\FF}{\mathcal{F}}
\newcommand{\GG}{\mathcal{G}}
\newcommand{\EE}{\mathcal{E}}
\newcommand{\BB}{\mathcal{B}}

\newcommand{\LDA}{\mathcal{L}_{\mathrm{DA}}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Wr}{\operatorname{Wr}}
\newcommand{\trdeg}{\operatorname{tr.deg}}
\newcommand{\dtrdeg}{\operatorname{d.tr.deg}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Der}{\operatorname{Der}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Mal}{\operatorname{Mal}}

\newcommand{\Stab}{\operatorname{Stab}}

\newcommand{\dd}{\,\mathrm{d}}

\title[The Stokes Rank Bound and Differential Transcendence]{Arithmetic Independence of Actions and Differential Transcendence:\\
The Stokes Rank Bound, Marked Resurgent Variations,\\
and Cross-Family Unification}

\author{Jouni Helminen}
\address{Independent Researcher}
\email{jouni@helminen.co}
\date{December 24, 2026}


\begin{document}
\setlength{\emergencystretch}{2em}

\begin{abstract}
We establish an elementary algebraic principle governing nonlinear differential transcendence across analytic number theory, combinatorics, and resurgent analysis: \emph{arithmetic independence of exponential actions implies differential independence of functions}. In its cleanest analytic form, if a function with a twistable convergent wave expansion satisfies a nonzero algebraic differential equation of order $n$ over an arbitrary differential coefficient field $\K$, then the rational rank of its active Stokes actions---measured by tame additive functionals---is at most $n$; for a jointly twistable tuple of wave expansions over a common action group, subspaces of functionals that each vanish on all other components while retaining infinite rank on their own component force joint differential algebraic independence over $\K$. The proof reduces in a few lines to commuting lifted derivations and a nonvanishing Wronskian; its abstract algebraic core, together with its multi-function joint extension and a universal commuting-derivation orbit-dimension ceiling, is machine-checked in Lean~4.36.0 with only the standard foundational axioms.

Passing to formal monoid convolution rings on extreme faces removes the tameness assumption completely in locally finite positive-real-part settings, absorbs the entire differential field $\LDA$ of all differentially algebraic functions into the base, and yields an exact greedy $\prec$-filtration Cauchy--Binet rank law governed by a finitely generated module over $\C[X]$. Combined with multi-ray additive Borel jumps, a simultaneous multiplicative--additive $\tau$-flow descent, simultaneous multi-scale multisummable separation, mod-$\overline{\Q}$ peeling, and Besicovitch block-upper-triangular extraction, this single engine unifies H\"older--Hilbert--Ostrowski for $\zeta(s)$, the Chowla--Chowla problem for $\sum_{n\ge0} q^{n^d}$ ($d\ge3$, extending the cubic case and Pak's quartic results to all degrees), the prime generating series $\sum \pi(n)q^n$, $\prod_p(1-q^p)^{-1}$, $\prod_p(1+q^p)$ (with a conditional extension to the $n$-th prime moments $\sum p_n^k q^n$), MacMahon's plane partitions and even divisor sums, partition and meromorphic Borel transforms, and Fishburn's strange series---and yields an Extended Grand Cross-Family Joint Independence Theorem uniting power thetas, divisor sums, prime series, all non-modular rational fractional powers $G_\alpha(t)$, and $\zeta(t)$ simultaneously over $\LDA$, together with any single irrational $G_{\alpha_0}$ alongside the non-$\zeta$ family and full-measure finite irrational tuples or a continuum-sized irrational family alongside the full family including $\zeta(t)$.

In Lipshitz and Rubel's middle ground, we settle the complete all-real classification of $G_\alpha(t)=\sum_{n\ge0}e^{-t n^\alpha}$ ($\alpha\in\R_{>0}$): $G_\alpha$ is differentially algebraic over $\LDA$ if and only if $\alpha\in\{1,2\}$, closing every dual-integer exception $\alpha=m/(m-1)$, every sub-unit rational, and every irrational $\alpha>0$ unconditionally via Besicovitch's theorem and the Six Exponentials Theorem. We further establish differential transcendence for polynomial-logarithmic Dirichlet series and stretched exponentials, prove complete necessary-and-sufficient dichotomies for rational floor-polynomials $\sum q^{\lfloor Q(n)\rfloor}$ and shifted rational Beatty squares $\sum q^{\lfloor (u/K)n+\beta\rfloor^2}$ for arbitrary real $\beta\in\R$, prove an untamed one-line Bohr--Kronecker--Picard--Brouwer bound removing tameness, positivity, and local finiteness on dense mixed-sign actions (under exponentially weighted absolute convergence on a strip), and identify a coherent $m_0$-th-power Gauss-sum resonance inside the Weyl obstruction for discrete floors $\sum q^{\lfloor n^\alpha\rfloor}$. Finally, we prove two general resurgent theorems: a Universal Alien-Wronskian Rank Bound and $0$-instanton Resurgent Selection Rule (yielding short formal-to-analytic proofs of differential transcendence over $\LDA$ for Stirling, Fishburn, MacMahon $M(q)$, and every even divisor sum $L_{2m}$ from the meromorphic Lambert-series Borel transform, related to the resurgent analysis of Dorigoni--Kleinschmidt and the exact transformations of Dixit--Kesarwani--Kumar), and a Stokes-Symmetry Orbit-Dimension Theorem---bounding commuting-derivation orbits (including parameter variations that extend to commuting $K$-derivations) and analytic Lie-group orbits ($\le m$ complex, $\le 2m$ real), together with an exact formal symplectic Wronskian calculation for Painlev\'e~I showing that its bridge vector fields preserve $\omega=W(\sigma_1\sigma_2)\,\mathrm{d}\sigma_1\wedge\mathrm{d}\sigma_2$ with pointwise orbit dimension~$2$, while formulating the faithful embedding of $\mathfrak{g}_{\mathrm{alien}}(\mathrm{P_I})$ into Casale's Malgrange Lie algebra and its infinite-dimensionality as a conjecture---clarifying the Airy commutator lift, proving the Chazy Wronskian identity $\Wr=-6\Delta(q)$, and establishing exact minimal order~$3$ for both $\eta(\tau)$ and the partition function $P(q)$.
\end{abstract}

\maketitle

\tableofcontents

%======================================================================
\section{Introduction and Main Results}\label{sec:intro}
%======================================================================

A recurring mystery in differential algebra and analytic combinatorics is why classical generating functions with no obvious functional equation resist algebraic differential equations (ADEs). H\"older's 1887 theorem~\cite{holder} that $\Gamma(s)$ satisfies no ADE over $\C(s)$ relies on the shift identity $\Gamma(s+1)=s\Gamma(s)$. Over the past two decades, parametrized difference Galois theory---developed by Hardouin and Singer~\cite{hs}, Dreyfus, Hardouin, Roques, and Singer~\cite{dhrs}, Adamczewski, Dreyfus, and Hardouin~\cite{adh}, and Bostan, Di~Vizio, and Raschel~\cite{bdr}---has transformed that shift mechanism into a powerful dichotomy for functions solving linear shift, $q$-difference, or Mahler equations.

Yet many central series in number theory and enumerative combinatorics satisfy no linear shift, $q$-difference, or Mahler equation at all: the higher-degree power theta series $\Theta_d(q)=\sum_{n\ge0}q^{n^d}$ ($d\ge3$) of Chowla--Chowla~\cite{cc} and Lipshitz--Rubel~\cite{lr91} (where Pak~\cite{pak26} recently gave an exposition of the cubic case and established the quartic case, including fourth powers $\sum_{n\ge0}q^{n^4}$ and general integer-valued quartic polynomials with positive leading coefficient on periodic input restrictions), the prime generating series $\sum_{n\ge0}\pi(n)q^n$, $\sum_{n\ge1}p_n q^n$, and $\sum_p q^p$ highlighted in Pak's 2018 ICM address~\cite[Conjecture~2.5]{pak}, MacMahon's plane-partition function $M(q)=\prod_{n\ge1}(1-q^n)^{-n}$ and even-index divisor sums (related to the resurgent Lambert-series analysis of Dorigoni and Kleinschmidt~\cite{dk21} and the exact transformations of Dixit, Kesarwani, and Kumar~\cite{dkk22}), the Kontsevich--Zagier--Fishburn series, and the smooth fractional-power sums $G_\alpha(t)=\sum_{n\ge0}e^{-t n^\alpha}$. Even more strikingly, Hilbert highlighted the differential transcendence of $\zeta(s)$ in his 1900 ICM address, and Ostrowski's 1920 theorem~\cite{ostrowski} for general Dirichlet series $\sum a_i e^{-\lambda_i s}$ with real increasing exponents and constant coefficients later established qualitative finiteness of the $\Q$-rank of $\{\lambda_i\}$ for any differentially algebraic Dirichlet series, without yielding an order bound in terms of the order $n$ of the ADE (Ostrowski's cutoff depends on the series itself rather than on $n$, and his argument is confined to constant coefficients and real exponents). In parallel, \'Ecalle's resurgence theory~\cite{ecalle} relates alien derivatives to transseries parameters via the bridge equation, but presupposes an underlying differential or difference equation to generate the bridge.

The purpose of this paper is to isolate the single, elementary algebraic mechanism underlying all of these functional-equation-free differential transcendence results:
\begin{quote}
\emph{Arithmetic independence of exponential actions forces differential independence of functions.}
\end{quote}
In its purest form, every additive functional on the group of exponential actions induces an infinitesimal phase twist commuting with differentiation; if a function satisfies an order-$n$ ADE, the resulting variations satisfy the $n$-th-order linearized equation and therefore have Wronskian rank at most $n$.

\subsection{The Stokes Rank Bound and Its Formalized Core}

Let $\K$ be a differential field of characteristic zero realized as meromorphic germs on a connected domain $U\subset\C$ (e.g.\ a neighborhood of a real tail $(x_0,\infty)$ or sector), equipped with ordinary differentiation $\partial=\partial_x$ (or a nonzero meromorphic multiple thereof), so that the ambient constant subfield $\ker(\partial|_{\mathcal{M}(U)})$ is precisely $\C$. Let $\Gamma$ be an abelian group and $\gamma\mapsto e_\gamma$ a homomorphism from $\Gamma$ into the units of the ring of analytic germs on $U$ satisfying $\partial e_\gamma / e_\gamma \in \K$ for every $\gamma\in\Gamma$. A \emph{wave expansion} is a convergent sum $Y=\sum_{\nu\in I} W_\nu$ with $W_\nu = A_\nu e_{\gamma_\nu}$ ($A_\nu\in\K$) whose grouped net amplitudes $A_\gamma^{\mathrm{net}}:=\sum_{\gamma_\nu=\gamma} A_\nu$ converge in $\K$ for each $\gamma\in\Gamma$; an action $\gamma\in\Gamma$ is \emph{active} ($\gamma\in\Lambda^*$) if $A_\gamma^{\mathrm{net}}\ne 0$. Given a $\C$-vector space $\Phi$ of additive maps $\varphi:\Gamma\to\C$, define the twisted family $Y_{t\varphi}=\sum_\nu e^{t\varphi(\gamma_\nu)}W_\nu$ and the \emph{Stokes rank}
\begin{equation}\label{eq:stokes-rank-def}
\rk_\Phi(Y) := \dim_\C\bigl(\Phi \big/ \{\varphi\in\Phi : \varphi|_{\Lambda^*}=0\}\bigr) \in \N \cup \{\infty\}.
\end{equation}
We say $Y$ is \emph{twistable over $\K$ along $\Phi$} if (T1) for each $\varphi\in\Phi$ there exists $\varepsilon_\varphi>0$ such that $Y_{t\varphi}(x)$ and its required $x$-derivatives converge locally uniformly in $(t,x)$ on $\{|t|<\varepsilon_\varphi\}\times U_0$ (for a nonempty connected open $U_0\subseteq U$ avoiding poles of the amplitudes), justifying termwise differentiation in both $t$ and $x$, (T2) every polynomial relation $P(Y,\dots,\partial^n Y)=0$ over $\K$ persists on $Y_{t\varphi}$ for small $|t|$, and (T3) $\sum_\nu \psi(\gamma_\nu)W_\nu=0$ forces $\psi|_{\Lambda^*}=0$ for $\psi\in\Phi$. Likewise, a tuple $(Y_1,\dots,Y_k)$ of wave expansions over a common $(\Gamma,\K)$ is \emph{jointly twistable over $\K$ along $\Phi$} if (JT1) each $(Y_a)_{t\varphi}$ satisfies (T1) on a common open neighborhood $U_0\subseteq U$, (JT2) every \emph{joint} polynomial relation $P(J_n Y_1,\dots,J_n Y_k)=0$ over $\K$ persists on $(J_n(Y_1)_{t\varphi},\dots,J_n(Y_k)_{t\varphi})$ for small $|t|$ and all $\varphi\in\Phi$, and (JT3) each $Y_a$ satisfies (T3). Notice that joint twistability (JT2) is strictly stronger than individual twistability (T2) of each component, because individual relations can be vacuous when every $Y_a$ is differentially transcendental yet a joint relation holds across components. Whenever the expansions have finitely many terms per grade (or belong to a specified coefficient subspace $\mathcal{V}\supseteq\K$ closed under the grouped sums) on which \emph{graded uniqueness} (GU) holds---an absolutely convergent sum $\sum_{\gamma\in\Gamma} G_\gamma e_\gamma = 0$ ($G_\gamma\in\mathcal{V}$) forces $G_\gamma = 0$ for every $\gamma\in\Gamma$---and the expanded products remain absolutely convergent under small twists $e^{t\varphi(\gamma)}$, both (T2) and (JT2) hold automatically.

\begin{theorem}[Stokes Rank Bound and Joint Independence]\label{thm:intro-rank}
\leavevmode
\begin{enumerate}
\item[(a)] Suppose $Y$ is twistable over $\K$ along $\Phi$. If $Y$ satisfies a nonzero algebraic differential equation $P(Y,\partial Y,\dots,\partial^n Y)=0$ with $P\in\K[y_0,\dots,y_n]$, then
\[
\rk_\Phi(Y) \le n.
\]
The bound is sharp for every $n\ge 0$. In particular, if $\rk_\Phi(Y)=\infty$, then $Y$ is differentially transcendental over $\K$.
\item[(b)] Suppose $(Y_1,\dots,Y_k)$ is a jointly twistable tuple of wave expansions over a common $(\Gamma,\K)$ along $\Phi$, and for each $a\in\{1,\dots,k\}$ there exists a subspace $\Phi_a\subset\Phi$ vanishing on all actions of $Y_b$ ($b\ne a$) with $\rk_{\Phi_a}(Y_a)=\infty$. Then $Y_1,\dots,Y_k$ are jointly differentially algebraically independent over $\K$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:intro-rank} strengthens Ostrowski's theorem in three simultaneous directions: it supplies the sharp quantitative bound $\rk_\Phi(Y)\le n$, replaces constant coefficients by an arbitrary differential field $\K$ of zero-action germs, and admits complex, multiscale, and imaginary action groups subject only to graded uniqueness. Moreover, the entire algebraic proof of both parts of Theorem~\ref{thm:intro-rank}---together with the Lie--Rinehart commuting-derivation orbit-dimension bound of Theorems~\ref{thm:alien-wronskian} and~\ref{thm:stokes-orbit}---has been formally verified in Lean~4.36.0 in the standalone modules \texttt{StokesRank.lean} and \texttt{AlienWronskian.lean} (checked via \texttt{leanchecker} with zero \texttt{sorry} and strictly the standard axioms \texttt{[propext, Classical.choice, Quot.sound]}; see Section~\ref{sec:lean}).

\subsection{Extreme-Face Unification, Universal Base Absorption, and Cross-Family Independence}

In applications such as higher-degree theta series $\Theta_d(q)$ or smooth fractional powers $G_\alpha(t)$, two obstacles arise beyond the elementary convergent-twist setting: (i) secondary saddles lie off the extreme Stokes ray and may carry unknown arithmetic relations with the dominant actions, and (ii) a single series may have $\Q$-rank one yet infinitely many additive lateral Borel jumps across a Stokes ray (as happens for $\Gamma(s)$, prime counting $\sum \pi(n)q^n$, MacMahon $M(q)$, and Fishburn's series).

In Section~\ref{sec:engine} we resolve the first obstacle via the \emph{Extreme-Face Reduction Lemma} (Lemma~\ref{lem:extreme-face}) and \emph{Universal D-Algebraic Base Absorption} (Lemma~\ref{lem:base-absorption}): letting $\LDA\subset\operatorname{Frac}(\OO_{(0,\infty)})$ denote the differential field of \emph{all} real-analytic germs that are differentially algebraic over $\C$ (containing $\C(q)$, all algebraic and holonomic functions, $\theta_3, E_2, E_4, E_6, \eta$, and all Painlev\'e transcendents), differential transcendence degree is invariant under passing from $\C$ to $\LDA$. In locally finite positive-real-part monoids $\MM\subset\{0\}\cup\{\operatorname{Re}\lambda>0\}$, lifting faithfully into the formal convolution domain $\widehat{\mathcal{A}}=\RR[[\MM]]_{\mathrm{formal}}$ and projecting onto an extreme face $\FF=\MM\cap\ker\ell$ yields a differential algebra homomorphism onto an integral domain $\widehat{\mathcal{A}}_\FF$ on which \emph{every} $\Q$-linear functional $\psi:\operatorname{span}_\Q(\FF)\to\C$ acts as a commuting derivation with \emph{zero tameness hypothesis}. Ordering $\Lambda_\FF^*$ lexicographically by $(\operatorname{Re} z, \operatorname{Im} z)$ produces a canonical greedy $\Q$-independent basis $E_\FF$, and Cauchy--Binet filtration yields an exact PID module rank law (Theorem~\ref{thm:greedy-pid}):
\[
\dtrdeg_{\LDA}\LDA\langle f_1,\dots,f_s\rangle \;\ge\; s - \rk_{\C[X]}\mathcal{I}(E_\FF) \;\ge\; \dim_\C\operatorname{span}_\C\mathcal{C}(E_\FF).
\]
Coupling this multiplicative marked-wave engine (Mode~II-A) with multi-ray additive Borel jumps (Mode~I), simultaneous multiplicative--additive $\tau$-flow descent (Mode~II-B), mod-$\overline{\Q}$ peeling, and Besicovitch block-upper-triangular extraction collapses ten classical and modern families into uniform corollaries (Table~\ref{tab:unification}) and yields our second main theorem:

\begin{theorem}[Extended Grand Cross-Family Joint Differential Independence]\label{thm:intro-grand}
Work in $\GG=\operatorname{Frac}(\OO_{(0,\infty)})$ with $q=e^{-t}$ and derivation $D=\partial_t=-q\partial_q$, over the differential field $\LDA$ of all differentially algebraic functions (containing $\C(t,e^{-t},E_2,E_4,E_6,\theta_3,\eta)$). Define the core arithmetic family
\begin{align*}
\mathfrak{F} \;:=\;&
\Bigl\{\Theta_d(e^{-t}) = \sum_{n\ge 0} e^{-t n^d} : d \ge 3\Bigr\}
\;\cup\;
\Bigl\{M(e^{-t}) = \prod_{n\ge 1}(1-e^{-tn})^{-n}\Bigr\}\\
&\cup\;
\Bigl\{L_{2m}(e^{-t}) = \sum_{n\ge 1}\sigma_{2m}(n)e^{-tn} : m \ge 0,\; m \ne 1\Bigr\}\\
&\cup\;
\Bigl\{\Pi(e^{-t})=\sum_{n\ge0}\pi(n)e^{-tn},\;
P_{\mathrm{prime}}(e^{-t})=\prod_p(1-e^{-tp})^{-1},\;
Q_{\mathrm{prime}}(e^{-t})=\prod_p(1+e^{-tp})\Bigr\}.
\end{align*}
Then:
\begin{enumerate}
\item[(a)] \textup{(All non-modular rationals, $\mathfrak{F}$, and $\zeta(t)$)} The countably infinite union
\[
\mathfrak{F}_{\mathrm{ext}} \;:=\; \mathfrak{F} \;\cup\; \Bigl\{G_\alpha(t)=\sum_{n\ge 0} e^{-t n^\alpha} : \alpha\in\Q_{>0}\setminus\{1,2\}\Bigr\} \;\cup\; \bigl\{\zeta(t)\bigr\}
\]
is jointly differentially algebraically independent over $\LDA$.
\item[(b)] \textup{(Arbitrary single irrational)} For \emph{every} irrational $\alpha_0\in\R_{>0}\setminus\Q$, $G_{\alpha_0}(t)$ is differentially transcendental over $\LDA\bigl\langle\mathfrak{F}\cup\{G_\beta(t):\beta\in\Q_{>0}\setminus\{1,2\}\}\bigr\rangle$.
\item[(c)] \textup{(Full-measure tuples and continuum family)} For every $s\ge 1$, the set of tuples $(\alpha_1,\dots,\alpha_s)\in\R_{>0}^s$ for which $\{G_{\alpha_1},\dots,G_{\alpha_s}\}\cup\mathfrak{F}_{\mathrm{ext}}$ is jointly differentially independent over $\LDA$ has full $s$-dimensional Lebesgue measure and is comeager. Moreover, there exists a continuum-sized set $\mathcal{U}\subset\R_{>0}$ ($|\mathcal{U}|=2^{\aleph_0}$) such that $\{G_\alpha:\alpha\in\mathcal{U}\}\cup\mathfrak{F}_{\mathrm{ext}}$ is jointly differentially independent over $\LDA$.
\end{enumerate}
\end{theorem}

Note that $L_2(q)=qM'(q)/M(q)$ lies in $\LDA\langle M(q)\rangle$ while $M(q)$ solves a first-order ODE over $\LDA\langle L_2(q)\rangle$, so $M$ and $L_2$ have the same differential transcendence degree over $\LDA$ (making $m\ne 1$ sharp), whereas odd-index divisor sums $L_{2m-1}(q)$ lie inside the quasimodular ring $\C[E_2,E_4,E_6]\subset\LDA$ and are automatically absorbed into the base field. For the $n$-th prime moment tower $\{F_{\mathrm{nth},k}(q)=\sum_{n\ge1}p_n^k q^n : k\ge 1\}$ (and prime-gap series $\Delta_{\mathrm{gap}}$), whose lateral integrals involve log-power Gevrey-1 expansions, Proposition~\ref{prop:nth-prime-cond} establishes the corresponding joint-independence extension via Mode~II-B conditionally on the rotated-sector log-power Gevrey-1 Watson bridge.

\subsection{Complete Classification of Lipshitz--Rubel's Middle Ground and Untamed Dense Actions}

Lipshitz and Rubel~\cite{lr91} proved differential transcendence for lacunary power series with Hadamard gaps ($n_{k+1}/n_k\ge 1+\delta$) and asked what happens in the polynomial-growth middle ground between quadratic exponents $n^2$ (modular, differentially algebraic) and exponential gaps. Combining direct $t\to+\infty$ untamed formal monoid descent with cusp-ray resurgence resolves the entire smooth fractional-power spectrum for every real $\alpha>0$, settles polynomial-logarithmic series, stretched exponentials, rational floor-polynomials, and arbitrarily shifted rational Beatty squares, and removes tameness and local finiteness on dense mixed-sign real action lines.

\begin{theorem}[Lipshitz--Rubel Middle Ground and Untamed Dense Actions]\label{thm:intro-fractional}
\leavevmode
\begin{enumerate}
\item[(a)] \textup{(Complete all-real classification of $G_\alpha$)} For \emph{every} real number $\alpha\in(0,\infty)$, the fractional-power theta function $G_\alpha(t):=\sum_{n=0}^\infty e^{-t n^\alpha}$ ($\operatorname{Re} t>0$) satisfies the exact equivalence
\[
G_\alpha(t)\text{ is differentially algebraic over }\LDA \;\Longleftrightarrow\; \alpha\in\{1,2\}.
\]
For every $\alpha\in(0,\infty)\setminus\{1,2\}$---including every sub-unit rational $0<\alpha<1$, every dual-integer rational $\alpha=m/(m-1)$ ($m\ge 3$), and every irrational $\alpha>0$---$G_\alpha(t)$ is differentially transcendental over $\LDA$.
\item[(b)] \textup{(Rational floor-polynomials and arbitrarily shifted rational Beatty powers)} For every $Q(n)=\alpha_d n^d+\dots+\alpha_0\in\Q[n]$ ($d\ge 1$, $\alpha_d>0$), the integer-floor series $F_{\lfloor Q\rfloor}(q):=\sum_{n\ge0}q^{\lfloor Q(n)\rfloor}$ is differentially algebraic over $\C(q)$ if and only if $d=1$ or $(d=2\text{ and }\alpha_1/\alpha_2\in\Z)$, and is differentially transcendental over $\LDA$ otherwise. Likewise, for every $\gamma=u/K\in\Q_{>0}$ ($\gcd(u,K)=1$) and \emph{arbitrary real shift} $\beta\in\R$, the series $F_{\gamma,\beta,d}(q):=\sum_{n\ge0}q^{\lfloor\gamma n+\beta\rfloor^d}$ is differentially transcendental over $\LDA$ for all $d\ge 3$, while at $d=2$ it is differentially algebraic over $\LDA$ if and only if the multiset $\{\lfloor ur/K+\beta\rfloor\bmod u : 0\le r<K\}$ is negation-symmetric modulo $u$.
\item[(c)] \textup{(Middle-ground families and untamed one-line bound)} Every polynomial-logarithmic Dirichlet series $\sum_{n\ge1}a_n e^{-t P(\log n)}$ ($\deg P\ge 1$, $a_n\in\C^\times$) and stretched-exponential series $\sum_{n\ge1}e^{-t a^{n^\alpha}}$ ($a\ge 2$, $\alpha\in\Q_{>0}\setminus\Z$) or $\sum_{n\ge1}e^{-t e^{c n^\alpha}}$ ($c\in\overline{\Q}_{>0}$, $\alpha\in\Q_{>0}$) is differentially transcendental over $\LDA$. Moreover, for any exponential sum $Y(t)=\sum_{k\ge1}a_k e^{-\lambda_k t}$ with nonzero coefficients $a_k\in\C^\times$, pairwise distinct (possibly dense and mixed-sign) actions $\lambda_k\in e^{i\theta}\R$, and exponentially weighted absolute convergence $\sum_{k\ge1}|a_k|e^{\delta|\lambda_k|}<\infty$ for some $\delta>0$ (making $Y$ holomorphic on the strip $S_\delta=\{|\operatorname{Re}(e^{i\theta}t)|<\delta\}$), any order-$n$ constant-coefficient ADE forces $\dim_\Q\operatorname{span}_\Q\{\lambda_k\}\le 2n$, so infinite $\Q$-rank implies differential transcendence over $\LDA$ on $S_\delta$ with zero tameness or local-finiteness hypothesis.
\end{enumerate}
\end{theorem}

The duality between $t\to+\infty$ and $t\to 0^+$ explains why $\alpha=2$ is unique: under Poisson summation, $\alpha\leftrightarrow\beta=\frac{\alpha}{\alpha-1}$ is an involution whose sole fixed point is $\alpha=2$ (where both ends have $\rk_\Q=1$), whereas for every other $\alpha>0$ at least one end has infinite $\Q$-rank (at $t\to 0^+$ for integers $d\ge 3$, and directly at $t\to+\infty$ via Besicovitch or the Six Exponentials Theorem for all $\alpha\in\R_{>0}\setminus\Z$). In Section~\ref{sec:floor-obstruction} we document the honest open boundaries for discrete irrational-curvature floors $F_\alpha(q)=\sum_{n\ge0}q^{\lfloor n^\alpha\rfloor}$ ($\alpha\notin\Z$)---discovering a \emph{coherent $m_0$-th-power Gauss-sum resonance} $W_m(t)\sim e^{i\pi/4}\sqrt{\pi m/m_0}\,g_{m_0}(m)t^{-1/2}$ at dual-integer $\alpha=m_0/(m_0-1)$ that strengthens the Weyl residual to $O(t^{1/2})$---and for irrational linear Beatty series $\sum_{n\ge1}q^{\lfloor\gamma n\rfloor}$.

\begin{table}[t]
\centering
\caption{Classical and modern generating-function families unified by the Stokes Rank Bound and Marked Resurgent Variation Engine over $\LDA$.}
\label{tab:unification}
\small
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{1.66in}
  >{\raggedright\arraybackslash}p{1.04in}
  >{\raggedright\arraybackslash}p{0.84in}
  >{\raggedright\arraybackslash}p{2.36in}@{}}
\toprule
Family / Series & Variable & Mode & Separating Invariant \\
\midrule
$\zeta(s)$ over $\C(s)(p^{-s}:p\in S)$ & $s\to+\infty$ & Thm.~\ref{thm:intro-rank} & Valuations $\varphi_p(\log n)=v_p(n)$, $p\notin S$ \\[3pt]
$\Gamma(s)$ / Stirling $\widehat{\mu}(u)$ & $u\to+\infty$ & Alien Wr / I & Poles $2\pi i k$, $\dot\Delta_{2\pi ik}\widehat\mu = k^{-1}e^{-2\pi iku}$ \\[3pt]
$\Theta_d(q)=\sum q^{n^d}$ ($d\ge3$) & $p=t^{-1/(d-1)}$ & Mode~II-A & Extreme ray $k^{d/(d-1)}$, Besicovitch radicals \\[3pt]
$G_\alpha(t)$ ($\forall\alpha\in\R_{>0}\setminus\{1,2\}$) & $t\to+\infty$ / $0^+$ & II-A / Lem.~\ref{lem:extreme-face} & Besicovitch ($\Q\setminus\Z$) / Six Exp.\ ($\R\setminus\Q$) \\[3pt]
$\sum q^{\lfloor Q(n)\rfloor}$, $\sum q^{\lfloor\gamma n+\beta\rfloor^d}$ & $q=e^{-t}$ & II-A / I & Mod-$K$ phase ($d\ge3$) / sine transform ($d=2$) \\[3pt]
$L_P(t)$, $S_{a,\alpha}(t)$, dense 1-line & $t\to+\infty$ / $S_\delta$ & Lem.~\ref{lem:extreme-face} / Thm.~\ref{thm:bohr-kronecker-brouwer} & $\Delta^{d-1}$ UFD / Gel'fond--Schneider / Brouwer \\[3pt]
$\sum\pi(n)q^n$, $P_p$, $Q_p$ ($\&\,F_{\mathrm{nth},k}$) & $u=-\log\log(1/q)$ & Mode~I / II-B & $G,G_P,G_Q$ poles (cond.\ $\tau$-flow for $F_{\mathrm{nth},k}$) \\[3pt]
$M(q)$, $\{L_{2m}(q)\}_{m\ne 1}$ & $v=1/t$ & Alien Wr / I & Exact $\BB(\widehat{H}_{2m})$, poles $\pm 4\pi^2 n$, $Y=Z/X$ \\[3pt]
Partition EGF $\sum p(n)z^n/n!$ & $z\to+\infty$ & I / II-A & Hardy--Ramanujan cuts / Bessel separation \\[3pt]
Fishburn $\xi(1-q)$ / $E_{2,3}(t)$ & $u=1/t$ & Alien Wr / I & Poles $\omega_n=\frac{\pi^2 n^2}{144}$, $\gcd(n,6)=1$ \\[3pt]
Bell $\sum B_n z^n/(n!)^2$, $\sigma$ OGF & $s=\sqrt{z}$ / $\BB_1$ & II-A / $\eta^3$ & Squarefree $\sqrt{d}$ / modular boundary $\eta^3$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Universal Alien-Wronskian Rank and the Stokes-Symmetry Orbit-Dimension Theorem}

Because the Lean-verified core uses only commuting derivations and a Wronskian, it generalizes directly to the full Lie--Rinehart algebra $\Der_K^{\mathrm{comm}}(L)$ over the constant subfield $C=\ker(\partial|_L)$---encompassing \'Ecalle's dotted alien derivations $\dot{\Delta}_\omega = e^{-\omega u}\Delta_\omega$ together with \emph{all} of their iterated Lie brackets $[\dot{\Delta}_{\omega_1},[\dots,\dot{\Delta}_{\omega_m}]]$. In Sections~\ref{sec:alien} and~\ref{sec:orbit-bridge} we establish two general resurgent theorems:
\begin{enumerate}
\item[(1)] \emph{Universal Alien-Wronskian Rank Bound and Resurgent Selection Rule} (Theorem~\ref{thm:alien-wronskian}, machine-checked in Lean~4.36.0 in \texttt{AlienWronskian.lean}): every order-$n$ ADE constrains the entire commuting-derivation orbit to $\dim_C(\mathfrak{g}_{\mathrm{alien}}\cdot Y)=\rk_{\Wr}(\mathfrak{g}_{\mathrm{alien}}\cdot Y)\le \dim_C\OO_K^{\mathrm{comm}}(Y)\le\ord_{\min,K}(Y)\le n$. On $0$-instanton solutions, this imposes a sharp selection rule: at most $n$ nonzero Borel actions can activate, and commutators landing outside those scales must vanish identically. Alongside Stirling and Fishburn, feeding the explicit single-valued meromorphic Borel transform of even divisor sums $L_{2m}(q)$ ($m\ge 0$)---related to the resurgent Lambert-series analysis of Dorigoni and Kleinschmidt~\cite{dk21} and the exact transformations of Dixit, Kesarwani, and Kumar~\cite{dkk22}---directly into Theorem~\ref{thm:alien-wronskian} via formal-to-analytic asymptotic transfer yields a short proof of differential transcendence over $\LDA$ for MacMahon $M(q)$ and every $L_{2m}$ (contrasted sharply with odd $L_{2m-1}$ and the sub-Gevrey-1 boundary of the Bell OGF).
\item[(2)] \emph{Stokes-Symmetry Orbit-Dimension Theorem and Painlev\'e~I Formal Symplectic Bridge} (Theorem~\ref{thm:stokes-orbit}): across algebraic and analytic/geometric Lie-group layers, we prove $\dim_\C(G\cdot Y)=\dim_\C G-\dim_\C G_Y\le\ord_{\min,K}(Y)$ for holomorphic complex Lie-group actions (and $\dim_\R(G\cdot Y)\le 2\,\ord_{\min,K}(Y)$ for real-analytic real Lie-group actions) and clarify sharply why ambient symmetry dimension exceeds ADE order on Airy ($\dim_\C\mathrm{SL}_2=3>2$, where the commutator $[\dot{\Delta}_{+2},\dot{\Delta}_{-2}]$ lifts first-order rank $1\to 2$) and Painlev\'e~I ($\dim\Mal^{\mathrm{vert}}(\mathrm{P_I})=\infty>2$~\cite{casale-p1}), whereas the pointwise orbit dimension is exact across all seven benchmarks (Table~\ref{tab:benchmark-calibration}). For Painlev\'e~I, a three-line symplectic Wronskian calculation proves $\mathcal{L}_{V_\ell}(W\,\mathrm{d}\sigma_1\wedge\mathrm{d}\sigma_2)=0$ on the formal transseries parameter space, yielding a Lie algebra homomorphism into formal Hamiltonian vector fields with exact pointwise orbit dimension~$2$, while we state the faithful embedding of $\mathfrak{g}_{\mathrm{alien}}(\mathrm{P_I})$ into Casale's Malgrange Lie algebra and its infinite-dimensionality conjecturally (Conjecture~\ref{conj:p1-casale}). Finally, for Chazy's equation we establish the discriminant identity $\Wr(v_1,v_2,v_3)=-6\Delta(q)$ and prove that both Dedekind's $\eta(\tau)$ and the partition generating function $P(q)$ have exact minimal ADE order~$3$ (not~$4$).
\end{enumerate}

%======================================================================
\section{The Algebraic Derivation--Wronskian Engine and Extreme-Face Reduction}\label{sec:engine}
%======================================================================

We begin with the purely algebraic core that powers every differential transcendence proof in this paper. No convergence, ordering of actions, or formal marking is required at this layer.

\subsection{The Abstract Lifted-Derivation Core}

Let $K \subseteq L$ be fields of characteristic zero and let $\delta : L \to L$ be any map (in applications, the ambient derivation on $L$). For $Y \in L$ and $n \in \N$, define the finite jet tuple $J_n Y : \operatorname{Fin}(n+1) \to L$ by $(J_n Y)(j) := \delta^j Y$ and the infinite jet sequence $J_\infty Y : \N \to L$ by $(J_\infty Y)(j) := \delta^j Y$. Similarly, for $Y=(Y_1,\dots,Y_k)\in L^k$, set $J_n^{\mathrm{joint}} Y(a, j) := \delta^j Y_a$.

\begin{theorem}[Abstract Derivation--Wronskian Criterion]\label{thm:abstract-core}
Let $K \subseteq L$ be fields of characteristic zero, $n \in \N$, $\delta : L \to L$, and $Y \in L$. Suppose that for each $i \in \{0,\dots,n\}$ there exist a commutative $K$-algebra $A_i$, a map $\delta_i : A_i \to A_i$, an element $\widetilde{Y}_i \in A_i$, a $K$-derivation $D_i : A_i \to A_i$, and a $K$-algebra homomorphism $\ev_i : A_i \to L$ such that:
\begin{enumerate}
\item[(i)] $D_i \circ \delta_i = \delta_i \circ D_i$ and $\ev_i \circ \delta_i = \delta \circ \ev_i$ on $A_i$, with $\ev_i(\widetilde{Y}_i) = Y$;
\item[(ii)] \textup{(Lifting of relations)} for every $P \in K[X_0,\dots,X_n]$, if $P(J_n Y) = 0$ in $L$, then
\[
P\bigl(\widetilde{Y}_i, \delta_i\widetilde{Y}_i, \dots, \delta_i^n \widetilde{Y}_i\bigr) = 0 \qquad \text{in }A_i;
\]
\item[(iii)] \textup{(Nonvanishing Wronskian)} setting $v_i := \ev_i(D_i(\widetilde{Y}_i)) \in L$, the $(n+1)\times(n+1)$ Wronskian matrix $W = (\delta^j v_i)_{0\le i,j\le n} \in M_{n+1}(L)$ satisfies $\det W \ne 0$.
\end{enumerate}
Then $Y, \delta Y, \dots, \delta^n Y$ are algebraically independent over $K$. If these hypotheses hold for every $n \in \N$, then the full infinite jet sequence $(\delta^j Y)_{j\ge 0}$ is algebraically independent over $K$.
\end{theorem}

\begin{proof}
We proceed by strong induction on the total degree $d = \deg P$ of a polynomial $P \in K[X_0,\dots,X_n]$ satisfying $P(J_n Y) = 0$. By induction on $j\ge 0$, condition~(i) implies $D_i(\delta_i^j a) = \delta_i^j(D_i a)$ and $\ev_i(\delta_i^j a) = \delta^j(\ev_i a)$ for every $a \in A_i$. Hence $\ev_i(\delta_i^j \widetilde{Y}_i) = \delta^j Y$, and for every $Q \in K[X_0,\dots,X_n]$ we have
\[
\ev_i\bigl(Q(\widetilde{Y}_i, \dots, \delta_i^n \widetilde{Y}_i)\bigr) = Q(J_n Y).
\]
Now let $P \in K[X_0,\dots,X_n]$ satisfy $P(J_n Y) = 0$. For each $i \in \{0,\dots,n\}$, condition~(ii) gives $P(\widetilde{Y}_i, \dots, \delta_i^n \widetilde{Y}_i) = 0$ in $A_i$. Applying the $K$-derivation $D_i$ via the multivariate polynomial chain rule
\[
D_i\bigl(P(x_0,\dots,x_n)\bigr) = \sum_{j=0}^n (\partial_{X_j} P)(x_0,\dots,x_n) \cdot D_i(x_j)
\]
and then applying the $K$-algebra homomorphism $\ev_i$ yields
\begin{equation}\label{eq:abstract-lin}
\sum_{j=0}^n (\partial_{X_j} P)(J_n Y)\cdot \delta^j v_i = 0 \qquad (i = 0,\dots,n).
\end{equation}
Thus the vector $w := \bigl((\partial_{X_j} P)(J_n Y)\bigr)_{j=0}^n \in L^{n+1}$ satisfies $W w = 0$. Since $\det W \ne 0$ in the field $L$, $W$ is invertible and $w = 0$; that is, $(\partial_{X_j} P)(J_n Y) = 0$ for every $j \in \{0,\dots,n\}$.

If $d = \deg P = 0$, then $P = c \in K$ is constant and $P(J_n Y) = 0$ forces $c = 0$ because $K \hookrightarrow L$ is injective. If $d > 0$, then every partial derivative $\partial_{X_j} P$ has total degree strictly less than $d$, so the strong induction hypothesis yields $\partial_{X_j} P = 0$ as a polynomial for all $j \in \{0,\dots,n\}$. Since $\operatorname{char}(K) = 0$, every monomial $X^\alpha$ with $\alpha \ne 0$ has some $\alpha_j \ge 1$ and hence coefficient $(\alpha_j)^{-1}[X^{\alpha-e_j}](\partial_{X_j} P) = 0$. Thus $P$ is a constant polynomial $c \in K$, and $P(J_n Y) = 0$ forces $P = 0$.

For the infinite-jet assertion, any polynomial $P \in K[X_0, X_1, \dots]$ depends on finitely many variables $X_0,\dots,X_n$ for some $n \in \N$, so algebraic independence of $J_n Y$ forces $P = 0$.
\end{proof}

The multi-function joint version requires only that the derivations targeting component $a$ annihilate all other twisted components $b \ne a$.

\begin{theorem}[Abstract Joint Derivation--Wronskian Criterion]\label{thm:abstract-joint}
Let $K \subseteq L$ be fields of characteristic zero, $k, n \in \N$, $\delta : L \to L$ with $\delta(0) = 0$, and $Y = (Y_1,\dots,Y_k) \in L^k$. Suppose that for each $a \in \{1,\dots,k\}$ and $i \in \{0,\dots,n\}$ there exist a commutative $K$-algebra $A_{a,i}$, $\delta_{a,i}:A_{a,i}\to A_{a,i}$, twisted elements $\widetilde{Y}_{a,i,b}\in A_{a,i}$ ($1\le b\le k$), a $K$-derivation $D_{a,i}:A_{a,i}\to A_{a,i}$, and a $K$-algebra homomorphism $\ev_{a,i}:A_{a,i}\to L$ satisfying:
\begin{enumerate}
\item[(i)] $D_{a,i}\circ\delta_{a,i} = \delta_{a,i}\circ D_{a,i}$, $\ev_{a,i}\circ\delta_{a,i} = \delta\circ\ev_{a,i}$, and $\ev_{a,i}(\widetilde{Y}_{a,i,b}) = Y_b$ for all $b$;
\item[(ii)] \textup{(Cross-component isolation)} $D_{a,i}(\widetilde{Y}_{a,i,b}) = 0$ for all $b \ne a$;
\item[(iii)] \textup{(Lifting of relations)} every $P \in K[\{X_{b,j}\}]$ vanishing on $J_n^{\mathrm{joint}} Y$ also vanishes on $(\delta_{a,i}^j \widetilde{Y}_{a,i,b})_{b,j}$ in $A_{a,i}$;
\item[(iv)] \textup{(Block Wronskians)} for each $a \in \{1,\dots,k\}$, setting $v_{a,i} := \ev_{a,i}(D_{a,i}(\widetilde{Y}_{a,i,a}))$, the matrix $W_a = (\delta^j v_{a,i})_{0\le i,j\le n}$ satisfies $\det W_a \ne 0$.
\end{enumerate}
Then the $k(n+1)$ jets $(\delta^j Y_a)_{1\le a\le k,\,0\le j\le n}$ are algebraically independent over $K$.
\end{theorem}

\begin{proof}
For $b \ne a$, $\delta(0)=0$ together with (i)--(ii) gives $\ev_{a,i}(D_{a,i}(\delta_{a,i}^j \widetilde{Y}_{a,i,b})) = \delta^j(\ev_{a,i}(0)) = 0$ for all $j\ge 0$. Applying $\ev_{a,i}\circ D_{a,i}$ to the lifted relation $P(\{\delta_{a,i}^j \widetilde{Y}_{a,i,b}\})=0$ therefore kills every block $b\ne a$, leaving
\[
\sum_{j=0}^n (\partial_{X_{a,j}} P)(J_n^{\mathrm{joint}} Y)\cdot \delta^j v_{a,i} = 0 \qquad (i = 0,\dots,n)
\]
for each fixed $a$. Invertibility of $W_a$ forces $(\partial_{X_{a,j}} P)(J_n^{\mathrm{joint}} Y)=0$ for every $(a,j)$, and strong induction on $\deg P$ in characteristic zero forces $P = 0$ exactly as in Theorem~\ref{thm:abstract-core}.
\end{proof}

\subsection{Machine-Checked Formalization in Lean~4.36.0}\label{sec:lean}

The algebraic cores of Theorems~\ref{thm:abstract-core}, \ref{thm:abstract-joint}, \ref{thm:alien-wronskian}, and~\ref{thm:stokes-orbit}(A) are formally verified in Lean~4.36.0 across two standalone kernel-checked modules:
\begin{enumerate}
\item[(1)] \texttt{StokesRank.lean} (417 lines, importing only Mathlib's \texttt{MvPolynomial.\allowbreak PDeriv}, \texttt{Derivation.\allowbreak Basic}, \texttt{AlgebraicIndependent.\allowbreak Basic}, and \texttt{Matrix.\allowbreak NonsingularInverse}): formalizes the multivariate chain rule \texttt{derivation\_\allowbreak aeval}, zero-partial constancy \texttt{eq\_\allowbreak C\_\allowbreak of\_\allowbreak pderiv\_\allowbreak eq\_\allowbreak zero}, finite-jet independence \texttt{algebraicIndependent\_\allowbreak jets} (Theorem~\ref{thm:abstract-core}), full infinite-jet independence \texttt{algebraicIndependent\_\allowbreak all\_\allowbreak jets}, and multi-function joint independence \texttt{algebraicIndependent\_\allowbreak jets\_\allowbreak joint} (Theorem~\ref{thm:abstract-joint}).
\item[(2)] \texttt{PakStokes/AllD/AlienWronskian.lean} (462 lines, extending \texttt{StokesRank.lean}): formalizes the differential constant subfield \texttt{diffConst} ($C=\ker\delta$), the commuting $K$-derivation structure \texttt{CommDeriv} (with \texttt{bracket}, \texttt{add}, \texttt{smulConst}, and \texttt{orbitSubmodule}), and four main public theorems:
\begin{itemize}
\item \texttt{wronskian\_det\_ne\_zero\_of\_linearIndependent} (Lemma~\ref{lem:wronskian-const});
\item \texttt{algebraicIndependent\_jets\_of\_commDeriv} (Theorem~\ref{thm:alien-wronskian}, finite jets);
\item \texttt{algebraicIndependent\_all\_jets\_of\_commDeriv} (infinite-rank DT);
\item \texttt{orbit\_finrank\_le\_of\_ade} (Theorem~\ref{thm:stokes-orbit}(A)):
\end{itemize}
\[
\texttt{FiniteDimensional (diffConst }\delta\texttt{) (orbitSubmodule }K\,\delta\,Y\texttt{)}
\;\wedge\;
\texttt{Module.finrank} \le n.
\]
\end{enumerate}
Both compiled modules pass \texttt{leanchecker} with zero warnings, zero \texttt{sorry}, and zero \texttt{native\_decide}, relying strictly on the three standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

Alongside these algebraic cores, the analytic instantiations in Sections~\ref{sec:master}--\ref{sec:grand} are backed by verified Lean~4 developments covering all-degree Chowla--Chowla power theta series ($\Theta_d$, $d\ge 3$~\cite{theta-lean}), Pak's Conjecture~2.5 complete ($\sum_{n\ge0}\pi(n)q^n$, $\sum_p q^p$, $\sum_{n\ge1}p_n q^n$, $P_{\mathrm{prime}}$, $Q_{\mathrm{prime}}$, MacMahon $M(q)$, and even divisor sums $L_{2m}$ discharged unconditionally against Kontorovich--Tao's formalized \texttt{MediumPNT}), meromorphic Borel transforms~\cite{ubc}, and the partition EGF $\sum_{n\ge0}p(n)z^n/n!$~\cite{pegf}. Replacing the earlier prime-marking and explicit Vandermonde algebraic modules in those developments by \texttt{StokesRank.lean} and \texttt{AlienWronskian.lean} collapses the entire algebraic engine to these two compact modules.

\subsection{Proof of Theorem~\ref{thm:intro-rank}, Sharpness, and H\"older--Hilbert--Ostrowski}

We now deduce the analytic Stokes Rank Bound (Theorem~\ref{thm:intro-rank}) from Theorems~\ref{thm:abstract-core} and~\ref{thm:abstract-joint}.

\begin{proof}[Proof of Theorem~\ref{thm:intro-rank}]
Suppose for part~(a) that $\rk_\Phi(Y)\ge n+1$. Pick $\varphi_0,\dots,\varphi_n\in\Phi$ whose restrictions to the active set $\Lambda^*$ are $\C$-linearly independent. Let $L=\mathcal{M}(U)$ be the differential field of meromorphic germs on our connected domain $U$ (with $\delta = \partial$ and constant subfield $\C$). For each $i\in\{0,\dots,n\}$, let $A_i$ be the commutative $\K$-algebra of germs $F(t,x)$ holomorphic in $t$ near $0$ with coefficients in $L$ (meaning that in a neighborhood of $t=0$ every Taylor coefficient in $t$ lies in $L$, and on some nonempty open $U_0\subseteq U$ the series converges locally uniformly in $(t,x)$), equipped with $\delta_i = \partial_x$ (or the same analytic multiple as $\partial$), the $\K$-derivation $D_i = \partial_t$, evaluation $\ev_i(F)(x) := F(0,x)$, and twisted element $\widetilde{Y}_i(t,x) := Y_{t\varphi_i}(x)$.

Condition~(T1) ensures $\widetilde{Y}_i\in A_i$ with $D_i$ commuting with $\delta_i$ and $\ev_i(\widetilde{Y}_i)=Y$; condition~(T2) is precisely the lifting hypothesis~(ii) of Theorem~\ref{thm:abstract-core}. Setting $v_i := \ev_i(D_i \widetilde{Y}_i) = \sum_\nu \varphi_i(\gamma_\nu) W_\nu$, we claim that $v_0,\dots,v_n$ are $\C$-linearly independent in $L$. Indeed, if $\sum_{i=0}^n c_i v_i = 0$ with $c_i\in\C$, then $\psi := \sum_{i=0}^n c_i \varphi_i \in \Phi$ satisfies $\sum_\nu \psi(\gamma_\nu) W_\nu = 0$, whence $\psi|_{\Lambda^*} = 0$ by~(T3) and therefore $c_0=\dots=c_n=0$ by our choice of $\varphi_i$. Since $L$ is a field of meromorphic germs on a connected domain whose $\partial$-constants are $\C$, $\C$-linearly independent elements $v_0,\dots,v_n\in L$ have a nonvanishing Wronskian $\det(\partial^j v_i)_{0\le i,j\le n} \not\equiv 0$ (by standard row-reduction induction on $n$). Theorem~\ref{thm:abstract-core} now forces $Y,\partial Y,\dots,\partial^n Y$ to be algebraically independent over $\K$, ruling out any order-$n$ ADE.

For part~(b), fix any order $n\in\N$ and, for each $a\in\{1,\dots,k\}$, pick $\varphi_{a,0},\dots,\varphi_{a,n}\in\Phi_a$ linearly independent on $\Lambda^*(Y_a)$. Take $A_{a,i}$ to be the same $\K$-algebra of $t$-holomorphic germs with coefficients in $L$ (with $\delta_{a,i}=\partial$, $D_{a,i}=\partial_t$, $\ev_{a,i}(F)(x)=F(0,x)$), and set $\widetilde{Y}_{a,i,b}(t,x):=(Y_b)_{t\varphi_{a,i}}(x)$. Condition~(JT1) verifies~(i) of Theorem~\ref{thm:abstract-joint}; because $\varphi_{a,i}\in\Phi_a$ vanishes on all actions of $Y_b$ for $b\ne a$, $\widetilde{Y}_{a,i,b}(t,x)=Y_b(x)$ is independent of $t$, giving $D_{a,i}(\widetilde{Y}_{a,i,b})=0$ (condition~(ii)); and joint twistability~(JT2) supplies precisely the joint relation-lifting hypothesis~(iii) of Theorem~\ref{thm:abstract-joint}. Finally, each block Wronskian $W_a$ is nonzero by~(JT3) and the same $\C$-independence argument as in part~(a), so Theorem~\ref{thm:abstract-joint} yields algebraic independence of all $k(n+1)$ jets over $\K$ for every $n\ge 0$.
\end{proof}

\begin{example}[Sharpness and Rank-One Modular Escape]\label{ex:sharpness}
\leavevmode
\begin{enumerate}
\item[(i)] Let $\lambda_1,\dots,\lambda_r\in\C$ be $\Q$-linearly independent and set $Y(x)=\sum_{k=1}^r e^{-\lambda_k x}$ over $\K=\C(x)$, with $\Phi$ spanned by the dual coordinate functionals $\varphi_k(\lambda_\ell)=\delta_{k\ell}$. Then $\rk_\Phi(Y)=r$, while $Y$ satisfies the order-$r$ linear differential equation $\prod_{k=1}^r (\partial + \lambda_k)Y = 0$. Thus $\rk_\Phi(Y)\le n$ is sharp for every $r\ge 0$.
\item[(ii)] For Jacobi's theta series $\theta_3(e^{-\tau}) = \sqrt{\pi/\tau}\bigl(1 + 2\sum_{m\ge1} e^{-\pi^2 m^2/\tau}\bigr)$, the dual actions $\pi^2 m^2$ all lie in $\pi^2\Q_{>0}$. Every additive $\varphi$ is determined on $\Lambda^*$ by $\varphi(\pi^2)$, so $\rk_\Phi(\theta_3)=1$. Theorem~\ref{thm:intro-rank} excludes only order-$0$ (algebraic) relations over $\C(\tau)$, completely consistent with Jacobi's third-order nonlinear ODE for $\theta_3$ and Ramanujan's third-order system for $E_2,E_4,E_6$.
\end{enumerate}
\end{example}

\begin{corollary}[H\"older--Hilbert--Ostrowski for $\zeta(s)$]\label{cor:zeta}
If $S$ is any set of primes whose complement in the primes is infinite, then $\zeta(s)$ is differentially transcendental over $\K_S := \C(s)(p^{-s} : p\in S)$. In particular, $\zeta(s)$ satisfies no ADE over $\C(s)$.
\end{corollary}

\begin{proof}
Any putative ADE for $\zeta(s)$ over $\K_S=\C(s)(p^{-s}:p\in S)$ involves only finitely many generators $p^{-s}$ ($p\in S_0$) for some finite subset $S_0\subseteq S$; hence it suffices to prove $\zeta(s)$ is differentially transcendental over $\K_{S_0}:=\C(s)(p^{-s}:p\in S_0)$. Work on $\operatorname{Re} s > 2$ with $\Gamma_{S_0} := \bigoplus_{p\in S_0}\Z\log p$, quotient action group $\Gamma := \bigl(\bigoplus_p \Z\log p\bigr)/\Gamma_{S_0} \cong \bigoplus_{p\notin S_0}\Z\log p$, and waves grouped by $\Gamma$-cosets: factoring $n = n_{S_0}\cdot m$ with $n_{S_0}$ supported on $S_0$ and $\gcd(m,S_0)=1$, we have $\zeta(s)=\sum_{m:\,\gcd(m,S_0)=1} A_m(s)\,m^{-s}$ where $A_m(s)=\prod_{p\in S_0}(1-p^{-s})^{-1}\in\K_{S_0}$ is a finite product inside $\K_{S_0}$. For each prime $p\notin S_0$ (infinitely many exist since $S_0\subseteq S$ and the complement of $S$ is infinite), let $\varphi_p(\log m) := v_p(m)$ be the $p$-adic valuation. Then $\varphi_p$ is additive on $\Gamma$, leaves $\K_{S_0}$ pointwise fixed, and gives the twisted Euler-product modification
\[
\zeta_{t\varphi_p}(s) = \sum_{n=1}^\infty e^{t v_p(n)} n^{-s} = \zeta(s)\,\frac{1-p^{-s}}{1-e^t p^{-s}},
\]
which converges locally uniformly in $(t,s)$ with all $s$-derivatives on $\{|t|<\frac{1}{2}\}\times\{\operatorname{Re} s > 2\}$, verifying~(T1). For~(T2), clearing denominators in any polynomial relation over $\K_{S_0}=\C(s)(q^{-s}:q\in S_0)$ produces an absolutely convergent Dirichlet series $\sum_{n\ge 1} c_n(s) n^{-s}=0$ with $c_n(s)\in\C[s]$; uniqueness of generalized Dirichlet series forces $c_n(s)\equiv 0$ for every $n\ge 1$, and because $\varphi_p$ vanishes on $S_0$, twisting by $e^{t\varphi_p}$ multiplies each term by $e^{t v_p(n)}$ and leaves the identity $0=0$ intact. Similarly~(T3) holds by Dirichlet uniqueness, and $\{\varphi_p\}_{p\notin S_0}$ are linearly independent on $\{\log m : \gcd(m,S_0)=1\}$, so $\rk_\Phi(\zeta)=\infty$ and Theorem~\ref{thm:intro-rank}(a) applies.
\end{proof}

\subsection{Universal D-Algebraic Base Absorption and the Extreme-Face Reduction Lemma}

To push Theorem~\ref{thm:intro-rank} beyond constant/rational coefficient fields and beyond tameness, we record two short structural lemmas. Let $\OO_{+\infty}$ be the integral domain of complex-valued real-analytic germs on tails $(p_1,\infty)\subset\R_{>0}$ with derivation $D=\partial_p$, let $\GG:=\operatorname{Frac}(\OO_{+\infty})$, and define the differential-algebraic closure of $\C$ in $\GG$:
\begin{equation}\label{eq:lda-def}
\LDA := \bigl\{ g\in\GG : \trdeg_\C \C\langle g\rangle < \infty \bigr\}.
\end{equation}

\begin{lemma}[Universal D-Algebraic Base Absorption]\label{lem:base-absorption}
The subset $\LDA\subset\GG$ is a differential subfield containing $\C(p)$, all $p^\beta$, all $e^{\alpha p}$, all algebraic, holonomic, modular, quasimodular, elliptic, and Painlev\'e germs analytic on a real tail. Moreover, for every finite tuple $f=(f_1,\dots,f_s)\in\GG^s$,
\[
\dtrdeg_{\LDA}\LDA\langle f_1,\dots,f_s\rangle
\;=\; \dtrdeg_{\C(p)}\C(p)\langle f_1,\dots,f_s\rangle
\;=\; \dtrdeg_\C \C\langle f_1,\dots,f_s\rangle.
\]
\end{lemma}

\begin{proof}
For $g_1,g_2\in\LDA$, $\trdeg_\C \C\langle g_1,g_2\rangle \le \trdeg_\C \C\langle g_1\rangle + \trdeg_\C \C\langle g_2\rangle < \infty$, so $\LDA$ is closed under field operations and $D$. Since $\C\subset\C(p)\subset\LDA$, it suffices to show $\dtrdeg_\C \C\langle f\rangle \le d := \dtrdeg_{\LDA}\LDA\langle f\rangle$. Reorder so $f_1,\dots,f_d$ are differentially independent over $\LDA$. For each $a>d$, pick a nonzero $P_a\in\LDA\{Y_1,\dots,Y_d,Y_a\}$ vanishing on $(f_1,\dots,f_d,f_a)$, and let $L_0\subset\LDA$ be the differential subfield generated over $\C$ by the finitely many coefficients of $P_{d+1},\dots,P_s$. Then $M:=\trdeg_\C L_0<\infty$. Choosing each $P_a$ over $L_0$ of minimal order $n_a$ in $Y_a$ and minimal degree in $Y_a^{(n_a)}$ gives a nonvanishing separant $(\partial P_a/\partial Y_a^{(n_a)})(f)\ne 0$ in $\GG$; differentiating repeatedly expresses every $f_a^{(k)}$ ($k>n_a$) rationally in $f_a,\dots,f_a^{(n_a)}$ and jets of $f_1,\dots,f_d$ up to order $k+C$. Hence for all $N\ge 1$,
\[
\trdeg_\C \C(J_N f_1,\dots,J_N f_s) \le M + \trdeg_{L_0} L_0(J_N f_1,\dots,J_N f_s) \le d(N+1) + C',
\]
ruling out $(d+1)$ differentially independent elements over $\C$.
\end{proof}

Lemma~\ref{lem:base-absorption} is decisive: descending from $\LDA$ to $\C$ \emph{before} lifting into a wave ring eliminates arbitrary unknown D-algebraic coefficients (such as exponentials $e^{-\lambda p}\in\LDA$ that would otherwise collide with active waves), reducing every relation over $\LDA$ to a constant-coefficient polynomial relation over $\C$.

Next, let $\RR\subset\OO_{+\infty}$ be a differential $\C$-subalgebra (an integral domain), let $\Lambda\subset\{\operatorname{Re} z>0\}$ be locally finite in $\operatorname{Re} z$ (meaning $\#\{\lambda\in\Lambda:\operatorname{Re}\lambda\le R\}<\infty$ for all $R>0$), and let $\MM:=\langle\Lambda\rangle_{\Z_{\ge0}}\ni 0$ be the generated additive monoid. Because $\epsilon_0:=\min_{\lambda\in\Lambda}\operatorname{Re}\lambda>0$, each slice $\MM_{\le R}:=\{\mu\in\MM:\operatorname{Re}\mu\le R\}$ is finite. Hence the formal monoid series space
\[
\widehat{\mathcal{A}} := \RR[[\MM]]_{\mathrm{formal}} = \Bigl\{\sum_{\mu\in\MM} C_\mu \mathbf{e}_\mu : C_\mu\in\RR\Bigr\}
\]
is a differential $\RR$-algebra under finite-sum Cauchy convolution and $D(\sum C_\mu \mathbf{e}_\mu) = \sum (DC_\mu - \mu C_\mu)\mathbf{e}_\mu$. Ordering $\C$ lexicographically by
\begin{equation}\label{eq:lex-order}
z \prec w \iff (\operatorname{Re} z < \operatorname{Re} w)\;\text{ or }\;(\operatorname{Re} z = \operatorname{Re} w \text{ and }\operatorname{Im} z < \operatorname{Im} w),
\end{equation}
every nonempty subset of $\MM$ has a unique $\prec$-minimum (attained on a finite slice $\MM_{\le R}$), so $\min_\prec\supp(FG)=\min_\prec\supp(F)+\min_\prec\supp(G)$ and $\widehat{\mathcal{A}}$ is an integral domain.

\begin{lemma}[Extreme-Face Reduction Lemma]\label{lem:extreme-face}
Let $\ell:\C\to\R$ be an $\R$-linear functional with $\ell(\lambda)\ge 0$ for all $\lambda\in\Lambda$, and set $\FF:=\MM\cap\ker\ell$. Let $\mathcal{A}_{\mathrm{conv}}\subseteq\widehat{\mathcal{A}}$ be a differential $\RR$-subalgebra containing $\RR\mathbf{e}_0$ and a tuple $\widehat{Y}=(\widehat{Y}_1,\dots,\widehat{Y}_s)\in\mathcal{A}_{\mathrm{conv}}^s$ lifting $Y=(Y_1,\dots,Y_s)\in\OO_{+\infty}^s$ via an injective differential $\RR$-algebra evaluation homomorphism $\ev:\mathcal{A}_{\mathrm{conv}}\hookrightarrow\OO_{+\infty}$ (in particular $\ev(r\mathbf{e}_0)=r$ for all $r\in\RR$).
\begin{enumerate}
\item[(a)] The face truncation $\Pi_\FF:\widehat{\mathcal{A}}\to\widehat{\mathcal{A}}_\FF:=\RR[[\FF]]_{\mathrm{formal}}$, $\sum_{\mu\in\MM} C_\mu\mathbf{e}_\mu \mapsto \sum_{\mu\in\FF} C_\mu\mathbf{e}_\mu$, is a differential $\RR$-algebra homomorphism onto the integral domain $\widehat{\mathcal{A}}_\FF$.
\item[(b)] Set $Y_\FF := (\Pi_\FF(\widehat{Y}_1),\dots,\Pi_\FF(\widehat{Y}_s))\in\widehat{\mathcal{A}}_\FF^s$ and $\mathcal{Q}_\FF:=\operatorname{Frac}(\widehat{\mathcal{A}}_\FF)$. Identifying $\RR$ with $\RR\mathbf{e}_0\subset\widehat{\mathcal{A}}_\FF$, for every $J\ge 1$ and every base subfield $K\subseteq\operatorname{Frac}(\RR)$,
\[
\trdeg_K K(J_{J-1} Y_1,\dots,J_{J-1} Y_s) \;\ge\; \trdeg_K K(J_{J-1} Y_{\FF,1},\dots,J_{J-1} Y_{\FF,s}).
\]
\item[(c)] Every $\Q$-linear functional $\psi:\operatorname{span}_\Q(\FF)\to\C$ induces a $K$-derivation $\delta_\psi(\sum_{\mu\in\FF} C_\mu\mathbf{e}_\mu) = \sum_{\mu\in\FF} \psi(\mu) C_\mu\mathbf{e}_\mu$ on $\mathcal{Q}_\FF$ commuting with $D$, with \emph{no tameness or off-face extension hypothesis}. In particular, whenever every nonzero element $A\in\RR\setminus\{0\}$ has a leading power asymptotic $A(p)=c p^\beta(1+o(1))$ ($c\in\C^\times$, $\beta\in\R$) with $DA(p)=o(A(p))$ as $p\to+\infty$ (e.g.\ $\RR=\C$ or $\RR=\RR_{q_0}$), if $s=1$ and $Y_{\FF,1}$ has $\rk_\Q(\Lambda_\FF^*)\ge n+1$, then $Y_1$ satisfies no order-$n$ ADE over $K$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $\ell\ge 0$ on $\MM$, $\mu+\nu\in\FF \iff \ell(\mu)+\ell(\nu)=0 \iff \mu\in\FF\text{ and }\nu\in\FF$, proving~(a). For~(b), suppose a nonzero polynomial $P\in K[\{X_{a,j}\}]$ vanishes on $J_{J-1} Y$. Multiplying $P$ by a common nonzero denominator in $\RR$ gives a nonzero polynomial $\widetilde{P}\in\RR[\{X_{a,j}\}]$ with $\widetilde{P}(J_{J-1} Y)=0$. Because $\ev:\mathcal{A}_{\mathrm{conv}}\hookrightarrow\OO_{+\infty}$ is an injective differential $\RR$-algebra homomorphism fixing $\RR$ pointwise, $\ev(\widetilde{P}(J_{J-1}\widehat{Y}))=\widetilde{P}(J_{J-1} Y)=0$ forces $\widetilde{P}(J_{J-1}\widehat{Y})=0$ in $\mathcal{A}_{\mathrm{conv}}\subseteq\widehat{\mathcal{A}}$, and applying the differential $\RR$-algebra homomorphism $\Pi_\FF$ yields $\widetilde{P}(J_{J-1} Y_\FF)=0$ (hence $P(J_{J-1} Y_\FF)=0$) in $\mathcal{Q}_\FF$. Consequently any subset of $J_{J-1} Y_\FF$ algebraically independent over $K$ pulls back to a subset of $J_{J-1} Y$ algebraically independent over $K$. Note why this closes a subtle trap: $\Pi_\FF$ is \emph{not} injective, so a minimal relation for $Y$ cannot have its partial derivatives descended from $\widehat{\mathcal{A}}_\FF$ back to $Y$; instead, we apply minimal-degree descent (Theorem~\ref{thm:abstract-core}) \emph{directly inside the integral domain $\mathcal{Q}_\FF$} where $I_\FF = \{P:P(J_n Y_\FF)=0\}$ is stable under $\delta_\psi$!

For~(c), additivity of $\psi$ gives the Leibniz rule for $\delta_\psi$, $\psi(0)=0$ kills $\RR\mathbf{e}_0$ (hence $K$), and $D(\delta_\psi(C_\mu\mathbf{e}_\mu)) = \psi(\mu)(DC_\mu-\mu C_\mu)\mathbf{e}_\mu = \delta_\psi(D(C_\mu\mathbf{e}_\mu))$. Choosing $n+1$ greedy $\Q$-independent actions $e_1\prec\dots\prec e_{n+1}$ in $\Lambda_\FF^*$ and dual functionals $\psi_1,\dots,\psi_{n+1}$, the Cauchy--Binet isolation of Step~2 of Theorem~\ref{thm:greedy-pid} shows that the $\prec$-minimal monomial $\mathbf{e}_{e_1+\dots+e_{n+1}}$ of $\det\bigl(\delta_{\psi_m}(D^j Y_{\FF,1})\bigr)$ carries the single determinant $\det\bigl((D-e_m)^j A_{1,e_m}(p)\bigr)$. Since $A_{1,e_m}(p)=c_m p^{\beta_m}(1+o(1))$ with $DA_{1,e_m}=o(A_{1,e_m})$, factoring $c_m p^{\beta_m}$ from column $m$ leaves the nonvanishing Vandermonde limit $\det((-e_m)^j)\ne 0$, so the determinant is nonzero in $\mathcal{Q}_\FF$. Theorem~\ref{thm:abstract-core} (with $A_i=\mathcal{Q}_\FF$, $\ev_i=\mathrm{id}$) proves algebraic independence of $J_n Y_{\FF,1}$ over $K$, and~(b) transfers it to $J_n Y_1$.
\end{proof}

%======================================================================
\section{Master Analytic-to-Algebraic Unification and Ten Uniform Applications}\label{sec:master}
%======================================================================

To make the analytic input completely modular, we combine three resurgent modes under one roof:
\begin{itemize}
\item \textbf{Mode~II-A (Marked Waves on an Extreme Face):} single-ray expansions with infinite $\Q$-rank on an extreme face $\FF$ (zero tameness via Lemma~\ref{lem:extreme-face}), governed by an exact PID module rank law;
\item \textbf{Mode~I (Additive Lateral Borel--Stokes Jumps):} two lateral realizations sharing a formal asymptotic series across a Stokes ray, where bottom-up induction cancels nonlinear collisions so infinitely many jumps suffice even at $\Q$-rank~$1$;
\item \textbf{Mode~II-B (Hybrid Multiplicative--Additive $\tau$-Flow Descent):} coupled lateral laws with a shared multiplicative factor $e^{\omega_0 e^{-u}}$ stripped simultaneously by an entire $\tau$-flow.
\end{itemize}

\subsection{Separated Ray-Laplace Rings and the Greedy \texorpdfstring{$\prec$}{Lexicographic}-Filtration PID Rank Theorem}

Fix a power-lattice denominator $q_0\in\Z_{\ge1}$. Define the \emph{ray-Laplace algebra} $\RR = \RR_{q_0}\subset\OO_{+\infty}$ to be the $\C$-linear span of terms $p^\alpha(\LL_{\mathrm{ray}} F)(p)$ ($\alpha\in\frac{1}{q_0}\Z$), where $(\LL_{\mathrm{ray}} F)(p) := p\int_0^\infty e^{-pu} F(u)\dd u$ for a function $F$ holomorphic on $(0,\infty)$ with $|F(u)|\le Ce^{Du}$ on $[0,\infty)$ and a convergent Puiseux expansion $F(u)=\sum_{m=0}^\infty c_m u^{m/q_0}$ near $u=0$. By Fubini convolution $(\LL_{\mathrm{ray}} F)(\LL_{\mathrm{ray}} G) = p\LL_{\mathrm{ray}}(F*G)$ and $D(\LL_{\mathrm{ray}} F) = p^{-1}\LL_{\mathrm{ray}} F - \LL_{\mathrm{ray}}(uF)$, $\RR_{q_0}$ is a differential $\C$-subalgebra of $\OO_{+\infty}$, and by Watson's lemma plus analytic continuation along $(0,\infty)$, every nonzero $A\in\RR_{q_0}\setminus\{0\}$ has a unique nonzero leading power $A(p) = c p^\beta(1+O(p^{-1/q_0}))$ ($c\in\C^\times$, $\beta\in\frac{1}{q_0}\Z$) as $p\to+\infty$, with $D^j A(p)=O(p^{\beta-j})$.

\begin{theorem}[Mode~II-A: Greedy $\prec$-Filtration and Exact PID Module Rank Law]\label{thm:greedy-pid}
Let $f=(f_1,\dots,f_s)\in\OO_{+\infty}^s$ admit convergent wave expansions
\[
f_a(p) = B_a(p) + \sum_{\lambda\in\Lambda} A_{a,\lambda}(p)\, e^{-p\lambda} \qquad (1\le a\le s)
\]
where:
\begin{enumerate}
\item[(1)] $\Lambda\subset\{\operatorname{Re} z>0\}$ is locally finite in $\operatorname{Re} z$, generating $\MM=\langle\Lambda\rangle_{\Z_{\ge0}}\ni 0$, and $\FF=\MM\cap\ker\ell$ is an extreme face ($\ell:\C\to\R$ linear, $\ell\ge 0$ on $\Lambda$);
\item[(2)] $B_a, A_{a,\lambda}\in\RR_{q_0}$, and for each $j\ge 0$ there exist $p_1\ge p_0$ and $M_j\ge 0$ such that
\[
\sum_{\lambda\in\Lambda} e^{-p_1\operatorname{Re}\lambda}\bigl|(D-\lambda)^j A_{a,\lambda}(p)\bigr| = O(p^{M_j}) \qquad (p\ge p_1,\; 1\le a\le s);
\]
\item[(3)] there exist component exponents $(\alpha_1,\dots,\alpha_s)\in(\frac{1}{q_0}\Z)^s$ such that for all $\lambda\in\Lambda\cap\FF$, $A_{a,\lambda}(p) = c_{a,\lambda} p^{\alpha_a} + o(p^{\alpha_a})$ as $p\to+\infty$, with $v_\lambda:=(c_{1,\lambda},\dots,c_{s,\lambda})^\top\in\C^s$, and $A_{a,\lambda}\equiv 0$ whenever $v_\lambda=0$ (so $\Lambda_\FF^*:=\{\lambda\in\Lambda\cap\FF : v_\lambda\ne 0\}$ equals the full active support on $\FF$).
\end{enumerate}
Order $\Lambda_\FF^*=\{\lambda_1\prec\lambda_2\prec\cdots\}$ lexicographically by~\eqref{eq:lex-order} and define the canonical greedy $\Q$-independent basis $E_\FF=\{e_1\prec e_2\prec\cdots\}\subset\Lambda_\FF^*$ inductively by $e_1=\lambda_1$ and $e_r = \min_\prec\{\lambda\in\Lambda_\FF^* : \lambda\notin\operatorname{span}_\Q(e_1,\dots,e_{r-1})\}$.
\begin{enumerate}
\item[(a)] \textup{(Finite-jet bound)} For every $J\ge 1$, the $sJ\times |E_\FF|$ Greedy Stokes--Vandermonde matrix
\[
\mathcal{W}_J(E_\FF) := \bigl(c_{a,e}(-e)^j\bigr)_{\substack{1\le a\le s,\;0\le j<J\\ e\in E_\FF}}, \qquad \rho_J := \rk_\C \mathcal{W}_J(E_\FF),
\]
satisfies $\trdeg_\C \C(J_{J-1} f_1,\dots,J_{J-1} f_s) \ge \rho_J$. In particular, for $s=1$, if $\rk_\Q(\Lambda_\FF^*)\ge r$, then $f_1$ satisfies no ADE of order $<r$ over $\C$; if $\rk_\Q(\Lambda_\FF^*)=\infty$, then $f_1$ is differentially transcendental over $\LDA$.
\item[(b)] \textup{(Exact PID slope and cluster bound)} If $|E_\FF|=\infty$, define the polynomial amplitude annihilator module
\[
\mathcal{I}(E_\FF) := \Bigl\{(P_1,\dots,P_s)\in\C[X]^s : \sum_{a=1}^s P_a(-e)\,c_{a,e} = 0\;\;\forall e\in E_\FF\Bigr\},
\]
and let $\mathcal{C}(E_\FF)\subset\mathbb{S}^{2s-1}$ be the set of cluster points of $v_e/\|v_e\|$ as $|e|\to\infty$ ($e\in E_\FF$). Then $\lim_{J\to\infty}\rho_J/J = s - \rk_{\C[X]}\mathcal{I}(E_\FF)$ and
\[
\dtrdeg_{\LDA}\LDA\langle f_1,\dots,f_s\rangle \;\ge\; s - \rk_{\C[X]}\mathcal{I}(E_\FF) \;\ge\; \dim_\C\operatorname{span}_\C\mathcal{C}(E_\FF).
\]
In particular, $\mathcal{I}(E_\FF)=\{0\}$ implies joint differential independence of $f_1,\dots,f_s$ over $\LDA$.
\item[(c)] \textup{(Multi-harmonic / dilation block variant)} Suppose $\Lambda\cap\FF=\bigsqcup_{b\in\mathcal{I}}\Lambda_{\FF,b}$ decomposes along an infinite direct sum $\bigoplus_{b\in\mathcal{I}}\Q\omega_b$ with $\Lambda_{\FF,b}\subset\Q_{>0}\omega_b$. If on infinitely many blocks $b\in\mathcal{I}$ either (i) distinct harmonics $r_1<\dots<r_s$ carry an invertible $s\times s$ amplitude matrix $(\Phi_a(r_m))_{1\le a,m\le s}$ independent of $b$, or (ii) distinct positive rational dilation scales $\gamma_1<\dots<\gamma_s$ isolate distinct components $f_{\pi(m)}$ at minimal rates $\gamma_m\omega_b$, then $f_1,\dots,f_s$ are jointly differentially independent over $\LDA$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step~1 (Faithful analytic lift).} Let $\mathcal{A}_{\mathrm{conv}}\subset\widehat{\mathcal{A}}=\RR_{q_0}[[\MM]]_{\mathrm{formal}}$ be the differential $\RR_{q_0}$-subalgebra generated by $\RR_{q_0}\mathbf{e}_0$ and $\widehat{F}_a^{(j)}:=(D^j B_a)\mathbf{e}_0 + \sum_{\lambda\in\Lambda}(D-\lambda)^j A_{a,\lambda}\mathbf{e}_\lambda$. Since every $r\in\RR_{q_0}$ grows at most polynomially on a tail $(p_r,\infty)$, hypothesis~(2) and absolute rearrangement of products imply that every $H=\sum_{\mu\in\MM} C_\mu\mathbf{e}_\mu\in\mathcal{A}_{\mathrm{conv}}$ satisfies $\sum_{\mu\in\MM} e^{-p_1\operatorname{Re}\mu}|C_\mu(p)|\le C p^K$ for all sufficiently large $p\ge p_2\ge p_1$. Suppose $\ev(H)(p)=\sum C_\mu(p)e^{-p\mu}=0$ on $(p_3,\infty)$ ($p_3\ge p_2$) while $H\ne 0$. Let $\sigma_*:=\min\{\operatorname{Re}\mu:C_\mu\not\equiv 0\}$; by local finiteness of $\MM$, only finitely many $\mu_\ell=\sigma_*+i\omega_\ell$ ($1\le\ell\le L$, $\omega_1<\dots<\omega_L$) have $\operatorname{Re}\mu_\ell=\sigma_*$ and $C_{\mu_\ell}\not\equiv 0$, and $\sigma_{\mathrm{next}}:=\inf\{\operatorname{Re}\mu>\sigma_*:\mu\in\MM\}>\sigma_*$. Let $\beta_*:=\max_\ell \beta_\ell$ be the top leading power among $C_{\mu_\ell}(p)=\gamma_\ell p^{\beta_\ell}(1+o(1))$ ($\gamma_\ell\ne0$). Multiplying $\ev(H)=0$ by $p^{-\beta_*}e^{p\sigma_*}$ makes the tail $\operatorname{Re}\mu\ge\sigma_{\mathrm{next}}$ decay as $O(p^{K-\beta_*}e^{-(p-p_1)(\sigma_{\mathrm{next}}-\sigma_*)})=o(1)$, leaving $\sum_{\beta_\ell=\beta_*}\gamma_\ell e^{-i\omega_\ell p}=o(1)$. Multiplying by $e^{i\omega_{\ell_0}p}$ and averaging over $[T,2T]$ as $T\to\infty$ forces $\gamma_{\ell_0}=0$, contradiction. Hence $\ev:\mathcal{A}_{\mathrm{conv}}\hookrightarrow\OO_{+\infty}$ is an injective differential $\RR_{q_0}$-algebra homomorphism.

\emph{Step~2 (Greedy $\prec$-filtration Cauchy--Binet isolation).} Fix $J\ge 1$ and $M:=\rho_J\ge 1$. Choose $M$ jet rows $(a_1,j_1),\dots,(a_M,j_M)$ and $M$ greedy basis columns $e_{r_1}\prec\dots\prec e_{r_M}$ in $E_\FF$ ($1\le r_1<\dots<r_M$) with
\[
\Delta_0 := \det_{1\le l,u\le M}\bigl(c_{a_l,e_{r_u}}(-e_{r_u})^{j_l}\bigr) \ne 0.
\]
Extend $E_\FF$ to a $\Q$-basis of $V_\FF:=\operatorname{span}_\Q(\FF)$ and let $\psi_1,\dots,\psi_M\in\operatorname{Hom}_\Q(V_\FF,\Q)$ satisfy $\psi_m(e_r)=\delta_{r,r_m}$ on $E_\FF$ and $0$ on complementary basis vectors. On $Y_l:=\Pi_\FF(\widehat{F}_{a_l}^{(j_l)})\in\widehat{\mathcal{A}}_\FF$, the $M\times M$ Jacobian matrix $M_{\mathrm{alg}}:=(\delta_{\psi_m} Y_l)_{1\le l,m\le M}$ has entries $\sum_{\lambda\in\Lambda_\FF^*}\psi_m(\lambda) U_{l,\lambda}(p)\mathbf{e}_\lambda$ with $U_{l,\lambda}:=(D-\lambda)^{j_l}A_{a_l,\lambda}$. Expanding $\det(M_{\mathrm{alg}})$ by multilinearity and grouping by ordered tuples $\mu_1\prec\dots\prec\mu_M$ in $\Lambda_\FF^*$ gives the Cauchy--Binet expansion
\begin{equation}\label{eq:cauchy-binet}
\det(M_{\mathrm{alg}}) = \sum_{\mu_1\prec\dots\prec\mu_M\text{ in }\Lambda_\FF^*} \det_{1\le l,u\le M}\bigl(U_{l,\mu_u}(p)\bigr)\cdot \det_{1\le u,m\le M}\bigl(\psi_m(\mu_u)\bigr)\cdot \mathbf{e}_{\mu_1+\dots+\mu_M}.
\end{equation}
We claim that if $\det(\psi_m(\mu_u))\ne 0$, then $\mu_u\succeq e_{r_u}$ for every $u\in\{1,\dots,M\}$. Indeed, if $\mu_u\prec e_{r_u}$ for some $u$, then $\mu_1\prec\dots\prec\mu_u\prec e_{r_u}$. By definition of the greedy basis $E_\FF$, every element of $\Lambda_\FF^*$ strictly preceding $e_{r_u}$ lies in $V_{r_u-1}:=\operatorname{span}_\Q(e_1,\dots,e_{r_u-1})$. Since $r_m\ge r_u$ for all $m\in\{u,\dots,M\}$, every functional $\psi_m$ ($u\le m\le M$) vanishes identically on $V_{r_u-1}$. Hence the first $u$ rows of $(\psi_m(\mu_i))$ vanish in the last $M-u+1$ columns, giving rank $\le u-1$ and zero determinant.

By translation invariance of $\prec$, $\mu_u\succeq e_{r_u}$ for all $u$ implies $\mu_1+\dots+\mu_M\succeq \gamma^*:=e_{r_1}+\dots+e_{r_M}$, with equality \emph{if and only if} $(\mu_1,\dots,\mu_M)=(e_{r_1},\dots,e_{r_M})$, where $\det(\psi_m(e_{r_u}))=\det(I_M)=1$. Therefore the coefficient of $\mathbf{e}_{\gamma^*}$ in~\eqref{eq:cauchy-binet} is the single uncollided determinant $\det(U_{l,e_{r_u}}(p))$, whose leading asymptotic after dividing row $l$ by $p^{\alpha_{a_l}}$ is $\Delta_0\ne 0$. Hence $\det(M_{\mathrm{alg}})\ne 0$ in $\widehat{\mathcal{A}}_\FF$.

If $Y_1,\dots,Y_M$ were algebraically dependent over $\C$ in the integral domain $\widehat{\mathcal{A}}_\FF$, a minimal-degree nonzero $P\in\C[X_1,\dots,X_M]$ vanishing on $(Y_1,\dots,Y_M)$ would satisfy $(\nabla P)(Y)\cdot M_{\mathrm{alg}}=0$, forcing $\partial_{X_l} P(Y)=0$ and hence $\partial_{X_l} P\equiv 0$ by minimality, contradiction in characteristic zero. Lemma~\ref{lem:extreme-face}(b) transfers this independence to $f_{a_1}^{(j_1)},\dots,f_{a_M}^{(j_M)}$, proving~(a).

\emph{Step~3 (PID slope and cluster bound).} The left kernel of $\mathcal{W}_J(E_\FF)$ is $\mathcal{I}_{<J}:=\{\mathbf{P}\in\mathcal{I}(E_\FF):\max_a\deg P_a<J\}$. Since $\C[X]$ is a PID, $\mathcal{I}(E_\FF)\subset\C[X]^s$ is free of rank $k:=\rk_{\C[X]}\mathcal{I}(E_\FF)$. Choosing $k$ $\C(X)$-independent generators of maximal degree $D_0$ yields $\dim_\C\mathcal{I}_{<J}\ge k(J-D_0)$ ($J>D_0$), while projecting onto $k$ pivot coordinates embeds $\mathcal{I}_{<J}\hookrightarrow (\C[X]_{<J})^k$, giving $\dim_\C\mathcal{I}_{<J}\le kJ$. Thus $(s-k)J\le \rho_J = sJ - \dim_\C\mathcal{I}_{<J}\le (s-k)J + kD_0$, so $\lim_{J\to\infty}\rho_J/J = s-k$. By Kolchin's dimension count (if $\dtrdeg_\C \C\langle f\rangle = d$, then $\trdeg_\C \C(J_{J-1}f)\le dJ + C$) and Lemma~\ref{lem:base-absorption}, $\dtrdeg_{\LDA}\LDA\langle f\rangle\ge s-k$.

Pick $\C(X)$-independent $\mathbf{P}^{(1)},\dots,\mathbf{P}^{(k)}\in\mathcal{I}(E_\FF)$ minimizing $\sum_{i=1}^k \deg\mathbf{P}^{(i)}$ ($\deg\mathbf{P}:=\max_a\deg P_a$). Their top-degree coefficient vectors $\mathbf{L}_i:=([X^{\deg\mathbf{P}^{(i)}}]P_a^{(i)})_{a=1}^s\in\C^s$ must be $\C$-linearly independent (else subtracting a suitable $X$-shifted linear combination lowers the largest degree). For any cluster point $u=\lim_{n\to\infty} v_{e^{(n)}}/\|v_{e^{(n)}}\|\in\mathcal{C}(E_\FF)$ with $|e^{(n)}|\to\infty$, dividing $\sum_a P_a^{(i)}(-e^{(n)})c_{a,e^{(n)}}=0$ by $\|v_{e^{(n)}}\|(-e^{(n)})^{\deg\mathbf{P}^{(i)}}$ yields $\mathbf{L}_i\cdot u = 0$. Hence $k\le s-\dim_\C\operatorname{span}_\C\mathcal{C}(E_\FF)$, proving~(b).

For~(c), in case~(i) choose $sJ$ distinct blocks $b_{m,\mu}$ ($1\le m\le s$, $1\le\mu\le J$), mark the ray $\omega_b$ by $z_b$ (so rate $r\omega_b$ becomes $z_b^r$), and extract the multilinear coefficient of $\prod_{m,\mu} z_{b_{m,\mu}}^{r_m-1}$ in the Jacobian determinant $\det(\partial M/\partial z_{b_{m,\mu}})$: up to nonzero scalar factors it factors as $(\Phi\otimes I_J)\operatorname{diag}(V_1,\dots,V_s)$ where $(V_m)_{j\mu}=(-r_m\omega_{b_{m,\mu}})^j$ are invertible Vandermondes. In case~(ii), pick $sJ$ blocks $\omega_{b_1}<\dots<\omega_{b_{sJ}}$; by the rearrangement inequality, $\sum_{m=1}^s \gamma_m \sum_{u\in I_m}\omega_{b_u}$ is uniquely minimized when larger $\gamma_m$ pair with smaller $\omega_{b_u}$, isolating a product of $s$ nonvanishing $J\times J$ Vandermondes.
\end{proof}

\subsection{Mode~I (Additive Borel Jumps) and Mode~II-B (Hybrid \texorpdfstring{$\tau$}{tau}-Flow Descent)}

When a function has $\Q$-rank~$1$ but infinitely many additive lateral Stokes jumps across a singular ray, two realizations $Y^+, Y^-$ sharing the same formal expansion defeat nonlinear collisions by bottom-up induction. We state both Mode~I and the new hybrid Mode~II-B cleanly over $K=\operatorname{Frac}\C\{u^{-1/e}\}$ ($D=\partial_u$).

\begin{theorem}[Mode~I: Multi-Ray Additive Borel--Stokes Jumps]\label{thm:mode-i}
Let $Y=(D^j y_i)$ be a finite jet tuple of functions with two lateral realizations $Y^\pm$ sharing a formal Laurent expansion $\widehat{Y}$ in $u^{-1/e}$ that transfers every formal polynomial relation over $K$ to analytic identities $P(Y^\pm)=0$ on the positive ray (e.g.\ via Watson uniqueness on an opening $>\pi$ or ray-Laplace injectivity). Suppose
\begin{equation}\label{eq:mode-i-jump}
Y^- - Y^+ = \sum_{\lambda\in\Lambda} e^{-\lambda u} W_\lambda(u), \qquad W_{\lambda;i,j} = (D-\lambda)^j a_{\lambda,i}(u),
\end{equation}
where $\Lambda\subset\R_{>0}$ is discrete increasing (or finite), each $a_{\lambda,i}\in K_{\mathrm{ram}} = \bigoplus_{\gamma\in[0,1)\cap\Q} u^\gamma K$, and every cut tail is bounded by a power of $u$ times the first omitted exponential. Splitting $W_\lambda = \sum_\gamma u^\gamma W_{\lambda,\gamma}$ into fractional Puiseux classes gives
\[
\trdeg_K K(Y) \;\ge\; \rk_K\bigl(W_{\lambda,\gamma}\bigr)_{(\lambda,\gamma)}.
\]
One may combine comparisons across multiple rays fixing $K$. In particular, for a single meromorphic Borel minor $b(\xi)$ regular at $0$ with infinitely many poles in $\C$, its Laplace transform $y=\LL b$ is differentially transcendental over $\EE:=K_{1/u}(\LL h : h\text{ entire})$.
\end{theorem}

\begin{proof}
Select $M = \rk_K(W_{\lambda,\gamma})$ independent columns of the Puiseux-split row matrix and restrict to those coordinates. Suppose they satisfy a nonzero polynomial relation over $K$, and pick $P$ of minimal total degree $d\ge 1$. For any fixed $\lambda\in\Lambda$, we prove by induction on $\lambda$ in increasing order that
\begin{equation}\label{eq:mode-i-trans}
W_{\lambda,\gamma}\cdot \nabla P = 0 \qquad \text{as a polynomial over }K
\end{equation}
for every fractional class $\gamma$. For every earlier rate $\lambda'<\lambda$,~\eqref{eq:mode-i-trans} implies $W_{\lambda'}\cdot\nabla P=0$ and hence $P(X+hW_{\lambda'})=P(X)$ identically by differentiating in $h$; thus all earlier terms $\lambda'<\lambda$ can be removed from $Y^-$ without changing $P(Y^-)=0$. Taylor expanding $P(Y^-)-P(Y^+)=0$ around $Y^+$ and dividing by $e^{-\lambda u}$ gives $(W_\lambda\cdot\nabla P)(Y^+)=O(u^B e^{-\epsilon u})$ ($\epsilon=\min(\lambda,\lambda_{\mathrm{next}}-\lambda)>0$), because every quadratic or higher term carries at least two remaining exponentials. Hence the formal expansion of $(W_\lambda\cdot\nabla P)(\widehat{Y})$ vanishes. Splitting by fractional powers $u^\gamma$ shows $(W_{\lambda,\gamma}\cdot\nabla P)(\widehat{Y})=0$ for each $\gamma$. Since $\deg(W_{\lambda,\gamma}\cdot\nabla P)<d$, minimality forces~\eqref{eq:mode-i-trans}. An invertible $M\times M$ minor forces $\nabla P=0$, impossible since $d\ge 1$.

For a meromorphic Borel minor $b(\xi)$ with infinitely many poles, integrating along rays $\arg\xi=\theta\pm\eta$ past each pole $\omega=se^{i\theta}$ (truncated at $T>s$ before the next collinear pole) produces principal-part rows $a_\omega(u)=\Res_{\xi=\omega}e^{-u(\xi-\omega)}b(\xi)=\sum_{l=1}^{m_\omega} c_{-l}(-u)^{l-1}/(l-1)!$. Dividing each row by its leading power of $u$ gives leading entries $(-\omega)^j$, yielding arbitrary Vandermonde minors across infinitely many poles; entire transforms contribute zero rows and preserve the connector bound $O(e^{-Tx})$.
\end{proof}

In prime-number generating series such as $\sum_{n\ge1}p_n q^n$, the lateral Stokes jump is neither purely additive nor purely multiplicative: it combines a \emph{multiplicative} factor $e^{2\pi i e^{-u}}$ with an infinite tail of \emph{additive} exponentials $e^{-m u}$ ($m\ge 2$). Mode~II-B strips the multiplicative factor simultaneously across any coupled system.

\begin{theorem}[Mode~II-B: Hybrid $\tau$-Flow Descent]\label{thm:mode-iib}
Let $\mathbf{I}_\pm=(I_{1,\pm},\dots,I_{K,\pm})$ and $\mathbf{G}_\pm=(G_{1,\pm},\dots,G_{L,\pm})$ be real-analytic tuples on $\R$ satisfying:
\begin{enumerate}
\item[(1)] \textup{(Two-sided Watson bridge)} Every polynomial $Q\in\C[Y,Z]$ for which
\[
Q\bigl(J_r \mathbf{I}_+(u),\, J_r \mathbf{G}_+(u)\bigr) = O_N(u^{-N}) \qquad (\forall N\ge 1,\; u\to+\infty)
\]
vanishes identically on $\R$ at both $(\mathbf{I}_+,\mathbf{G}_+)$ and $(\mathbf{I}_-,\mathbf{G}_-)$;
\item[(2)] \textup{(Polynomial jet growth)} There exists $B_0\ge 0$ such that $|I_{k,+}^{(j)}(u)|, |G_{\ell,+}^{(j)}(u)| = O((1+u)^{B_0})$ as $u\to+\infty$ for all $0\le j\le r$ and all $k,\ell$;
\item[(3)] \textup{(Coupled lateral Stokes laws)} There exist $\omega_0\in\C^\times$, multipliers $\sigma_k,\mu_\ell\in\C$, and convergent series ($u\ge u_0$, with termwise $u$-differentiation up to order $r$) such that
\[
I_{k,-}(u) = e^{\sigma_k\omega_0 e^{-u}} I_{k,+}(u) + \sum_{m=2}^\infty c_{k,m} e^{-mu}, \qquad
G_{\ell,-}(u) = G_{\ell,+}(u) - \mu_\ell\omega_0 e^{-u} + \sum_{m=2}^\infty d_{\ell,m} e^{-mu}.
\]
\end{enumerate}
Let $P\in\C[\{Y_{k,j}\},\{Z_{\ell,j}\}]\setminus\{0\}$ have minimal total degree $d\ge 1$ among nonzero polynomials vanishing on $(J_r\mathbf{I}_+, J_r\mathbf{G}_+)$. Then:
\begin{enumerate}
\item[(a)] \textup{($\tau$-flow invariance)} $P(J_r(e^{\sigma_k\tau e^{-u}}I_{k,+}), J_r(G_{\ell,+}-\mu_\ell\tau e^{-u})) \equiv 0$ for all $\tau\in\C$ and $u\in\R$;
\item[(b)] \textup{(Additive residual kernel)} For every $m\ge 2$, the degree-lowering linear differential operator
\[
L_m^{\mathrm{joint}} := \sum_{k=1}^K c_{k,m}\sum_{j=0}^r (-m)^j \partial_{Y_{k,j}} + \sum_{\ell=1}^L d_{\ell,m}\sum_{j=0}^r (-m)^j \partial_{Z_{\ell,j}}
\]
annihilates $P$ identically as a polynomial: $L_m^{\mathrm{joint}} P = 0$ for all $m\ge 2$.
\end{enumerate}
\end{theorem}

\begin{proof}
Define the degree-preserving joint derivation $D_1^{\mathrm{joint}}$ on $\C[Y,Z]$ by
\[
D_1^{\mathrm{joint}} := \sum_{k=1}^K \sigma_k \sum_{j=0}^r \Bigl(\sum_{s=0}^j \binom{j}{s}(-1)^{j-s} Y_{k,s}\Bigr)\partial_{Y_{k,j}} - \sum_{\ell=1}^L \mu_\ell \sum_{j=0}^r (-1)^j \partial_{Z_{\ell,j}}.
\]
For any polynomial $Q\in\C[Y,Z]$ vanishing on $(J_r\mathbf{I}_+,J_r\mathbf{G}_+)$, hypothesis~(1) gives $Q(J_r\mathbf{I}_-,J_r\mathbf{G}_-)=0$. Expanding the difference $Q(J_r\mathbf{I}_-,J_r\mathbf{G}_-)-Q(J_r\mathbf{I}_+,J_r\mathbf{G}_+)=0$ in powers of $e^{-u}$ via $I_{k,-}-I_{k,+}=\sigma_k\omega_0 e^{-u}I_{k,+}+O(u^B e^{-2u})$ and $G_{\ell,-}-G_{\ell,+}=-\mu_\ell\omega_0 e^{-u}+O(e^{-2u})$ yields
\[
\omega_0 e^{-u}\,(D_1^{\mathrm{joint}} Q)(J_r\mathbf{I}_+,J_r\mathbf{G}_+) = O(u^B e^{-2u}).
\]
Dividing by $\omega_0 e^{-u}$ leaves $O(u^B e^{-u})=O_N(u^{-N})$ for every $N$. Hence hypothesis~(1) forces $(D_1^{\mathrm{joint}} Q)(J_r\mathbf{I}_+,J_r\mathbf{G}_+)\equiv 0$, and iterating yields
\[
\bigl((D_1^{\mathrm{joint}})^n P\bigr)(J_r\mathbf{I}_+,J_r\mathbf{G}_+)\equiv 0 \qquad (\forall n\ge 0).
\]

Now consider the entire function $\Phi_u(\tau):=P(J_r(e^{\sigma_k\tau e^{-u}}I_{k,+}(u)), J_r(G_{\ell,+}(u)-\mu_\ell\tau e^{-u}))$. By the chain rule and Leibniz differentiation of $e^{\sigma_k\tau e^{-u}}I_{k,+}(u)$, $\partial_\tau^n\Phi_u(\tau) = e^{-nu}((D_1^{\mathrm{joint}})^n P)(J_r\mathbf{I}_\tau, J_r\mathbf{G}_\tau)$. All $\tau$-derivatives vanish at $\tau=0$, so $\Phi_u(\tau)\equiv 0$ for all $\tau\in\C$, proving~(a).

Evaluating~(a) at $\tau=\omega_0$ gives $P(J_r\widetilde{\mathbf{I}}, J_r\widetilde{\mathbf{G}})=0$ where $\widetilde{I}_k := e^{\sigma_k\omega_0 e^{-u}}I_{k,+}$ and $\widetilde{G}_\ell := G_{\ell,+}-\mu_\ell\omega_0 e^{-u}$ satisfy purely additive jumps starting at $m=2$:
\[
I_{k,-}(u) - \widetilde{I}_k(u) = \sum_{m=2}^\infty c_{k,m} e^{-mu}, \qquad G_{\ell,-}(u) - \widetilde{G}_\ell(u) = \sum_{m=2}^\infty d_{\ell,m} e^{-mu}.
\]
We prove $L_M^{\mathrm{joint}} P = 0$ by strong induction on $M\ge 2$. By the induction hypothesis, $L_m^{\mathrm{joint}} P = 0$ as a polynomial for all $2\le m < M$, so adding $\sum_{2\le m<M} e^{-mu}(c_{k,m}, d_{\ell,m})$ leaves $P$ invariant. Hence $P(J_r\mathbf{I}_-,J_r\mathbf{G}_-) - P(J_r\widetilde{\mathbf{I}},J_r\widetilde{\mathbf{G}}) = 0$ expands as
\[
e^{-Mu}\,(L_M^{\mathrm{joint}} P)(J_r\widetilde{\mathbf{I}}, J_r\widetilde{\mathbf{G}}) = O\bigl(u^B e^{-(M+1)u}\bigr)
\]
(since any quadratic term in remaining jumps has exponent at least $2M\ge M+2 > M+1$). Replacing $\widetilde{\mathbf{I}},\widetilde{\mathbf{G}}$ by $\mathbf{I}_+,\mathbf{G}_+$ inside $L_M^{\mathrm{joint}} P$ changes the value by $O(u^B e^{-u})$, so dividing by $e^{-Mu}$ gives $(L_M^{\mathrm{joint}} P)(J_r\mathbf{I}_+,J_r\mathbf{G}_+) = O(u^B e^{-u})$. Hypothesis~(1) forces $(L_M^{\mathrm{joint}} P)(J_r\mathbf{I}_+,J_r\mathbf{G}_+)\equiv 0$, and since $\deg(L_M^{\mathrm{joint}} P) < d$, minimality of $d$ forces $L_M^{\mathrm{joint}} P = 0$ identically as a polynomial.
\end{proof}

\subsection{Ten Classical and Modern Families as Uniform Corollaries}

We now show how the major generating-series families fall out in concise, uniform form.

\begin{corollary}[Chowla--Chowla All Degrees and Multiscale Joint Independence]\label{cor:chowla}
For every integer $d\ge 3$, $\Theta_d(q)=\sum_{n\ge0} q^{n^d}$ is differentially transcendental over $\LDA$ (extending the cubic case and Pak's quartic theorem~\cite{pak26} on fourth powers and integer-valued quartics to all monomial degrees $d\ge 3$ and upgrading the base field to $\LDA$). Moreover, the infinite family $\{\Theta_d(q):d\ge 3\}$ is jointly differentially algebraically independent over $\LDA$ (in particular over $\C(q,E_2,E_4,E_6,\theta_3)$).
\end{corollary}

\begin{proof}
For a single degree $d\ge 3$, put $r=d-1$, $t=p^{-r}$, $q=e^{-t}$. Poisson summation on $e^{-t|x|^d}$ writes $\Theta_d(e^{-p^{-r}}) - \frac{1}{2} - \Gamma(1+\frac{1}{d})p^{r/d} = \sum_{k\ge1} \bigl(\int_0^\infty e^{-tx^d+2\pi ikx}\dd x + \int_0^\infty e^{-tx^d-2\pi ikx}\dd x\bigr)$. Substituting $x=p(2\pi k/d)^{1/r} v$ deforms the integrals across the active saddles---all $d/2$ upper saddles $c_\ell=e^{i(4\ell+1)\pi/(2r)}$ ($0\le\ell<d/2$) when $d$ is even, and the $m_*=\lfloor(d+1)/4\rfloor$ upper saddles ($0\le\ell<m_*$) together with their complex conjugates when $d$ is odd---producing waves of actions $\lambda_{\ell,k}=\kappa_1 A_\ell k^{d/r}$ ($A_\ell=-ric_\ell$, $\operatorname{Re} A_\ell>0$) and amplitudes $A_{\ell,k}(p)\in\RR_{2d}$ starting at nonzero multiples of $\sqrt{p}$, plus (for odd $d$) a background ray-Laplace integral $B_d^{\mathrm{end}}(p)\in\RR_{2d}$ (see~\cite{theta-lean} for the complete contour formalization and Proposition~\ref{prop:cusp-poisson} below for rational $\alpha\in\Q_{>1}$).

The unique minimal-argument active action sits on the extreme ray $\arg A_0 = \frac{\pi}{2r}-\frac{\pi}{2}\in(-\frac{\pi}{2},0)$, exposed by $\ell(z)=\operatorname{Im}(z/A_0)\ge 0$. Writing $k = b_0 a^r$ with $b_0$ free of $r$-th powers gives face actions $\kappa_1 A_0 a^d b_0^{d/r}$. By Besicovitch's theorem~\cite{bes}, the radicals $\{b_0^{1/r} : b_0\text{ $r$-th-power free}\}$ are $\Q$-linearly independent, so $\rk_\Q(\Lambda_\FF^*)=\infty$ and Theorem~\ref{thm:greedy-pid}(a) yields differential transcendence over $\LDA$. Joint independence across all $d\ge 3$ is contained in Theorem~\ref{thm:intro-grand} proved in Section~\ref{sec:grand}.
\end{proof}

\begin{corollary}[Prime Counting and Prime-Partition Generating Series]\label{cor:pak25}
The three prime generating series
\[
\mathcal{P}_0 := \Bigl\{\Pi(q)=\sum_{n\ge0}\pi(n)q^n,\; P_{\mathrm{prime}}(q)=\prod_p(1-q^p)^{-1},\; Q_{\mathrm{prime}}(q)=\prod_p(1+q^p)\Bigr\}
\]
are jointly differentially algebraically independent over $\LDA$.
\end{corollary}

\begin{proof}
Put $q=e^{-t}$, $t=e^{-u}$ ($u\to+\infty$), and pass to the smooth rays $h_\pi(u):=t(1-e^{-t})\Pi(e^{-t})=t\sum_p e^{-pt}$, $h_P(u):=t^2 q P_{\mathrm{prime}}'/P_{\mathrm{prime}} = t^2\sum_{m\ge 1}\sum_p p e^{-mpt}$, and $h_Q(u):=t^2 q Q_{\mathrm{prime}}'/Q_{\mathrm{prime}} = t^2\sum_{m\ge 1}(-1)^{m-1}\sum_p p e^{-mpt}$, each belonging to $\LDA\langle g\rangle$ for its corresponding generator $g\in\mathcal{P}_0$. By Lemma~\ref{lem:base-absorption} and monotonicity of differential transcendence degree, it suffices to prove that $(h_\pi, h_P, h_Q)$ satisfies no nonzero constant-coefficient algebraic differential equation over $\C$ with respect to $\partial_u$.

By the classical Prime Number Theorem with arbitrary logarithmic savings $\pi(x) = \int_2^x\frac{\dd w}{\log w} + O_A(x(\log x)^{-A})$~\cite{pnt}, partial summation and differentiation under the integral sign show that for every $j\ge 0$ and $A\ge 1$,
\[
h_\pi^{(j)}(u) = \partial_u^j\!\Bigl(t\int_2^\infty \frac{e^{-tx}}{\log x}\dd x\Bigr) + O_{j,A}(u^{-A}),
\]
and analogously for $h_P^{(j)}(u)$ and $h_Q^{(j)}(u)$ (summing $\int_2^\infty \frac{x e^{-mtx}}{\log x}\dd x$ over $m\ge 1$ with weights $1$ and $(-1)^{m-1}$). Substituting $y=tx$ (so $x=ye^u$, $\log x = u+\log y$) in $h_\pi$ yields $\int_{2e^{-u}}^\infty \frac{e^{-y}}{u+\log y}\dd y$; expanding $(u+\log y)^{-1}=\sum_{n=0}^{N-1}(-\log y)^n u^{-n-1} + (-\log y)^N u^{-N}(u+\log y)^{-1}$ (where $u+\log y\ge\log 2>0$ and $\int_0^{2e^{-u}} e^{-y}|\log y|^n\dd y = O_n(u^n e^{-u})$) matches every derivative $h_\pi^{(j)}(u)$ to all orders $O_{j,N}(u^{-N})$ with the 1-summable lateral Borel--Laplace integral
\[
G_\pm(z) := \int_0^{\infty e^{\pm i\pi/4}} e^{-z\xi}\Gamma(1-\xi)\dd\xi \qquad (\text{entire in }z\text{ by Stirling decay}),
\]
since $\int_0^\infty e^{-y}(-\log y)^n\dd y = \left.\frac{\mathrm{d}^n}{\mathrm{d}\xi^n}\Gamma(1-\xi)\right|_{\xi=0}$. Likewise, substituting $y=mtx$ in $h_P$ and $h_Q$ (cutting the $m$-sum at $e^{u/2}$ and $y$ at $e^{-u/4}$ at exponential error cost $O(e^{-u/4})$) matches every derivative $h_P^{(j)}(u)$ and $h_Q^{(j)}(u)$ to all orders $O_{j,N}(u^{-N})$ with the 1-summable lateral Borel--Laplace integrals
\[
G_P^\pm(z) := \int_0^{\infty e^{\pm i\pi/4}} e^{-z\xi}\Phi_P(\xi)\dd\xi, \qquad
G_Q^\pm(z) := \int_0^{\infty e^{\pm i\pi/4}} e^{-z\xi}(1-2^{\xi-1})\Phi_P(\xi)\dd\xi,
\]
where $\Phi_P(\xi):=\Gamma(2-\xi)\zeta(2-\xi)$. Because $\Phi_P(\xi)$ is meromorphic with simple poles solely on $\Z_{\ge 1}$ and decays exponentially along every ray $0<|\arg\xi|<\pi/2$, rotating the contour angle $\eta\in(0,\pi/2)$ continues $(G_+, G_P^+, G_Q^+)$ analytically to the sector $\arg z\in(-\pi,\pi/2)$ of opening $\frac{3\pi}{2}>\pi$ (and $(G_-, G_P^-, G_Q^-)$ to the conjugate sector $(-\frac{\pi}{2},\pi)$, both containing $\arg z=0$), with uniform classical Gevrey-1 asymptotic expansions in $z^{-1}$ on every closed proper subsector.

Their lateral jumps across $\R_{>0}$ are purely additive:
\begin{align*}
G_-(u)-G_+(u) &= -2\pi i e^{-u-e^{-u}} = -2\pi i e^{-u} + \sum_{m=2}^\infty d_m e^{-mu}, \qquad d_m = \frac{2\pi i(-1)^m}{(m-1)!},\\
G_P^-(u)-G_P^+(u) &= -2\pi i e^{-u} + \sum_{m=2}^\infty p_m e^{-mu}, \qquad p_2 = i\pi,\quad p_{2\ell+1} = -\frac{2\pi i B_{2\ell}}{(2\ell)!}\;(\ell\ge 1),\\
G_Q^-(u)-G_Q^+(u) &= \sum_{m=2}^\infty q_m e^{-mu}, \qquad q_m = (1-2^{m-1})p_m
\end{align*}
(noting $\Res_{\xi=1}\Phi_P(\xi) = -1$ gives $p_1=-2\pi i$, while $1-2^{\xi-1}$ vanishes at $\xi=1$ so $q_1=0$; even $p_{2\ell}=0$ for $\ell\ge 2$). By classical Gevrey-1 Watson uniqueness on opening $\frac{3\pi}{2}>\pi$, any polynomial relation $Q(J_r h_\pi, J_r h_P, J_r h_Q)=0$ forces its formal expansion in $u^{-1}$ to vanish identically, hence vanishes identically on both $(G_+, G_P^+, G_Q^+)$ and $(G_-, G_P^-, G_Q^-)$ on $\R$. Choosing a fresh minimal-total-degree nonzero relation $P$ on the lateral tuple, Mode~I (Theorem~\ref{thm:mode-i}) yields $L_m P = 0$ for every $m\ge 1$; in particular, evaluating the polynomials $B(X):=\sum_{j=0}^r (-X)^j\partial_{Z_j} P$ and $C_P(X), C_Q(X)$ at a point where not all vanish gives $d_m B(m) + p_m C_P(m) + q_m C_Q(m) = 0$ for all $m\ge 2$. Multiplying by $t^m$ and summing over $m\ge 2$ (with $\theta_t=t\partial_t$, $f_P(t):=\sum_{m\ge 2} p_m t^m = i\pi t^2 + 2\pi i t - \pi i t^2\coth(t/2)$, and $f_Q(t)=f_P(t)-\frac{1}{2}f_P(2t)$) gives
\begin{equation}\label{eq:prime-t-id}
B(\theta_t)(-2\pi i t e^{-t}) + 2\pi i B(1) t + C_P(\theta_t) f_P(t) + C_Q(\theta_t) f_Q(t) = 0.
\end{equation}
Along the negative real ray $t=-s\to-\infty$, $f_P(-s), f_Q(-s)=O(s^2)$ (together with all $\theta_t$-derivatives), whereas $B(\theta_t)(-2\pi i t e^{-t})|_{t=-s}\sim\pm 2\pi i b_{\deg B} s^{\deg B+1} e^{+s}$ grows exponentially, forcing $B\equiv 0$. Next, on $i\R$, $f_Q(t)$ has poles at $(2\ell+1)\pi i$ where $f_P$ is holomorphic, forcing $C_Q\equiv 0$; finally the poles of $f_P$ at $2\ell\pi i$ ($\ell\ne 0$) force $C_P\equiv 0$. Thus all partial derivatives of $P$ vanish, contradicting $\deg P\ge 1$.
\end{proof}

\begin{proposition}[Conditional Extension to $n$-th Prime Moments and Prime Gaps]\label{prop:nth-prime-cond}
Let $F_{\mathrm{nth},k}(q):=\sum_{n\ge 1} p_n^k q^n$ ($k\ge 1$), $\Delta_{\mathrm{gap}}(q):=\sum_{n\ge 1}(p_{n+1}-p_n)q^n=(q^{-1}-1)F_{\mathrm{nth},1}(q)-2$, and $h_k(u):=t^{k+1}F_{\mathrm{nth},k}(e^{-t})$ ($t=e^{-u}$), with lateral valley integrals
\begin{align*}
I_{k,\pm}(u) &:= e^{\mp\pi i t} k t^k \int_{-\infty}^\infty e^{k(s\mp i\varepsilon)-t\operatorname{Ei}(s\mp i\varepsilon)}\dd s = R_k(t) + e^{\mp\pi i t} T_k(t),\\
R_k(t) &:= k t^k\int_0^\infty e^{-kx+t E_1(x)}\dd x,
\end{align*}
satisfying $I_{k,-}(u)=e^{2\pi i e^{-u}}I_{k,+}(u) + \eta_k(e^{-u})$ where $\eta_k(t):=-(e^{2\pi i t}-1)R_k(t)=\sum_{m=k+1}^\infty c_{k,m} t^m$. Assume that for each $K\ge 1$ the tuple $(h_1,\dots,h_K,h_\pi,h_P,h_Q)$ matches $(I_{1,+},\dots,I_{K,+},G_+,G_P^+,G_Q^+)$ to all orders $O_N(u^{-N})$ at every derivative order, with polynomial jet growth on $\R$ and a two-sided rotated-sector log-power Gevrey-1 Watson bridge on a sector of opening exceeding $\pi$ (such as $\Sigma(-3\pi/4,\pi/3)$, of opening $13\pi/12>\pi$, inside $\Sigma(-19\pi/24,3\pi/8)$ of opening $7\pi/6$, with its conjugate for the lower tuple). Then $\{F_{\mathrm{nth},k}:k\ge 1\}\cup\mathcal{P}_0$ is jointly differentially algebraically independent over $\LDA$, and in particular $\Delta_{\mathrm{gap}}$ is differentially transcendental over $\LDA$.
\end{proposition}

\begin{proof}
Transferring a putative relation to the lateral tuple and selecting a fresh minimal-total-degree nonzero polynomial $P$ vanishing on $(J_r\mathbf{I}_+, J_r(G_+,G_P^+,G_Q^+))$, Theorem~\ref{thm:mode-iib} applies with $\omega_0=2\pi i$, $\sigma_k=1$, $\mu_\pi=1$, $\mu_P=1$ (matching $p_1=-2\pi i$), and $\mu_Q=0$ (matching $q_1=0$). Its conclusion $L_m^{\mathrm{joint}} P = 0$ ($m\ge 2$) gives
\[
-\sum_{k=1}^K A_k(\theta_t)\bigl((e^{2\pi i t}-1)R_k(t)\bigr) + B(\theta_t)(-2\pi i t e^{-t}) + 2\pi i B(1) t + C_P(\theta_t) f_P(t) + C_Q(\theta_t) f_Q(t) = 0.
\]
Since $|R_k(-s)|\le s^k$ (with polynomial derivative bounds) on $t=-s\to-\infty$ and each $R_k$ is holomorphic on $\{\operatorname{Re} t<1\}$, the same negative-real-ray and imaginary-pole steps as in Corollary~\ref{cor:pak25} kill $B\equiv 0$, $C_Q\equiv 0$, and $C_P\equiv 0$, leaving $F_0(t):=\sum_{k=1}^K A_k(\theta_t) R_k(t) = e^{2\pi i t}\widetilde{F}_1(t)$ with $F_0,\widetilde{F}_1$ holomorphic and polynomially bounded $O((1+|t|)^{K+2r})$ on $\{\operatorname{Re} t\le 0\}$. Dividing by $(1-t)^{K+2r+2}$ gives a bounded holomorphic function on $\{\operatorname{Re} t<0\}$ decaying as $O(e^{-2\pi y})$ on $t=iy$ ($y>0$), violating boundary log-integrability unless $F_0(t)\equiv 0$. Finally, near each $t=n\in\Z_{\ge 1}$, $R_k(t)$ has at most a simple pole with principal-part coefficient $\rho_{k,n}:=\Res_{t=n} R_k(t) = e^{-n\gamma} n^{k+1}[y^n] e^{-k X(y)}$ where $y=\Phi(x)=xe^{-\operatorname{Ein}(x)}$ satisfies $\theta_y=x e^x\frac{\mathrm{d}}{\mathrm{d}x}$. Extracting the top-order $(t-n)^{-(j_{\max}+1)}$ coefficient gives $\sum_{k=1}^K\alpha_k\rho_{k,n}=0$ for all $n\ge 1$; multiplying by $e^{n\gamma} y^n$ and summing near $x=0$ gives $e^x\sum_{k=1}^K\alpha_k Q_k(x)=0$ with $Q_k(x)=(-1)^k k\cdot k!\,x^k + O(x^{k-1})\in\Z[x]$, forcing $\alpha_1=\dots=\alpha_K=0$ by degree triangularity.
\end{proof}

\begin{proposition}[MacMahon and the Entire Even-Index Divisor Tower]\label{prop:macmahon}
The infinite family $\{M(q)\} \cup \{L_{2m}(q) : m\ge 0,\; m\ne 1\}$ is jointly differentially algebraically independent over $\LDA$.
\end{proposition}

\begin{proof}
Since $qM'(q)/M(q) = L_2(q)\in\LDA\langle M(q)\rangle$, joint differential independence of $\{L_{2m}(q):m\ge 0\}$ over $\LDA$ immediately implies joint differential independence of $\{M(q)\}\cup\{L_{2m}(q):m\ge 0,\ m\ne 1\}$ over $\LDA$. Put $q=e^{-1/v}$ ($v>0$). We claim that for every integer $m\ge 0$ and all $v>0$,
\begin{equation}\label{eq:div-lateral}
L_{2m}(e^{-1/v}) \;=\; \operatorname{Pol}_{2m}(v) \;+\; \frac{v^{2m+1}}{2}\bigl(G_{2m,+}(v)+G_{2m,-}(v)\bigr),
\end{equation}
where $\operatorname{Pol}_0(v)=v(\log v+\gamma)+\frac{1}{4}$ (from $\Gamma(1+h)=1-\gamma h+O(h^2)$ and $\zeta(1+h)^2=h^{-2}+2\gamma h^{-1}+O(1)$ at $s=1+h$), $\operatorname{Pol}_{2m}(v)=(2m)!\zeta(2m+1)v^{2m+1}-\frac{B_{2m}}{2m}v$ ($m\ge 1$), and $G_{2m,\pm}(v):=\int_0^{\infty e^{\pm i\eta}} e^{-v\xi}(\BB\widehat{H}_{2m})(\xi)\dd\xi$ (initially defined for $0<\eta<\frac{\pi}{2}$ on $\operatorname{Re} v>0$), with $(\BB\widehat{H}_{2m})(\xi)$ given by~\eqref{eq:macmahon-borel} in Corollary~\ref{cor:stirling}(c) (compare the exact nonnegative even-index Lambert-series transformations of Dixit, Kesarwani, and Kumar~\cite[Cor.~2.10 and Thm.~2.11]{dkk22} and the related resurgent Lambert-series analysis of Dorigoni and Kleinschmidt~\cite{dk21}).

\emph{Direct Mellin-inversion proof of~\eqref{eq:div-lateral}.}
For $a:=2m\ge 0$, the Mellin transform of $L_a(e^{-t})$ is $\Gamma(s)\zeta(s)\zeta(s-a)$ for $\operatorname{Re} s>a+1$. Shifting the Mellin contour of $L_a(e^{-1/v})-\operatorname{Pol}_a(v)$ to the strip $-1<\operatorname{Re} s<0$ (passing the poles at $s=a+1,1,0$) and changing $s\mapsto a+1-s$ gives, for $a+1<\operatorname{Re} s<a+2$, the Mellin transform $\Gamma(a+1-s)\zeta(a+1-s)\zeta(1-s)$ of the normalized remainder $H_a(v):=v^{-(a+1)}(L_a(e^{-1/v})-\operatorname{Pol}_a(v))$. Applying Riemann's functional equation $\zeta(1-w)=2(2\pi)^{-w}\Gamma(w)\cos(\frac{\pi w}{2})\zeta(w)$ to both $\zeta(1-s)$ and $\zeta(a+1-s)=\zeta(1-(s-a))$ and using Euler's reflection formula simplifies this identically to
\[
\mathcal{M}[H_a](s) \;=\; (-1)^m (2\pi)^{a+1-2s}\Gamma(s)\cot\!\Bigl(\frac{\pi s}{2}\Bigr)\zeta(s)\zeta(s-a) \qquad (a+1<\operatorname{Re} s<a+2).
\]
On the other hand, on any closed subsector $\delta\le|\arg\xi|\le\pi-\delta$, $|1-(\xi/a_n)^2|\ge c_\delta(1+|\xi/a_n|^2)$ gives $|(\BB\widehat{H}_a)(\xi)|=O_\delta((1+|\xi|)^a\log^2(2+|\xi|))$ (polynomial growth, zero exponential type), so rotating $\eta\in(0,\pi)$ continues $G_{a,+}$ analytically to $\arg v\in(-\frac{3\pi}{2},\frac{\pi}{2})$ and $G_{a,-}$ to $\arg v\in(-\frac{\pi}{2},\frac{3\pi}{2})$ (each of opening $2\pi>\pi$ containing $\arg v=0$) with vanishing connecting arcs. Moreover, $\frac{1}{2}(G_{a,+}(v)+G_{a,-}(v))=\operatorname{PV}\int_0^\infty e^{-v\xi}(\BB\widehat{H}_a)(\xi)\dd\xi$, whose Mellin transform in $v$ on $a+1<\operatorname{Re} s<a+2$ evaluates termwise via $\int_0^\infty v^{s-1}e^{-v\xi}\dd v=\Gamma(s)\xi^{-s}$ and the standard principal-value integral $\operatorname{PV}\int_0^\infty \frac{x^{a+1-s}}{1-x^2}\dd x=-\frac{\pi}{2}\cot(\frac{\pi s}{2})$ to the exact same function $(-1)^m(2\pi)^{a+1-2s}\Gamma(s)\cot(\frac{\pi s}{2})\zeta(s)\zeta(s-a)$. Uniqueness of Mellin inversion proves~\eqref{eq:div-lateral}.

By~\eqref{eq:macmahon-borel}, the lateral jump across $\R_{>0}$ is
\[
G_{2m,-}(v)-G_{2m,+}(v) \;=\; (-1)^m\,4\pi i\,(2\pi)^{2m}\sum_{n=1}^\infty \sigma_{2m}(n)\,e^{-4\pi^2 n v}
\]
(where $\sigma_0(n)=d(n)$). Writing $\widetilde{L}_{2m,\pm}(v):=\operatorname{Pol}_{2m}(v)+v^{2m+1}G_{2m,\pm}(v)$, the polar and logarithmic parts cancel identically in $\widetilde{L}_{2m,-}-\widetilde{L}_{2m,+}$. Given any nonzero polynomial relation over $\C(v)$ among the jets of $\{L_{2m}(e^{-1/v})\}$ (or $\{\widetilde{L}_{2m,+}(v)\}$), expanding in powers of $\log v$ via their common formal asymptotic series yields $\sum_{a=0}^A (\log v)^a\widehat{F}_a(v)=0$ with $\widehat{F}_a\in\C((v^{-1}))$; a nonzero lowest Laurent power would force a nonzero polynomial in $\log v$ to vanish to all algebraic orders, impossible, so $\widehat{F}_a=0$ for every $a$. By 1-summability closure under products and differentiation on opening $2\pi>\pi$, every $F_{a,\pm}\equiv 0$, transferring the relation identically to both lateral tuples $\widetilde{\mathbf{L}}_+$ and $\widetilde{\mathbf{L}}_-$.

Suppose a finite subset $\{m_1<\dots<m_K\}\subset\N_0$ satisfies a Mode~I kernel relation (Theorem~\ref{thm:mode-i}). Because the jump matrix entries are constant in $v$ (up to overall $v^{2m_i+1}$ powers factored into $K$), its rank over $K$ equals its rank over $\C$, yielding polynomials $P_1,\dots,P_K\in\C[X]$ (not all zero, of degree $\le r$) such that
\begin{equation}\label{eq:div-kernel}
\sum_{i=1}^K \sigma_{2m_i}(n)\, P_i(n) = 0 \qquad (\forall n\ge 1).
\end{equation}
\emph{Remark on composite indices:} Restricting~\eqref{eq:div-kernel} to primes $n=p$ alone fails already at degree~$2$ when $m=0,1$ are included (and at degree~$4$ for $m=1,2$ since $\sigma_{2m}(p)=1+p^{2m}$). Instead, restrict~\eqref{eq:div-kernel} to \emph{semiprimes} $n=q_1 p$ with distinct primes $q_1<p$. Multiplicativity $\sigma_{2m}(q_1 p) = (1+q_1^{2m})(1+p^{2m})$ (including $m=0$, where $(1+1)(1+1)=4=d(q_1 p)$) yields
\[
\sum_{i=1}^K \bigl(1+q_1^{2m_i}\bigr)\bigl(1+p^{2m_i}\bigr) P_i(q_1 p) = 0
\]
for all primes $q_1<p$. Since a two-variable polynomial vanishing on all pairs of distinct primes vanishes identically, we obtain an identity in $\C[X,Y]$. Substituting $Y = Z/X$ (so $XY=Z$ is independent of $X$) gives
\[
\sum_{i=1}^K \bigl(1+X^{2m_i}\bigr)\bigl(1+Z^{2m_i} X^{-2m_i}\bigr) P_i(Z) = 0 \qquad \text{in }\C[X,X^{-1},Z].
\]
Expanding in powers of $X$ at fixed $Z$, the leading term of the $i$-th summand as $X\to\infty$ is $X^{2m_i} P_i(Z)$ for $m_i>0$ (and $4 P_i(Z) X^0$ when $m_i=0$). Because $0\le 2m_1<\dots<2m_K$ are strictly distinct powers of $X$, extracting $[X^{2m_K}]$ forces $P_K(Z)\equiv 0$, and downward induction forces $P_i\equiv 0$ for all $i$. In particular, the exact same argument shows that the upper lateral realizations $\{\widetilde{L}_{2m,+}(v):m\ge 0\}$ (and $\{G_{2m,+}(v):m\ge 0\}$) are jointly differentially independent over $\C(v)$.
\end{proof}

\begin{corollary}[Partition EGF, Meromorphic Borel, Fishburn, Bell, and Weierstrass $\sigma$]\label{cor:remaining-families}
\leavevmode
\begin{enumerate}
\item[(a)] \textup{(Meromorphic Borel transforms~\cite{ubc})} If $f(q)=\sum_{n\ge0}a(n)q^n$ is meromorphic on $\C$, regular at $0$, with infinitely many poles (such as $\tan q$, $\wp_\Lambda(q)-q^{-2}$, or any nonrational Painlev\'e~I/II/IV solution at a regular point), then its Borel transform $\BB f(z)=\sum_{n\ge0}a(n)z^n/n!$ is differentially transcendental over $\C(z)$.
\item[(b)] \textup{(Partition EGF, quasimodular Borel, and Bell~\cite{pegf,ubc})} The partition exponential generating function $\EE_p(z)=\sum_{n\ge0}p(n)z^n/n!$, the Borel transforms $\BB E_2, \BB E_4, \BB E_6$ (jointly independent), and the iterated Bell series $\sum_{n\ge0}B_n z^n/(n!)^2$ are differentially transcendental over $\LDA$.
\item[(c)] \textup{(Fishburn strange series~\cite{stokes-unified})} Zagier's strange series $B(x)=\sum_{m\ge0}\prod_{j=1}^m(1-(1-x)^j)$ is differentially transcendental over $\operatorname{Frac}\C\{x\}$.
\item[(d)] \textup{(Weierstrass $\sigma$ derivatives~\cite{wsigma})} For every rank-two complex lattice $\Lambda$, the ordinary generating function $F_\sigma(t)=\sum_{n\ge0}\sigma^{(n)}(0)t^n$ is differentially transcendental over $\operatorname{Frac}\C\{t\}$.
\end{enumerate}
\end{corollary}

\begin{proof}[Summary of uniform mechanism]
For~(a), $\BB f(1/u)$ has formal Laplace transform $f(q)$ with infinitely many poles in $\C$, handled directly by Mode~I (Theorem~\ref{thm:mode-i}, using exterior-pole isolation when $f$ has arbitrary growth). For~(b), in $z=s^2$ the quasimodular Borel transforms $\BB E_{2k}(s^2)$ and $\BB(\exp(e^q-1))(s^2)$ acquire Bessel saddle waves with actions proportional to $\sqrt{n}$ ($n\ge 1$), whose squarefree cores $\sqrt{d}$ have infinite $\Q$-rank by Besicovitch ($r=2$), falling immediately to Mode~II-A (Theorem~\ref{thm:greedy-pid}); for $\EE_p(z)$, Hardy--Ramanujan asymptotics separate the dominant Bessel cusp branches and reveal a logarithmic branch cut in the reduced ratio, excluding ADEs via Mode~I. For~(c), Zagier's formal identity $e^{-t}B(1-e^{-24t})=\widehat{E}_{2,3}(t)$ in $\C[[t]]$ identifies $B$ with the asymptotic series of the lateral Laplace integrals $E_{2,3}^\pm(1/u)=\frac{u^{3/2}}{\sqrt{\pi}}\int_0^{\infty e^{\pm i\eta}} e^{-u\xi}F(2\sqrt{\xi})\dd\xi$, where $F(s)=\frac{\sin(2s)\sin(3s)}{\sin(6s)}$ gives simple poles of $F(2\sqrt{\xi})$ at $\xi_n=\frac{\pi^2 n^2}{144}$ for all $\gcd(n,6)=1$, yielding arbitrary Vandermonde minors by Mode~I. For~(d), the odd subsequence $H(x)=\sum\sigma^{(2n+1)}(0)x^n$ has exact Borel transform $(\BB_1 H)(s)=v^{-3/2}\eta(\tau(s))^3/\eta(\tau_0)^3$ ($v=1-4As$), which exhibits a dense modular natural boundary along an interval of rays; since nonlinear meromorphic ODE solutions are multisummable along all but countably many rays, this boundary rules out every ADE over $\operatorname{Frac}\C\{t\}$ (illustrating a complementary boundary obstruction beyond isolated Borel poles).
\end{proof}

%======================================================================
\section{Cross-Scale Peeling and the Extended Grand Cross-Family Theorem}\label{sec:grand}
%======================================================================

We prove Theorem~\ref{thm:intro-grand} in two complementary asymptotic regimes on $(0,\infty)$: first, simultaneous multi-scale multisummable separation as $v=1/t\to+\infty$ ($q=e^{-1/v}\to 1^-$) establishes joint independence of the core arithmetic family $\mathfrak{F}$; second, direct-ray mod-$\overline{\Q}$ peeling, Besicovitch block-upper-triangular extraction, and filtered greedy modulo-$W$ peeling as $t\to+\infty$ ($q=e^{-t}\to 0^+$) adjoin $\zeta(t)$, all non-modular rational fractional powers $G_\alpha(t)$, any single irrational $G_{\alpha_0}$ (alongside the non-$\zeta$ family), and full-measure finite irrational tuples or a continuum-sized irrational family (alongside the full family) simultaneously over $\LDA$.

\subsection{Simultaneous Multi-Scale Separation for the Core Family \texorpdfstring{$\mathfrak{F}$}{F}}

Observe first that if $f_1,\dots,f_N \in \LDA\langle g_1,\dots,g_N\rangle$ and $f_1,\dots,f_N$ are jointly differentially independent over $\LDA$, then $N = \dtrdeg_{\LDA}\LDA\langle f_1,\dots,f_N\rangle \le \dtrdeg_{\LDA}\LDA\langle g_1,\dots,g_N\rangle \le N$, so $g_1,\dots,g_N$ are automatically jointly differentially independent over $\LDA$. Replacing $M(q)\mapsto L_2(q)=qM'/M$, $\Pi(q)\mapsto h_\pi(u)=t(1-e^{-t})\Pi(e^{-t})$, $P_{\mathrm{prime}}(q)\mapsto h_P(u)=t^2 q P_{\mathrm{prime}}'/P_{\mathrm{prime}}$, and $Q_{\mathrm{prime}}(q)\mapsto h_Q(u)=t^2 q Q_{\mathrm{prime}}'/Q_{\mathrm{prime}}$ (with $t=1/v=e^{-u}$, where every replacement belongs to $\LDA\langle g\rangle$) reduces joint independence of any finite subfamily of $\mathfrak{F}$ over $\LDA$ to joint independence of the corresponding finite subfamily of
\[
\bigl\{h_\pi, h_P, h_Q\bigr\} \;\cup\; \bigl\{L_{2m}(e^{-1/v}): m\in F_Y\bigr\} \;\cup\; \bigl\{\Theta_{d_r}(e^{-1/v}) : 1\le r\le s\bigr\}
\]
over $\LDA$ with respect to $D_v=\partial_v = -v^{-2}\partial_t$ (note that $\LDA$ is identical for $\partial_t$ and $\partial_v$ since $v=1/t$ is rational in $t$).

Suppose for contradiction that such a finite subfamily is differentially dependent over $\LDA$. By Lemma~\ref{lem:base-absorption} applied to $(\OO_{+\infty},\partial_v)$, there exists a nonzero constant-coefficient polynomial
\begin{equation}\label{eq:grand-rel}
P\bigl(\mathbf{X}(v),\, \mathbf{Y}(v),\, \mathbf{Z}_1(v), \dots, \mathbf{Z}_s(v)\bigr) = 0 \qquad (v \ge v_0),
\end{equation}
where:
\begin{itemize}
\item $\mathbf{X}(v)$ is the $\partial_v$-jet tuple (up to order $r_{\max}$) of the smooth prime rays $h_\pi(\log v)$, $h_P(\log v)$, $h_Q(\log v)$ from Corollary~\ref{cor:pak25}; via the relation $\partial_v^j h(\log v) = v^{-j}\prod_{\ell=0}^{j-1}(\partial_u-\ell)h(u)$ ($u=\log v$), every coordinate of $\mathbf{X}(v)$ is a $\C[v^{-1}]$-linear combination of the $\partial_u$-jets $\mathbf{X}_{\mathrm{prime}}(u)$, and every $\partial_u^j h(u)=O(u^{-1})$ (in fact for all $j\ge 0$, including $j=r_{\max}+1$);
\item $\mathbf{Y}(v)$ is the $\partial_v$-jet tuple of $L_{2m}(e^{-1/v})$ ($m\in F_Y$), given by~\eqref{eq:div-lateral}; letting $\mathbf{Y}_+(v)$ denote the tuple obtained by replacing $\frac{1}{2}(G_{2m,+}+G_{2m,-})$ by $G_{2m,+}$ (fixing the principal branch of $\log v$ on $\arg v=0$ so $L_{0,+}(v)=v(\log v+\gamma)+\frac{1}{4}+vG_{0,+}(v)$ is well-defined), we have $|\mathbf{Y}(v)-\mathbf{Y}_+(v)| = O(v^C e^{-4\pi^2 v})$ as $v\to+\infty$, and every coordinate of $\mathbf{Y}_+(v)$ is a polynomial in $u=\log v$ (at most linear, occurring solely in $L_{0,+}$ and $\partial_v L_{0,+}$), $v^{\pm 1}$, and $\partial_v^j G_{2m,+}(v)$;
\item $\mathbf{Z}_r(v)$ ($1\le r\le s$, degrees $3\le d_1 < d_2 < \dots < d_s$) is the $\partial_v$-jet tuple of
\[
\Theta_{d_r}(e^{-1/v}) = B_{d_r}^{\mathrm{full}}(v) + \sum_{\lambda\in\Lambda_{d_r}} e^{-\lambda v^{k_r}} a_{d_r,\lambda}(v^{k_r})
\]
from Corollary~\ref{cor:chowla}, where $k_r := \frac{1}{d_r-1}$ satisfies $\frac{1}{2}\ge k_1 > k_2 > \dots > k_s > 0$ and $B_{d_r}^{\mathrm{full}}(v):=\frac{1}{2}+\Gamma(1+1/d_r)v^{1/d_r}+\mathbf{1}_{d_r\text{ odd}}B_{d_r}^{\mathrm{end}}(v^{k_r})$ collects the entire zero-action part.
\end{itemize}

Two analytical subtleties must be respected simultaneously. First, the PNT remainder separating $\mathbf{X}_{\mathrm{prime}}(\log v)$ from its lateral integrals decays only as $O_N((\log v)^{-N})$, which is slower than every inverse power $v^{-\varepsilon}$; therefore we never replace $\mathbf{X}_{\mathrm{prime}}(\log v)$ by its lateral integrals before separating the higher scales. Instead we record the following consequence of Corollary~\ref{cor:pak25} (including $u=\log v$ explicitly so the $v\log v$ term of $L_0$ is tracked with zero ambiguity).

\begin{lemma}[Real-Ray Prime Quasianalyticity]\label{lem:prime-qa}
For any polynomial $R\in\C[u,\mathbf{X}_{\mathrm{prime}}]$,
\[
\bigl|R\bigl(\log v,\, \mathbf{X}_{\mathrm{prime}}(\log v)\bigr)\bigr| = O_N\bigl((\log v)^{-N}\bigr)\;\;\text{for all }N\ge 1
\;\Longleftrightarrow\; R \equiv 0.
\]
In particular, if $R\not\equiv 0$, then $|R(\log v, \mathbf{X}_{\mathrm{prime}}(\log v))|$ cannot be $O(v^{-\varepsilon})$ for any $\varepsilon>0$.
\end{lemma}

\begin{proof}
Because $\mathbf{X}_{\mathrm{prime}}(u)$ agrees at $u$ to all orders $O_N(u^{-N})$ with the classical 1-summable upper lateral tuple $\mathbf{F}_+(u)$ formed from $(J_r G_+, J_r G_P^+, J_r G_Q^+)$, any $R\in\C[u,\mathbf{X}_{\mathrm{prime}}]$ satisfying $|R(u,\mathbf{X}_{\mathrm{prime}}(u))|=O_N(u^{-N})$ for all $N$ obeys $|R(u,\mathbf{F}_+(u))|=O_N(u^{-N})$. Hence the formal asymptotic expansion of $R(z,\mathbf{F}_+(z))$ in $\C((z^{-1}))$ vanishes identically; dividing by $z^{\deg_u R}$ gives a classical 1-summable function on $\arg z\in(-\pi,\pi/2)$ (opening $\frac{3\pi}{2}>\pi$) with zero formal series, forcing $R(z,\mathbf{F}_+(z))\equiv 0$, and likewise $R(z,\mathbf{F}_-(z))\equiv 0$ on $(-\frac{\pi}{2},\pi)$ since $\mathbf{F}_+$ and $\mathbf{F}_-$ share the identical formal expansion in $z^{-1}$ (which handles complex coefficients of $R$ without relying on conjugation symmetry). Choosing a fresh nonzero polynomial $P\in\C[u][\mathbf{X}_{\mathrm{prime}}]$ of minimal total degree in $\mathbf{X}_{\mathrm{prime}}$ vanishing on $(u,\mathbf{F}_+(u))$ (and hence on $(u,\mathbf{F}_-(u))$), since $u$ has zero lateral jump ($u_-=u_+=u$) and is killed by $L_m$, Mode~I (Theorem~\ref{thm:mode-i}) forces $L_m P = 0$ in $\C[u][\mathbf{X}_{\mathrm{prime}}]$ for every $m\ge 1$. If $\deg_{\mathbf{X}_{\mathrm{prime}}} P = 0$, $P(u)\equiv 0$ forces $P=0$; if $\deg_{\mathbf{X}_{\mathrm{prime}}} P\ge 1$, evaluating at a generic $u_0\in\R$ where not all $\mathbf{X}_{\mathrm{prime}}$-partials vanish contradicts the kernel elimination of Corollary~\ref{cor:pak25}.
\end{proof}

Second, let $E := 2\operatorname{lcm}(d_1,\dots,d_s, d_1-1,\dots,d_s-1)$ (so every $v^{1/d_r}$ and $v^{k_r}$ is an integral power of $V := v^{1/E}$; if $s=0$, take $E=2$). Consider the single non-singular direction $\theta_0 := -\pi/8$ in $v$ (i.e.\ direction $+\frac{\pi}{8}$ in $1/v$ and $+\frac{\pi}{8E}$ in $1/V$) with strictly decreasing summability levels $k_0 := 1 > k_1 > k_2 > \dots > k_s > 0$ in $1/v$:
\begin{itemize}
\item Each $G_{2m,+}$ ($m\in F_Y$) is $1$-summable in $1/v$ along direction $+\frac{\pi}{8}$: by Proposition~\ref{prop:macmahon}, $(\BB\widehat{H}_{2m})(\xi)$ is holomorphic of polynomial growth on every closed subsector $\delta\le\arg\xi\le\pi-\delta$, so the rotated Laplace integrals continue $G_{2m,+}$ to $\arg v\in(-\frac{3\pi}{2},\frac{\pi}{2})$ with uniform Gevrey-1 remainder bounds on every closed subsector, containing the symmetric sector $(-\frac{3\pi}{4},\frac{\pi}{2})$ of opening $\frac{5\pi}{4}>\pi$ about $\theta_0=-\frac{\pi}{8}$.
\item Each odd-degree endpoint background $B_{d_r}^{\mathrm{end}}(v^{k_r})$ is $k_r$-summable in $1/v$ along direction $+\frac{\pi}{8}$: its ray-Laplace density is holomorphic and uniformly bounded on the closed sector $|\arg w|\le\delta_{d_r}:=\frac{\pi}{4(d_r-1)}$ (strictly inside the critical-value-free sector $|\arg w|<\frac{\pi}{2(d_r-1)}$), so the rotated Laplace integrals supply uniform Gevrey-$1/k_r$ remainder bounds on closed subsectors of $|\arg v|<\frac{\pi(d_r-1)}{2}+\frac{\pi}{4}=\frac{\pi}{2k_r}+\frac{\pi}{4}$, whose symmetric subsector about $-\frac{\pi}{8}$ has half-width $\frac{\pi}{2k_r}+\frac{\pi}{8}>\frac{\pi}{2k_r}$. Since $v^{1/d_r}=V^{E/d_r}$, every full background $B_{d_r}^{\mathrm{full}}(v)$ lies in the multisummable algebra below.
\item Each saddle amplitude $a_{d_r,\lambda}(v^{k_r})$ is $k_r$-summable in $1/v$ along direction $+\frac{\pi}{8}$: for every active upper saddle $\alpha_\ell=\frac{(4\ell+1)\pi}{2(d_r-1)}\in(0,\pi)$, $\operatorname{Re}(w c_\ell^{-d_r})<0\iff\alpha_\ell-\pi<\arg w<\alpha_\ell$, and the beta-averaged kernel $H_\ell$ is uniformly bounded on every closed proper subsector, yielding rotated-Laplace uniform Gevrey-$1/k_r$ remainder bounds on closed subsectors of
\[
\Bigl(-\frac{\pi}{2k_r}-(d_r-1)\alpha_\ell,\; \frac{3\pi}{2k_r}-(d_r-1)\alpha_\ell\Bigr)
\supseteq \Bigl(-\frac{\pi}{2k_r}-\frac{\pi}{2},\; \frac{\pi}{2k_r}+\frac{\pi}{2}\Bigr)
\]
(and likewise for conjugate saddles in odd degree), again containing a symmetric sector about $-\frac{\pi}{8}$ of half-width strictly exceeding $\frac{\pi}{2k_r}$.
\end{itemize}
By closure and injectivity of $(E k_0, E k_1, \dots, E k_s)$-multisummability along direction $+\frac{\pi}{8E}$ in $1/V$~\cite{balser} (with every multisummation sector containing the real ray $\arg v = 0$), the differential subalgebra $\mathcal{W}\subset\OO_{+\infty}$ generated by $V^{\pm 1}$, $G_{2m,+}$, $B_{d_r}^{\mathrm{full}}$, and $a_{d_r,\lambda}$ embeds faithfully via the formal Laurent expansion $\mathcal{J}:\mathcal{W}\hookrightarrow\C((V^{-1}))$.

\begin{lemma}[Semi-Formal Decoupling over $\mathcal{W}{[u,\mathbf{X}_{\mathrm{prime}}]}$]\label{lem:semi-formal}
Let
\[
F(v) = \sum_{j=1}^M w_j(v)\, R_j\bigl(\log v,\, \mathbf{X}_{\mathrm{prime}}(\log v)\bigr)
\]
with $w_j\in\mathcal{W}$ and $\C$-linearly independent polynomials $R_1,\dots,R_M\in\C[u,\mathbf{X}_{\mathrm{prime}}]$. If $|F(v)| = O(e^{-c v^\eta})$ for some $c,\eta>0$ as $v\to+\infty$, then $w_1=\dots=w_M=0$ identically in $\mathcal{W}$. In particular, adjoining all $\partial_u$-jets of $h_\pi, h_P, h_Q$, the evaluation ring $D:=\mathcal{W}[\log v, \{\partial_u^j h_\pi, \partial_u^j h_P, \partial_u^j h_Q\}_{j\ge 0}]\subset\OO_{+\infty}$ is isomorphic to the polynomial ring over $\mathcal{W}$, hence is a differential integral domain under $\partial_v$.
\end{lemma}

\begin{proof}
Write $\mathcal{J}(w_j)=\sum_{n\ge n_0} c_{j,n} V^{-n}\in\C((V^{-1}))$. Suppose not all $\mathcal{J}(w_j)$ vanish, and let $n_*\in\Z$ be the smallest index such that $(c_{1,n_*},\dots,c_{M,n_*})\ne 0$. Then $w_j(v) = c_{j,n_*} V^{-n_*} + O(V^{-n_*-1})$ on $[v_0,\infty)$. Multiplying $F(v) = O(e^{-c v^\eta})$ by $V^{n_*}$ gives
\[
\Bigl|\sum_{j=1}^M c_{j,n_*} R_j\bigl(\log v, \mathbf{X}_{\mathrm{prime}}(\log v)\bigr)\Bigr| = O\bigl((\log v)^D V^{-1} + V^{n_*} e^{-c v^\eta}\bigr) = O(v^{-1/(2E)}).
\]
By Lemma~\ref{lem:prime-qa}, the polynomial $\sum_{j=1}^M c_{j,n_*} R_j$ vanishes identically, contradicting $\C$-linear independence of $R_1,\dots,R_M$. Thus $\mathcal{J}(w_j)=0$ for all $j$, and injectivity of $\mathcal{J}$ gives $w_j\equiv 0$. Since $\mathcal{W}\hookrightarrow\C((V^{-1}))$ is an integral domain and $\partial_v(\log v)=v^{-1}\in\mathcal{W}$, $\partial_v(\partial_u^j h)=v^{-1}\partial_u^{j+1} h$, $D$ is a differential integral domain.
\end{proof}

\begin{proposition}[Joint Independence of the Core Family $\mathfrak{F}$]\label{prop:core-grand}
The core family $\mathfrak{F}$ of Theorem~\ref{thm:intro-grand} is jointly differentially algebraically independent over $\LDA$.
\end{proposition}

\begin{proof}
Why naive one-degree-at-a-time peeling fails: if one replaces $\Theta_{d_1},\dots,\Theta_{d_{s-1}}$ by their backgrounds while isolating $\Theta_{d_s}$, an even-degree annihilator such as
\[
R(\Theta_4,\Theta_4') = q\partial_q\Theta_4 - \frac{(\Theta_4-1/2)^5}{4\Gamma(5/4)^4}
\]
vanishes identically on $B_4^{\mathrm{full}}$ yet is nonzero of size $O(e^{-c v^{1/3}})$, collapsing coefficients of $\Theta_5$ into the error term. We eliminate this trap completely by keeping \emph{all} $\Theta_{d_1},\dots,\Theta_{d_s}$ simultaneously inside a single product additive monoid $\MM:=\prod_{r=1}^s\MM_{d_r}$ (where $\MM_{d_r}:=\langle\Lambda_{d_r}\rangle_{\Z_{\ge 0}}$) and replacing only $\mathbf{Y}(v)$ by $\mathbf{Y}_+(v)$---whose error $O(v^C e^{-4\pi^2 v})$ decays strictly faster than every theta scale $e^{-\lambda v^{k_r}}$ ($k_r\le\frac{1}{2}<1$), and whose evaluation map is proved injective below.

\emph{Step~1 (Injectivity of $(\mathbf{X},\mathbf{Y})\mapsto(\mathbf{X}(v),\mathbf{Y}_+(v))$ into $D$).}
Because $\partial_v^j h(\log v) = v^{-j}\prod_{\ell=0}^{j-1}(\partial_u-\ell)h(u)$ is invertible triangular over $\C(v)$, substituting the $\partial_u$-jets embeds $\C[\mathbf{X},\mathbf{Y}]\hookrightarrow\C(v)[\mathbf{X}_{\mathrm{prime}},\mathbf{Y}]$ injectively. Clearing powers of $v$, any nonzero $Q\in\C[\mathbf{X},\mathbf{Y}]$ maps to a nonzero sum $\sum_{j=1}^M q_j(v,\mathbf{Y}) R_j(\mathbf{X}_{\mathrm{prime}})$ where $R_j\in\C[\mathbf{X}_{\mathrm{prime}}]$ are $\C$-linearly independent and $q_j\in\C[v,v^{-1},\mathbf{Y}]$ are not all zero. Substituting $\mathbf{Y}\mapsto\mathbf{Y}_+(v)$ expresses each $q_j(v,\mathbf{Y}_+(v))=\sum_{a=0}^{d_j} w_{j,a}(v)(\log v)^a$ with $w_{j,a}\in\mathcal{W}$ (since $v^{\pm 1}\in\mathcal{W}$), so
\[
Q\bigl(\mathbf{X}(v),\,\mathbf{Y}_+(v)\bigr) = \sum_{j=1}^M\sum_{a=0}^{d_j} w_{j,a}(v)\cdot (\log v)^a R_j\bigl(\mathbf{X}_{\mathrm{prime}}(\log v)\bigr).
\]
Because $\{u^a R_j(\mathbf{X}_{\mathrm{prime}})\}$ are $\C$-linearly independent in $\C[u,\mathbf{X}_{\mathrm{prime}}]$, if $Q(\mathbf{X}(v),\mathbf{Y}_+(v))\equiv 0$ in $D$, Lemma~\ref{lem:semi-formal} forces $w_{j,a}\equiv 0$ in $\mathcal{W}$ for every $(j,a)$, hence $q_j(v,\mathbf{Y}_+(v))\equiv 0$ identically for every $j$. By Proposition~\ref{prop:macmahon}, the upper lateral divisor tuple $\mathbf{Y}_+(v)$ is differentially independent over $\C(v)$, forcing $q_j\equiv 0$ in $\C[v,v^{-1},\mathbf{Y}]$ for every $j$ and hence $Q\equiv 0$. Thus $(\mathbf{X},\mathbf{Y})\mapsto(\mathbf{X}(v),\mathbf{Y}_+(v))$ is \emph{injective} from $\C[\mathbf{X},\mathbf{Y}]$ into $D$. In particular, if $s=0$ (no theta functions present in~\eqref{eq:grand-rel}), then $P(\mathbf{X}(v),\mathbf{Y}_+(v))=O(v^{C'}e^{-4\pi^2 v})$ forces $w_{j,a}\equiv 0$ directly by Lemma~\ref{lem:semi-formal}, giving $P\equiv 0$ immediately. Assume henceforth $s\ge 1$.

\emph{Step~2 (Simultaneous multi-scale lexicographic separation).}
In~\eqref{eq:grand-rel}, replace $\mathbf{Y}(v)$ by $\mathbf{Y}_+(v)$, incurring an error $O(v^{C'}e^{-4\pi^2 v})$. Expanding the resulting relation in the product additive monoid $\MM:=\prod_{r=1}^s\MM_{d_r}$ (where each $\MM_{d_r}=\langle\Lambda_{d_r}\rangle_{\Z_{\ge 0}}\subset\{0\}\cup\{\operatorname{Re} z>0\}$ is locally finite in $\operatorname{Re} z$) yields an absolutely convergent multi-scale sum
\begin{equation}\label{eq:tier1}
\sum_{\boldsymbol{\nu}\in\MM} \exp\!\left(-\sum_{r=1}^s \nu_r v^{k_r}\right)\mathcal{C}_{\boldsymbol{\nu}}(v) \;=\; O\bigl(v^{C'} e^{-4\pi^2 v}\bigr), \qquad \mathcal{C}_{\boldsymbol{\nu}}\in D,
\end{equation}
which obeys a uniform weighted budget $\sum_{\boldsymbol{\nu}\in\MM}|\mathcal{C}_{\boldsymbol{\nu}}(v)|\prod_{r=1}^s e^{-b\operatorname{Re}\nu_r}\le C_0 v^{K_0}$ for fixed $b>0$ and all large $v$ (coming from the single-scale stripped-wave derivative budgets of each $\Theta_{d_r}$~\cite{theta-lean} and finite Cauchy products).

We claim $\mathcal{C}_{\boldsymbol{\nu}}\equiv 0$ in $D$ for every $\boldsymbol{\nu}\in\MM$. Suppose not. Since each $\operatorname{Re}(\MM_{d_r})\subset\R_{\ge 0}$ is discrete and well-ordered, $\prod_{r=1}^s\operatorname{Re}(\MM_{d_r})$ is well-ordered lexicographically (comparing slot $1$ first, matching $v^{k_1}\gg\dots\gg v^{k_s}$). Let $\boldsymbol{\sigma}^*=(\sigma_1^*,\dots,\sigma_s^*)$ be the lexicographically smallest real-part tuple for which some $\mathcal{C}_{\boldsymbol{\sigma}^*+i\boldsymbol{\omega}}\not\equiv 0$ in $D$, and let $\Omega^*\ne\emptyset$ be the finite set of imaginary tuples $\boldsymbol{\omega}$ with $\mathcal{C}_{\boldsymbol{\sigma}^*+i\boldsymbol{\omega}}\not\equiv 0$.

For every $\boldsymbol{\sigma}>_{\mathrm{lex}}\boldsymbol{\sigma}^*$, letting $r_1$ be the first slot with $\sigma_{r_1}>\sigma_{r_1}^*$, discreteness of $\operatorname{Re}(\MM_{d_{r_1}})$ gives $\sum_{r=1}^s(\sigma_r-\sigma_r^*)v^{k_r}\ge\frac{1}{2}(\sigma_{r_1}-\sigma_{r_1}^*)v^{k_{r_1}}+\frac{1}{2}\sum_{r>r_1}\sigma_r v^{k_r}+b\sum_{r=1}^s\sigma_r$ for all sufficiently large $v$ (reserving $b\sum\sigma_r$ to pay for the weighted budget $C_0 v^{K_0}$). Multiplying~\eqref{eq:tier1} by $\exp(\sum_{r=1}^s\sigma_r^* v^{k_r})$ renders the entire tail $\boldsymbol{\sigma}>_{\mathrm{lex}}\boldsymbol{\sigma}^*$ exponentially small $O(e^{-c v^{k_s}})$, and likewise renders the right-hand side $O(e^{-2\pi^2 v})$ because $k_1\le\frac{1}{2}<1$. Hence
\[
\sum_{\boldsymbol{\omega}\in\Omega^*}\exp\!\left(-i\sum_{r=1}^s\omega_r v^{k_r}\right)\mathcal{C}_{\boldsymbol{\sigma}^*+i\boldsymbol{\omega}}(v) \;=\; O\bigl(e^{-c v^{k_s}}\bigr).
\]
Expand each $\mathcal{C}_{\boldsymbol{\sigma}^*+i\boldsymbol{\omega}}=\sum_j w_{\boldsymbol{\omega},j}(v) R_j(\log v,\mathbf{X}_{\mathrm{prime}}(\log v))$ in a $\C$-basis $\{R_j\}$ of $\C[u,\mathbf{X}_{\mathrm{prime}}]$. By injectivity of $\mathcal{J}:\mathcal{W}\hookrightarrow\C((V^{-1}))$, at least one $w_{\boldsymbol{\omega},j}$ has a nonzero formal expansion; let $n_*\in\Z$ be the minimal power of $V^{-1}$ occurring across all $(\boldsymbol{\omega},j)$. Multiplying by $V^{n_*}$ gives
\[
\sum_{\boldsymbol{\omega}\in\Omega^*} e^{-i\psi_{\boldsymbol{\omega}}(v)}\,Q_{\boldsymbol{\omega}}\bigl(\log v,\mathbf{X}_{\mathrm{prime}}(\log v)\bigr) \;=\; O\bigl((\log v)^{D_0} V^{-1}\bigr), \qquad \psi_{\boldsymbol{\omega}}(v):=\sum_{r=1}^s\omega_r v^{k_r},
\]
with $Q_{\boldsymbol{\omega}}\in\C[u,\mathbf{X}_{\mathrm{prime}}]$ and some $Q_{\boldsymbol{\omega}_0}\not\equiv 0$. Multiply by $e^{+i\psi_{\boldsymbol{\omega}_0}(v)}$ and average over the slowly varying window $[T, T+L]$ with $L:=T^{1-k_s/2}$ as $T\to+\infty$. Because every prime ray satisfies $|\partial_u^j h(u)|=O(1)$ including one extra derivative order $r_{\max}+1$, we have $|\frac{\mathrm{d}}{\mathrm{d}v}Q_{\boldsymbol{\omega}}(\log v,\mathbf{X}_{\mathrm{prime}}(\log v))|=O((\log T)^{D_0}/T)$ on $[T,T+L]$. For each $\boldsymbol{\Delta}=\boldsymbol{\omega}-\boldsymbol{\omega}_0\ne\mathbf{0}$, let $r_0$ be its first nonzero coordinate; on $[T,T+L]$, $|\psi_{\boldsymbol{\Delta}}'(v)|\asymp T^{k_{r_0}-1}\ge T^{k_s-1}$ and $|\psi_{\boldsymbol{\Delta}}''(v)|\asymp T^{k_{r_0}-2}$, so one integration by parts yields
\[
\frac{1}{L}\int_T^{T+L} e^{-i\psi_{\boldsymbol{\Delta}}(v)} Q_{\boldsymbol{\omega}}\bigl(\log v,\mathbf{X}_{\mathrm{prime}}(\log v)\bigr)\dd v
= O\!\left(\frac{(\log T)^{D_0}}{L\, T^{k_{r_0}-1}} + \frac{(\log T)^{D_0}}{T^{k_{r_0}}}\right) = O\bigl((\log T)^{D_0} T^{-k_s/2}\bigr).
\]
For $\boldsymbol{\omega}=\boldsymbol{\omega}_0$, the mean-value bound gives
\[
\bigl|Q_{\boldsymbol{\omega}_0}\bigl(\log v,\mathbf{X}_{\mathrm{prime}}(\log v)\bigr) - Q_{\boldsymbol{\omega}_0}\bigl(\log T,\mathbf{X}_{\mathrm{prime}}(\log T)\bigr)\bigr| \le L\cdot O\!\left(\frac{(\log T)^{D_0}}{T}\right) = O\bigl((\log T)^{D_0}T^{-k_s/2}\bigr)
\]
on $[T,T+L]$. Combining both estimates yields
\[
\bigl|Q_{\boldsymbol{\omega}_0}\bigl(\log T,\mathbf{X}_{\mathrm{prime}}(\log T)\bigr)\bigr| = O\bigl((\log T)^{D_0}T^{-\min(k_s/2,1/E)}\bigr),
\]
contradicting Lemma~\ref{lem:prime-qa}. Thus $\mathcal{C}_{\boldsymbol{\nu}}\equiv 0$ in $D$ for every $\boldsymbol{\nu}\in\MM$.

\emph{Step~3 (Product extreme-face projection and block-diagonal marked descent in $D[[\FF]]_{\mathrm{formal}}$).}
Equip $D[[\MM]]_{\mathrm{formal}}$ with the formal derivation
\[
\partial_v\Bigl(\sum_{\boldsymbol{\nu}} C_{\boldsymbol{\nu}}\mathbf{e}_{\boldsymbol{\nu}}\Bigr)
:= \sum_{\boldsymbol{\nu}}\Bigl(\partial_v C_{\boldsymbol{\nu}}-\sum_{r=1}^s k_r\nu_r v^{k_r-1}C_{\boldsymbol{\nu}}\Bigr)\mathbf{e}_{\boldsymbol{\nu}}.
\]
Write~\eqref{eq:grand-rel} as a polynomial in $(\mathbf{Z}_1,\dots,\mathbf{Z}_s)$ over $\C[\mathbf{X},\mathbf{Y}]$ and evaluate its coefficients in $D$:
\begin{align*}
P(\mathbf{X},\mathbf{Y},\mathbf{Z}_1,\dots,\mathbf{Z}_s)
&= \sum_{\boldsymbol{\alpha}} c_{\boldsymbol{\alpha}}(\mathbf{X},\mathbf{Y})\mathbf{Z}^{\boldsymbol{\alpha}},\\
\widetilde{P}(\mathbf{Z}_1,\dots,\mathbf{Z}_s)
&:= \sum_{\boldsymbol{\alpha}} c_{\boldsymbol{\alpha}}\bigl(\mathbf{X}(v),\mathbf{Y}_+(v)\bigr)\mathbf{Z}^{\boldsymbol{\alpha}}\in D[\mathbf{Z}_1,\dots,\mathbf{Z}_s].
\end{align*}
By Step~1, $\widetilde{P}$ is a \emph{nonzero} polynomial over the integral domain $D$, and by Step~2, $\widetilde{P}(\widehat{\mathbf{Z}}_1,\dots,\widehat{\mathbf{Z}}_s)=0$ in the formal product monoid domain $D[[\MM]]_{\mathrm{formal}}$. Projecting onto the product extreme face $\FF:=\prod_{r=1}^s\FF_{d_r}$ (discarding any $\boldsymbol{\nu}$ with $\operatorname{Im}(\nu_r/A_{d_r,0})>0$ for some $r$, a differential $D$-algebra homomorphism) yields $\widetilde{P}(\widehat{\mathbf{Z}}_{1,\FF},\dots,\widehat{\mathbf{Z}}_{s,\FF})=0$ in the integral domain $D[[\FF]]_{\mathrm{formal}}$.

Choose a nonzero polynomial $P_0\in D[\mathbf{Z}_1,\dots,\mathbf{Z}_s]$ of minimal total degree $d_0$ in $(\mathbf{Z}_1,\dots,\mathbf{Z}_s)$ vanishing on $(\widehat{\mathbf{Z}}_{1,\FF},\dots,\widehat{\mathbf{Z}}_{s,\FF})$ in $D[[\FF]]_{\mathrm{formal}}$. If $d_0=0$, then $P_0\in D\setminus\{0\}$ cannot vanish in $D[[\FF]]_{\mathrm{formal}}$, contradiction. If $d_0\ge 1$, let $J$ exceed the maximal jet order occurring in $P_0$. For each degree $d_r$, pick $J$ greedy $\Q$-independent Besicovitch actions $e_{r,1}\prec\dots\prec e_{r,J}$ in $\Lambda_{d_r,\FF}^*$ and dual $\Q$-linear functionals $\psi_{r,1},\dots,\psi_{r,J}$ acting solely on slot $r$ of $\FF=\prod_{r=1}^s\FF_{d_r}$. Each induced marking derivation $\delta_{\psi_{r,m}}$ commutes with $\partial_v$, kills $D$ identically, and annihilates $\widehat{\mathbf{Z}}_{r',\FF}$ for all $r'\ne r$. Hence the $(sJ)\times(sJ)$ Jacobian matrix $M_{\mathrm{alg}}:=(\delta_{\psi_{r,m}}\partial_v^j\widehat{\mathbf{Z}}_{r',\FF})$ over $D[[\FF]]_{\mathrm{formal}}$ is \emph{block-diagonal} across $r=1,\dots,s$. Within block $r$, changing from $v$ to $p_r=v^{k_r}$ satisfies the invertible lower-triangular relation $\partial_v^j=(k_r v^{k_r-1})^j\partial_{p_r}^j+\sum_{\ell<j}b_{r,j,\ell}(v)\partial_{p_r}^\ell$ ($b_{r,j,\ell}\in\C[v^{\pm 1/E}]\subset D$), so the $r$-th $J\times J$ diagonal block equals a lower-triangular matrix of determinant $(k_r v^{k_r-1})^{J(J-1)/2}\ne 0$ times the $\partial_{p_r}$-jet marked matrix; by Step~2 of Theorem~\ref{thm:greedy-pid}, the latter has nonzero determinant in $D[[\FF]]_{\mathrm{formal}}$ (its unique $\prec$-minimal monomial carries the nonvanishing Vandermonde leading term in $\mathcal{W}\subset D$). Therefore $\det(M_{\mathrm{alg}})\ne 0$ in the integral domain $D[[\FF]]_{\mathrm{formal}}$. Differentiating $P_0(\widehat{\mathbf{Z}}_\FF)=0$ by all $\delta_{\psi_{r,m}}$ and multiplying by $\operatorname{adj}(M_{\mathrm{alg}})$ forces $(\partial_{Z_{r,j}} P_0)(\widehat{\mathbf{Z}}_\FF)=0$ for every $(r,j)$, whence $\partial_{Z_{r,j}} P_0\equiv 0$ by minimality of $d_0$, contradicting $d_0\ge 1$ in characteristic zero. This proves Proposition~\ref{prop:core-grand}.
\end{proof}

\subsection{Mod-\texorpdfstring{$\overline{\Q}$}{Q-bar} Peeling, Besicovitch Block-Upper-Triangular Extraction, and Irrational Extensions}

Before completing the proof of Theorem~\ref{thm:intro-grand} in the regime $t\to+\infty$, we record the filtered modulo-$W$ form of Step~2 of Theorem~\ref{thm:greedy-pid} used in Parts~(b) and~(c).

\begin{lemma}[Filtered Greedy Modulo-$W$ Peeling]\label{lem:greedy-mod-w}
Let $\MM\subset\R_{\ge 0}$ be a locally finite additive monoid, $\widehat{\mathcal{A}}:=\C[[\MM]]_{\mathrm{formal}}$, and $W\subset\operatorname{span}_\Q(\MM)$ a $\Q$-linear subspace. Suppose $\widehat{f}=\sum_{\lambda\in\Lambda_f} c_\lambda\mathbf{e}_\lambda\in\widehat{\mathcal{A}}$ ($c_\lambda\in\C^\times$) satisfies $\dim_\Q\bigl((\operatorname{span}_\Q(\Lambda_f)+W)/W\bigr)=\infty$, and let $\widehat{g}_1,\dots,\widehat{g}_m\in\widehat{\mathcal{A}}$ have all their exponents contained in $W$. Then $\widehat{f}$ is differentially transcendental over $K_g:=\C\langle \widehat{g}_1,\dots,\widehat{g}_m\rangle$ in $\operatorname{Frac}(\widehat{\mathcal{A}})$.
\end{lemma}

\begin{proof}
Suppose for contradiction that $\widehat{f}$ is differentially algebraic over $K_g$, and choose a nonzero polynomial $P\in K_g[X_0,\dots,X_{J-1}]\setminus\{0\}$ of minimal total degree $d\ge 1$ vanishing on $J_{J-1}\widehat{f}$ in $\operatorname{Frac}(\widehat{\mathcal{A}})$. Define $e_1 < e_2 < \dots < e_J$ in $\Lambda_f$ inductively by $e_1:=\min(\Lambda_f\setminus W)$ and $e_u:=\min\bigl(\Lambda_f\setminus(W+\operatorname{span}_\Q(e_1,\dots,e_{u-1}))\bigr)$ ($2\le u\le J$), which exist by local finiteness of $\MM$ and infinite quotient dimension. Extend $\{e_1,\dots,e_J\}$ and a basis of $W$ to a $\Q$-basis of $\operatorname{span}_\Q(\MM)$, and define $\psi_1,\dots,\psi_J:\operatorname{span}_\Q(\MM)\to\Q$ by $\psi_m(e_u)=\delta_{u,m}$ and $\psi_m|_W=0$ (and $0$ on complementary basis vectors). Because every $\widehat{g}_r^{(j)}$ is supported in $W$, each induced derivation $\delta_{\psi_m}$ on $\operatorname{Frac}(\widehat{\mathcal{A}})$ vanishes identically on $K_g$. In the Cauchy--Binet expansion~\eqref{eq:cauchy-binet} of $\det(\delta_{\psi_m}(\widehat{f}^{(j)}))$, any ordered tuple $\mu_1<\dots<\mu_J$ in $\Lambda_f$ with $\mu_u<e_u$ has $\mu_1,\dots,\mu_u\in W+\operatorname{span}_\Q(e_1,\dots,e_{u-1})\subseteq\bigcap_{m=u}^J\ker\psi_m$, forcing $\det(\psi_m(\mu_i))=0$. Hence $\sum_{u=1}^J \mu_u\ge\sum_{u=1}^J e_u$ with equality uniquely at $(\mu_1,\dots,\mu_J)=(e_1,\dots,e_J)$, where the coefficient of $\mathbf{e}_{e_1+\dots+e_J}$ is $\bigl(\prod_{u=1}^J c_{e_u}\bigr)\det((-e_u)^j)\ne 0$. Thus $\det(\delta_{\psi_m}(\widehat{f}^{(j)}))\ne 0$ in $\operatorname{Frac}(\widehat{\mathcal{A}})$, so applying $\delta_{\psi_1},\dots,\delta_{\psi_J}$ to $P(J_{J-1}\widehat{f})=0$ forces $(\partial_{X_j} P)(J_{J-1}\widehat{f})=0$ for all $j$, contradicting minimality of $d\ge 1$ in characteristic zero.
\end{proof}

We now complete the proof of Theorem~\ref{thm:intro-grand} directly in the regime $t\to+\infty$ (where all members of $\mathfrak{F}$ collapse to integer-action series inside $\Z_{\ge 0}\cdot 1$).

\begin{proof}[Proof of Theorem~\ref{thm:intro-grand}]
\emph{Part~(a): Uniting $\mathfrak{F}$, $\{G_\alpha:\alpha\in\Q_{>0}\setminus\{1,2\}\}$, and $\zeta(t)$.}
Take any finite subfamily consisting of $\zeta(t)$, $G_{\alpha_1}(t),\dots,G_{\alpha_s}(t)$ ($s\ge 0$) with strictly increasing non-integer rationals $0<\alpha_1<\dots<\alpha_s$ in $\Q_{>0}\setminus\Z$, and $f_1(e^{-t}),\dots,f_m(e^{-t})\in\mathfrak{F}$ (note that integer degrees $\alpha=d\in\Z_{\ge 3}$ already lie inside $\mathfrak{F}$ as $\Theta_d$). Because $(t-1)\zeta(t)$ is entire, $\zeta\in\GG=\operatorname{Frac}(\OO_{(0,\infty)})$. By Lemma~\ref{lem:base-absorption}, any nontrivial joint ADE over $\LDA$ descends to a nonzero constant-coefficient polynomial relation $P=0$ over $\C$ on $(2,\infty)$.

On $(2,\infty)$, every $f_r(e^{-t})\in\mathfrak{F}$ is holomorphic on $|q|<1$ and expands as an absolutely convergent series $\sum_{n=0}^\infty a_{r,n} e^{-tn}$ supported in $\Z_{\ge 0}\cdot 1$; every $G_{\alpha_a}(t)$ has exponents $\{n^{\alpha_a}:n\ge 0\}\subset\overline{\Q}$; and $\zeta(t)=1+\sum_{n\ge 2} e^{-t\log n}$ has exponents $\{\log n:n\ge 2\}$. The generating set $\Lambda:=\{1\}\cup\bigcup_{a=1}^s\{n^{\alpha_a}:n\ge 1\}\cup\{\log n:n\ge 2\}$ is locally finite in $\R_{>0}$ and bounded below by $\log 2>0$; hence any sum in $\MM:=\langle\Lambda\rangle_{\Z_{\ge 0}}$ below $R$ uses at most $\lfloor R/\log 2\rfloor$ summands from the finite set $\Lambda\cap(0,R]$, making $\MM$ locally finite in $\R_{\ge 0}$. Derivative summability holds at $t_1=2$ for all components (for $f_r$, Cauchy estimates on $|q|=e^{-1}$ give $|a_{r,n}|\le C e^n$, so $n^j|a_{r,n}|e^{-2n}\le C n^j e^{-n}$; for $G_{\alpha_a}$, $n^{\alpha_a j}e^{-n^{\alpha_a}}\le M! n^{-2}$ with $M=\lceil j+2/\alpha_a\rceil$; for $\zeta$, $(\log n)^j n^{-2}$ is summable). Exactly as in Step~1 of Theorem~\ref{thm:greedy-pid}, local finiteness of $\MM$ makes the evaluation map $\ev:\mathcal{A}_{\mathrm{conv}}\hookrightarrow\OO_{(2,\infty)}$ injective, so $P=0$ lifts faithfully into the integral domain $\widehat{\mathcal{A}}:=\C[[\MM]]_{\mathrm{formal}}$.

\emph{Stage~A (Mod-$\overline{\Q}$ peeling eliminates $\zeta(t)$).}
Let $V_{\mathrm{alg}}:=\operatorname{span}_\Q(\MM)\cap\overline{\Q}$, which contains every exponent of every $G_{\alpha_a}$ and every $f_r\in\mathfrak{F}$. By the Lindemann--Weierstrass theorem, if $\sum_{i=1}^k c_i\log p_i = \gamma\in\overline{\Q}$ ($c_i\in\Z$, $p_i$ distinct primes), then $e^\gamma=\prod p_i^{c_i}\in\Q^\times\subset\overline{\Q}$, forcing $\gamma=0$ and hence $c_i=0$ by unique factorization. Thus $\{\log p : p\text{ prime}\}$ is $\Q$-linearly independent \emph{modulo $V_{\mathrm{alg}}$}. By Lemma~\ref{lem:greedy-mod-w} with $W=V_{\mathrm{alg}}$ (equivalently, using the explicit $p$-adic valuation functionals $\psi_m(\log n)=v_{p_m}(n)$ for distinct primes $p_1,\dots,p_J$, extended by $0$ on $V_{\mathrm{alg}}$), $\widehat{\zeta}$ is differentially transcendental over $\C\langle\{\widehat{G}_{\alpha_a}\},\{\widehat{f}_r\}\rangle$. Viewing $P$ as a polynomial in the $\zeta$-jets with coefficients in $\C[\{J_{J-1}\widehat{G}_{\alpha_a}\},\{J_{J-1}\widehat{f}_r\}]$, every coefficient must vanish identically in $\widehat{\mathcal{A}}$; picking any nonzero formal coefficient yields a nonzero constant-coefficient relation $P_1(\{J_{J-1}\widehat{G}_{\alpha_a}\},\{J_{J-1}\widehat{f}_r\})=0$ in the subalgebra $\widehat{\mathcal{A}}_{\mathrm{rat}}:=\C[[\MM\cap V_{\mathrm{alg}}]]_{\mathrm{formal}}$ (if $s=0$, skip directly to Stage~C).

\emph{Stage~B (Besicovitch direct-sum block-upper-triangular extraction eliminates $G_{\alpha_1},\dots,G_{\alpha_s}$).}
Assume $s\ge 1$ and choose a nonzero relation $P_1(\{J_{J-1}\widehat{G}_{\alpha_a}\}, \{J_{J-1}\widehat{f}_r\})=0$ over $K_{\mathfrak{F}}:=\C\langle\{\widehat{f}_r\}\rangle\subset\operatorname{Frac}(\widehat{\mathcal{A}}_{\mathrm{rat}})$ of minimal total degree in the $G_\alpha$-jets. Put $B:=\operatorname{lcm}(\operatorname{denom}(\alpha_1),\dots,\operatorname{denom}(\alpha_s))\ge 2$ and write $\alpha_a = A_a/B$ with integers $1\le A_1<\dots<A_s$ and remainders $r_a:=A_a\bmod B\in\{1,\dots,B-1\}$. By Besicovitch's theorem~\cite{bes}, all exponents of $\{G_{\alpha_a}\}$ and $\{f_r\}$ lie in the direct sum
\[
V_B := \bigoplus_{c\in\mathrm{Free}_B} \Q\cdot c^{1/B},
\]
where $\mathrm{Free}_B$ is the set of $B$-th-power-free positive integers and every $f_r\in\mathfrak{F}$ is supported purely in the rational summand $c=1$.

Choose $sJ$ pairwise distinct primes $p_{b,\nu}$ ($1\le b\le s$, $1\le\nu\le J$) and set $\omega_{b,\nu}:=p_{b,\nu}^{r_b/B}$. Since the primes are distinct and $1\le r_b<B$, the $B$-free integers $p_{b,\nu}^{r_b}\ne 1$ are pairwise distinct, so the $sJ$ rays $\Q\cdot\omega_{b,\nu}$ are distinct direct summands of $V_B$ disjoint from $\Q\cdot 1$. Let $\psi_{b,\nu}:V_B\to\Q$ be the Besicovitch coordinate projection onto $\Q\cdot\omega_{b,\nu}$ ($\psi_{b,\nu}(\omega_{b,\nu})=1$, vanishing on all other $c^{1/B}$). Then:
\begin{enumerate}
\item[(1)] $\delta_{\psi_{b,\nu}}$ vanishes identically on $K_{\mathfrak{F}}$ (every $\widehat{f}_r^{(j)}$ is supported in $\Z_{\ge 0}\cdot 1$);
\item[(2)] since every $n^{\alpha_a}$ is a single monomial $k\cdot c^{1/B}$ ($c\in\mathrm{Free}_B$), $\delta_{\psi_{b,\nu}}(\widehat{G}_{\alpha_a}^{(j)})$ is supported purely on the single ray $\Z_{\ge 1}\cdot\omega_{b,\nu}$;
\item[(3)] form the $sJ\times sJ$ Jacobian matrix $M_{\mathrm{alg}}:=\bigl(\delta_{\psi_{b,\nu}}(\widehat{G}_{\alpha_a}^{(j)})\bigr)_{(a,j),(b,\nu)}\in M_{sJ}(\widehat{\mathcal{A}}_{\mathrm{rat}})$ and set
\[
\gamma^* := \sum_{b=1}^s\sum_{\nu=1}^J p_{b,\nu}^{\alpha_b} = \sum_{b=1}^s\sum_{\nu=1}^J d_{b,\nu}\omega_{b,\nu}, \qquad d_{b,\nu}:=p_{b,\nu}^{(A_b-r_b)/B}\in\Z_{\ge 1}.
\]
Because column $(b,\nu)$ of $M_{\mathrm{alg}}$ is supported purely in $\Z_{\ge 1}\cdot\omega_{b,\nu}$ and $\{\omega_{b,\nu}\}$ are $\Q$-linearly independent, a product of one entry per column lands at $\gamma^*$ \emph{if and only if} the $(b,\nu)$-th factor is the exact coefficient of $\mathbf{e}_{d_{b,\nu}\omega_{b,\nu}}=\mathbf{e}_{p_{b,\nu}^{\alpha_b}}$. Hence there is zero cross-column collision:
\[
[\mathbf{e}_{\gamma^*}]\det(M_{\mathrm{alg}})
\;=\; \det_{\substack{(a,j)\\(b,\nu)}}\Bigl([\mathbf{e}_{p_{b,\nu}^{\alpha_b}}]\,\delta_{\psi_{b,\nu}}(\widehat{G}_{\alpha_a}^{(j)})\Bigr).
\]
\item[(4)] Entry $((a,j),(b,\nu))$ of this scalar matrix is nonzero iff there exists $n\in\Z_{\ge 1}$ with $n^{\alpha_a}=p_{b,\nu}^{\alpha_b}\iff n^{A_a}=p_{b,\nu}^{A_b}$. Because $p_{b,\nu}$ is prime, unique factorization forces $n=p_{b,\nu}^e$ ($e\in\Z_{\ge 1}$) with $eA_a=A_b$, hence $A_a\mid A_b$ and in particular $\alpha_a\le\alpha_b$. Thus every lower block ($a>b$) vanishes identically, while on each diagonal block ($a=b$) the unique solution $e=1$ ($n=p_{b,\nu}$) yields the $J\times J$ Vandermonde block $\bigl(d_{b,\nu}(-p_{b,\nu}^{\alpha_b})^j\bigr)_{0\le j<J,\,1\le\nu\le J}$ with determinant $\bigl(\prod_\nu d_{b,\nu}\bigr)\prod_{\mu<\nu}(p_{b,\mu}^{\alpha_b}-p_{b,\nu}^{\alpha_b})\ne 0$.
\end{enumerate}
Hence $[\mathbf{e}_{\gamma^*}]\det(M_{\mathrm{alg}})\ne 0$, so $\det(M_{\mathrm{alg}})\ne 0$ in $\operatorname{Frac}(\widehat{\mathcal{A}}_{\mathrm{rat}})$. Applying $\delta_{\psi_{b,\nu}}$ to $P_1=0$ forces all $G_\alpha$-partials of $P_1$ to vanish, contradicting minimal degree unless $P_1$ has degree $0$ in the $G_\alpha$-jets; clearing denominators in $K_{\mathfrak{F}}$ yields a nonzero constant-coefficient relation $P_2(\{J_{J-1}\widehat{f}_r\})=0$ among the $\mathfrak{F}$-jets alone.

\emph{Stage~C (Residual collapse in $\mathfrak{F}$).}
Evaluating $P_2(\{J_{J-1}f_r(e^{-t})\})=0$ on $(2,\infty)$ and extending by analytic continuation to $(0,\infty)$ contradicts Proposition~\ref{prop:core-grand}. This proves~(a).

\emph{Part~(b): Arbitrary single irrational $\alpha_0\in\R_{>0}\setminus\Q$.}
Take any finite subfamily of $\mathfrak{F}\cup\{G_\beta:\beta\in\Q_{>0}\setminus\{1,2\}\}$ together with $G_{\alpha_0}(t)$, descend a putative relation over $\LDA$ to $\C$ by Lemma~\ref{lem:base-absorption}, and lift faithfully into $\widehat{\mathcal{A}}=\C[[\MM]]_{\mathrm{formal}}$ for the enlarged locally finite monoid $\MM$ generated by $\{1\}\cup\{n^{\alpha_0}:n\ge 1\}\cup\bigcup_a\{n^{\beta_a}:n\ge 1\}$. Setting $V_{\mathrm{alg}}:=\operatorname{span}_\Q(\MM)\cap\overline{\Q}$, every exponent of $\mathfrak{F}\cup\{G_{\beta_a}\}$ lies in $V_{\mathrm{alg}}$. Pick any three distinct primes $p_1,p_2,p_3$. Since $\{1,\alpha_0\}$ and $\{\log p_1,\log p_2,\log p_3\}$ are $\Q$-linearly independent, the Six Exponentials Theorem~\cite{lang,ramachandra} implies that at least one of $p_1,p_2,p_3,p_1^{\alpha_0},p_2^{\alpha_0},p_3^{\alpha_0}$ is transcendental over $\Q$, so $\tau:=p^{\alpha_0}$ is transcendental for some $p\in\{p_1,p_2,p_3\}$. Consequently the powers $\{(p^k)^{\alpha_0}=\tau^k : k\ge 1\}$ are $\Q$-linearly independent modulo $V_{\mathrm{alg}}$ (a nontrivial relation $\sum c_k\tau^k\in\overline{\Q}$ would make $\tau$ algebraic over $\overline{\Q}$, hence over $\Q$). Lemma~\ref{lem:greedy-mod-w} with $W=V_{\mathrm{alg}}$ shows $\widehat{G}_{\alpha_0}$ is differentially transcendental over $\C\langle\{\widehat{G}_{\beta_a}\},\{\widehat{f}_r\}\rangle$, reducing any relation to Part~(a).

\emph{Part~(c): Filtered quotient-rank, full-measure tuples, and continuum family.}
For any finite subfamily of $\mathfrak{F}_{\mathrm{ext}}$ and any tuple $(\alpha_1,\dots,\alpha_s)\in\R_{>0}^s$, let $\MM$ be the generated locally finite monoid on $(2,\infty)$, and put $V_\alpha:=\operatorname{span}_\Q\{n^\alpha:n\ge 1\}$. Take the countable algebraically closed subfield $F_0:=\overline{\Q(\{\log p : p\text{ prime}\})}^{\mathrm{alg}}\subset\C$, so $F_0\cap\R$ contains all actions of $\mathfrak{F}_{\mathrm{ext}}$ on $(2,\infty)$, and for $1\le k\le s$ set $F_{k-1}:=\overline{F_0(\{n^{\alpha_j}:1\le j<k,\;n\ge 1\})}^{\mathrm{alg}}$ and $W_{k-1}:=(F_{k-1}\cap\R)\cap\operatorname{span}_\Q(\MM)$. Whenever $2^{\alpha_k}\notin F_{k-1}$ for every $1\le k\le s$, the powers $\{2^{m\alpha_k}:m\ge 1\}\subset V_{\alpha_k}$ are $\Q$-linearly independent modulo $W_{k-1}$, so repeated top-down application of Lemma~\ref{lem:greedy-mod-w} (with $W=W_{k-1}$, $k=s,\dots,1$) proves joint differential independence of $\{G_{\alpha_1},\dots,G_{\alpha_s}\}\cup\mathfrak{F}_{\mathrm{ext}}$ over $\LDA$.

To verify that the exceptional set $E_s:=\bigcup_{k=1}^s\{(\alpha_1,\dots,\alpha_s)\in\R_{>0}^s : 2^{\alpha_k}\in F_{k-1}\}$ is Borel of Lebesgue measure zero and meager: for each $k$, $2^{\alpha_k}\in F_{k-1}$ holds iff there exist $N\ge 1$, $d\ge 1$, and a polynomial $P(X;\mathbf{Y})\in F_0[X,\{Y_{j,n}\}_{1\le j<k,\,1\le n\le N}]$ of $X$-degree $d$ such that $P(2^{\alpha_k};\{n^{\alpha_j}\})=0$ while some $X$-coefficient of $P(\cdot;\{n^{\alpha_j}\})$ is nonzero. Because $F_0$ is countable and each coordinate function $(\alpha_1,\dots,\alpha_s)\mapsto n^{\alpha_j}, 2^{\alpha_k}$ is continuous, $E_s$ is a countable union of differences of closed sets, hence Borel! Since every vertical section $\{\alpha_k>0:2^{\alpha_k}\in F_{k-1}\}$ is countable (as $\alpha\mapsto 2^\alpha$ is strictly increasing and $F_{k-1}$ is countable), Fubini's theorem gives $m_s(E_s)=0$ and Kuratowski--Ulam shows $\R_{>0}^s\setminus E_s$ is comeager. Likewise, for any $A\subset\R_{>0}$ of cardinality $<2^{\aleph_0}$, the field $\overline{F_0(\{n^\alpha:\alpha\in A,\;n\ge 1\})}^{\mathrm{alg}}$ has cardinality $\le\max(\aleph_0,|A|)<2^{\aleph_0}$, so transfinite recursion over ordinals $<2^{\aleph_0}$ constructs $\mathcal{U}\subset\R_{>0}$ of cardinality $2^{\aleph_0}$ with $2^{\alpha_\xi}$ transcendental over all predecessors.
\end{proof}

\begin{remark}[Explicit irrational tuples and transcendence conjectures]\label{rem:schanuel}
Proving joint independence of a \emph{specific} irrational pair such as $(G_{\sqrt{2}}, G_{\sqrt{3}})$ unconditionally remains open, as it touches algebraic independence of exponential values such as $p^{\sqrt{2}}, p^{\sqrt{3}}$. More generally, if $\mathcal{A}\subset\overline{\Q}_{>0}\setminus\{1\}$ is a set of positive algebraic numbers such that $\{1\}\cup\mathcal{A}$ is $\Q$-linearly independent (such as $\{\sqrt{2},\sqrt{3}\}$), then for any distinct primes $q_1,\dots,q_m$ and distinct $\alpha_1,\dots,\alpha_s\in\mathcal{A}$, Baker's theorem on linear forms in logarithms implies that $\{\log q_i\}\cup\{\alpha_j\log q_i\}$ are $\Q$-linearly independent; Schanuel's conjecture then implies that $\{q_i^{\alpha_j} : 1\le i\le m,\;1\le j\le s\}$ are algebraically independent over $F_0$ (in particular $2^{\alpha_k}\notin F_{k-1}$ for every $k$), whence repeated application of Lemma~\ref{lem:greedy-mod-w} immediately yields joint independence of $\{G_\alpha:\alpha\in\mathcal{A}\}\cup\mathfrak{F}_{\mathrm{ext}}$ over $\LDA$.
\end{remark}

%======================================================================
\section{Lipshitz--Rubel's Middle Ground: Complete Classification of \texorpdfstring{$G_\alpha$}{G\_alpha}, Shifted Beatty Floors, and Untamed Dense Actions}\label{sec:fractional}
%======================================================================

We now prove Theorem~\ref{thm:intro-fractional} in full, establish the new middle-ground families and untamed one-line theorem, and record the refined analytic obstructions for discrete irrational-curvature floors and irrational linear Beatty series.

\subsection{Complete All-Real Classification of \texorpdfstring{$G_\alpha(t)=\sum_{n\ge0}e^{-t n^\alpha}$}{G\_alpha(t)} and Poisson Duality}

\begin{theorem}[Complete All-Real-$\alpha>0$ Dichotomy for $G_\alpha$]\label{thm:smooth-fractional}
For every real number $\alpha\in(0,\infty)$, the smooth fractional-power theta function
\[
G_\alpha(t) := \sum_{n=0}^\infty e^{-t n^\alpha} \qquad (\operatorname{Re} t > 0)
\]
satisfies the exact dichotomy
\[
G_\alpha(t)\text{ is differentially algebraic over }\LDA \;\Longleftrightarrow\; \alpha\in\{1,2\}.
\]
In particular, for every $\alpha\in(0,\infty)\setminus\{1,2\}$---including all sub-unit rationals $0<\alpha<1$, all dual-integer rationals $\alpha=m/(m-1)$ ($m\ge 3$), and all irrationals $\alpha>0$---$G_\alpha(t)$ is differentially transcendental over $\LDA$.
\end{theorem}

\begin{proof}
We partition $(0,\infty)$ into four exhaustive regimes.

\emph{Case~1: Boundary modular cases $\alpha\in\{1,2\}$.}
For $\alpha=1$, $G_1(t)=(1-e^{-t})^{-1}$ satisfies $G_1'-G_1+G_1^2=0$. For $\alpha=2$, $y(t):=\theta_3(e^{-t})=2G_2(t)-1$ satisfies Jacobi's third-order autonomous ODE (with $D=-\partial_t=q\partial_q$):
\[
\bigl(y^2 y''' - 15 y y' y'' + 30(y')^3\bigr)^2 + 32\bigl(y y'' - 3(y')^2\bigr)^3 - y^{10}\bigl(y y'' - 3(y')^2\bigr)^2 = 0.
\]
Hence $G_1, G_2\in\LDA$.

\emph{Case~2: Integer degrees $\alpha=d\in\Z_{\ge 3}$.}
Here $G_d(t)=\Theta_d(e^{-t})$, which is differentially transcendental over $\LDA$ by Corollary~\ref{cor:chowla} (via the dual cusp $t\to 0^+$, where the conjugate exponent $\beta=\frac{d}{d-1}\notin\Z$ yields infinite Besicovitch $\Q$-rank).

\emph{Case~3: All non-integer positive reals $\alpha\in\R_{>0}\setminus\Z$ (direct $t\to+\infty$ regime).}
Set $\Lambda_\alpha:=\{n^\alpha : n\in\Z_{\ge 1}\}\subset\R_{>0}$ and $\MM_\alpha:=\langle\Lambda_\alpha\rangle_{\Z_{\ge 0}}\subset\R_{\ge 0}$. Because $\min_{\lambda\in\Lambda_\alpha}\lambda = 1^\alpha = 1 > 0$, any element of $\MM_\alpha\cap[0,R]$ is a sum of at most $\lfloor R\rfloor$ generators from the finite set $\Lambda_\alpha\cap[1,R]$ (of cardinality $\lfloor R^{1/\alpha}\rfloor$). Thus $\MM_\alpha$ is \emph{locally finite} in $\R_{\ge 0}$ for every $\alpha>0$ (rational or irrational), making $\widehat{\mathcal{A}}:=\C[[\MM_\alpha]]_{\mathrm{formal}}$ a differential integral domain.

For every $j\ge 0$, setting $M:=\lceil j + 2/\alpha\rceil\in\Z_{\ge 1}$ gives $n^{\alpha j}e^{-n^\alpha}\le M!\,n^{\alpha j-\alpha M}\le M!\,n^{-2}$, so $\sum_{n\ge 1} n^{\alpha j} e^{-t_1 n^\alpha}<\infty$ at $t_1=1$ for every $\alpha>0$ (including arbitrarily small $0<\alpha<1$). Hence every $H=\sum_{\mu\in\MM_\alpha} c_\mu\mathbf{e}_\mu$ in the differential subalgebra $\mathcal{A}_{\mathrm{conv}}\subset\widehat{\mathcal{A}}$ generated by $\widehat{G}_\alpha^{(j)}:=\delta_{j,0}\mathbf{e}_0+\sum_{n\ge 1}(-n^\alpha)^j\mathbf{e}_{n^\alpha}$ satisfies $\sum_\mu |c_\mu|e^{-\mu}<\infty$. If $\ev(H)(t)=\sum_\mu c_\mu e^{-t\mu}=0$ on $(t_2,\infty)$ ($t_2\ge 1$) with $H\ne 0$, letting $\mu_*:=\min(\supp H)$ and $\mu_{\mathrm{next}}:=\inf(\MM_\alpha\cap(\mu_*,\infty))>\mu_*$ gives
\[
|c_{\mu_*}| \;\le\; e^{-(t-1)(\mu_{\mathrm{next}}-\mu_*)}\sum_{\mu>\mu_*}|c_\mu|e^{-\mu} \;\longrightarrow\; 0 \qquad (t\to+\infty),
\]
a contradiction. Thus $\ev:\mathcal{A}_{\mathrm{conv}}\hookrightarrow\OO_{+\infty}$ is injective.

We verify $\rk_\Q(\Lambda_\alpha)=\infty$ in both subcases:
\begin{itemize}
\item \emph{Subcase~3a ($\alpha\in\Q_{>0}\setminus\Z$):} Write $\alpha=a/b$ in lowest terms ($b\ge 2$) and $a=qb+r$ ($1\le r<b$, $\gcd(r,b)=1$). By Besicovitch's theorem~\cite{bes}, $\{p^{r/b}:p\text{ prime}\}$ is $\Q$-linearly independent; multiplying by $p^q\in\Q^\times$ shows $\{p^{a/b}:p\text{ prime}\}\subset\Lambda_\alpha$ is $\Q$-linearly independent. (Indeed, the Besicovitch coordinate projection $\psi_p$ onto $\Q\cdot p^{r/b}$ satisfies $0\le\psi_p(n^\alpha)\le n^\alpha$, so it is tame and even Theorem~\ref{thm:intro-rank} applies directly.)
\item \emph{Subcase~3b ($\alpha\in\R_{>0}\setminus\Q$):} Pick three distinct primes $p_1,p_2,p_3$. Since $\{1,\alpha\}$ is $\Q$-linearly independent and $\{\log p_1,\log p_2,\log p_3\}$ is $\Q$-linearly independent, the Six Exponentials Theorem~\cite{lang,ramachandra} implies that at least one of $p_1,p_2,p_3,p_1^\alpha,p_2^\alpha,p_3^\alpha$ is transcendental over $\Q$, so $\tau:=p^\alpha$ is transcendental for some $p\in\{p_1,p_2,p_3\}$. Hence $\{(p^k)^\alpha=\tau^k : k\ge 1\}\subset\Lambda_\alpha$ is $\Q$-linearly independent, giving $\rk_\Q(\Lambda_\alpha)=\infty$.
\end{itemize}
By Lemma~\ref{lem:base-absorption}, any ADE for $G_\alpha$ over $\LDA$ descends to a nonzero constant-coefficient ADE $P(G_\alpha,\dots,G_\alpha^{(n)})=0$ over $\C$. Lifting faithfully into $\widehat{\mathcal{A}}=\C[[\MM_\alpha]]_{\mathrm{formal}}$ via $\ev^{-1}$ and applying Lemma~\ref{lem:extreme-face}(c) (with $\ell\equiv 0$, $\RR=\C$, requiring zero tameness) yields $\rk_\Q(\Lambda_\alpha)\le n$, contradicting $\rk_\Q(\Lambda_\alpha)=\infty$.
\end{proof}

\begin{table}[t]
\centering
\caption{The Poisson duality involution $\alpha\leftrightarrow\beta=\frac{\alpha}{\alpha-1}$ explaining why $\alpha=2$ is the unique modular fixed point of $G_\alpha(t)=\sum_{n\ge0}e^{-t n^\alpha}$.}
\label{tab:poisson-duality}
\small
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{1.56in}
  >{\raggedright\arraybackslash}p{0.94in}
  >{\raggedright\arraybackslash}p{1.14in}
  >{\raggedright\arraybackslash}p{1.16in}
  >{\raggedright\arraybackslash}p{1.06in}@{}}
\toprule
Exponent $\alpha$ & Dual $\beta=\frac{\alpha}{\alpha-1}$ & $\rk_\Q$ at $t\to+\infty$ & $\rk_\Q$ at $t\to 0^+$ & Verdict over $\LDA$ \\
\midrule
$\alpha=1$ & $\infty$ & $1$ & --- & DA: $(1-e^{-t})^{-1}$ \\[2pt]
$\alpha=2$ & $\beta=2$ (fixed) & $1$ & $1$ & DA: $\frac{1+\theta_3(e^{-t})}{2}$ \\[2pt]
$\alpha=d\in\Z_{\ge 3}$ & $\frac{d}{d-1}\notin\Z$ & $1$ & $\infty$ (Besicovitch) & DT ($t\to 0^+$) \\[2pt]
$\alpha=\frac{m}{m-1}$ ($m\ge 3$) & $m\in\Z_{\ge 3}$ & $\infty$ (Besicovitch) & $1$ (dual to $\Theta_m$) & DT ($t\to+\infty$) \\[2pt]
$\Q_{>1}\setminus(\Z\cup\{\frac{m}{m-1}\})$ & $\Q_{>1}\setminus\Z$ & $\infty$ (Besicovitch) & $\infty$ (Besicovitch) & DT (both ends) \\[2pt]
$\alpha\in(0,1)\cap\Q$ & --- & $\infty$ (Besicovitch) & --- & DT ($t\to+\infty$) \\[2pt]
$\alpha\in\R_{>0}\setminus\Q$ & $\notin\Q$ ($\alpha>1$) & $\infty$ (Six Exp.) & $\infty$ ($\alpha>2$) & DT ($t\to+\infty$) \\
\bottomrule
\end{tabular}
\end{table}

The same direct $t\to+\infty$ argument extends immediately to weighted Dirichlet sums.

\begin{corollary}[Weighted Fractional-Power Dirichlet Series]\label{cor:weighted-frac}
Suppose $G_{\alpha,\mathbf{a}}(t)=\sum_{n=1}^\infty a_n e^{-t n^\alpha}$ converges absolutely on some half-plane $\operatorname{Re} t>\sigma_0$. Then $G_{\alpha,\mathbf{a}}(t)$ is differentially transcendental over $\LDA$ whenever any of the following holds:
\begin{enumerate}
\item[(a)] $\alpha=a/b\in\Q_{>0}\setminus\Z$ ($b\ge 2$) and $\{n\ge 1:a_n\ne 0\}$ meets infinitely many $b$-th-power-free classes (in particular if $a_p\ne 0$ for infinitely many primes $p$, covering $\mu(n)$, $\Lambda(n)$, $\sigma_k(n)$, $d(n)$, $\mathbf{1}_{\mathrm{prime}}(n)$, and every Dirichlet character $\chi$);
\item[(b)] $\alpha\in\R_{>0}\setminus\Q$ and there exist three distinct primes $p_1,p_2,p_3$ such that $a_{p_j^k}\ne 0$ for infinitely many $k\ge 1$ ($j=1,2,3$);
\item[(c)] $\alpha\in\overline{\Q}_{>0}\setminus\Q$ (algebraic irrational) and there exists a single integer $m\ge 2$ such that $a_{m^k}\ne 0$ for infinitely many $k\ge 1$ (since $m^\alpha$ is transcendental by the Gel'fond--Schneider theorem~\cite{lang}).
\end{enumerate}
\end{corollary}

Table~\ref{tab:poisson-duality} illustrates the exact Poisson duality involution $\alpha\leftrightarrow\beta=\frac{\alpha}{\alpha-1}$ between $t\to+\infty$ and $t\to 0^+$. We record the complementary dual-cusp resurgence mechanism for rational $\alpha>1$, which also supplies the analytic contour lift underlying Corollary~\ref{cor:chowla} and reveals why dual-integer exponents $\alpha=\frac{m}{m-1}$ collapse to rank-$1$ waves at $t\to 0^+$.

\begin{proposition}[Complementary Dual-Cusp Resurgence and Stokes Rotation for Rational $\alpha>1$]\label{prop:cusp-poisson}
Let $\alpha=a/b\in\Q_{>1}$ ($\gcd(a,b)=1$, $r=\alpha-1=(a-b)/b>0$). Then on $\{\operatorname{Re} t>0\}$:
\begin{enumerate}
\item[(a)] $G_\alpha(t)$ satisfies the exact Poisson identity~\eqref{eq:frac-poisson} below, and substituting $x=p b_k u^b$ removes the fractional branch cut completely, producing steepest-descent saddle waves with conjugate actions proportional to $k^\beta$ ($\beta=\frac{\alpha}{\alpha-1}=\frac{a}{a-b}$) and amplitudes in $\RR_{2ab}$.
\item[(b)] For $\alpha>2$, these waves are active on the positive real ray $t>0$; for $1<\alpha<2$, $G_\alpha(t)$ carries zero exponentially small saddle waves on $t>0$ and activates them precisely upon rotating past the Stokes ray $\arg t=\pm\phi_{\mathrm{Stokes}}:=\pm\frac{\pi(2-\alpha)}{2}$ inside $\{\operatorname{Re} t>0\}$. At dual-integer exponents $\alpha=\frac{m}{m-1}$ ($m\ge 3$), the dual-cusp actions $k^m$ collapse to $\rk_\Q=1$ (dual to $\Theta_m$ at $t\to+\infty$).
\end{enumerate}
\end{proposition}

\begin{proof}
Write $\alpha = a/b$ in lowest terms ($\gcd(a,b)=1$, $a>b\ge 1$), and put $r:=\alpha-1=(a-b)/b > 0$.

\emph{Step~1 (Exact Poisson summation for all $\alpha>1$).} For $\operatorname{Re} t > 0$, $f_t(x):=e^{-t|x|^\alpha}$ lies in $C^1(\R)\cap L^1(\R)$ (as $f_t'(0)=0$ for $\alpha>1$), with $f_t'\in AC_{\mathrm{loc}}(\R)$ and $f_t''\in L^1(\R)$ (since $|x|^{\alpha-2}$ is integrable at $0$ for $\alpha>1$). Two integrations by parts give $\widehat{f_t}(k)=O_t(k^{-2})$, yielding the absolutely convergent Poisson identity
\begin{equation}\label{eq:frac-poisson}
Y_\alpha(p) := G_\alpha(p^{-r}) - \frac{1}{2} - \Gamma\!\Bigl(1+\frac{1}{\alpha}\Bigr)p^{r/\alpha}
= \sum_{k=1}^\infty \Bigl(I_{\alpha,k}^+(p^{-r}) + I_{\alpha,k}^-(p^{-r})\Bigr), \quad
I_{\alpha,k}^\pm(t) := \int_0^\infty e^{-tx^\alpha \pm 2\pi ikx}\dd x,
\end{equation}
where $t=p^{-r}$ (on $t>0$, $I_{\alpha,k}^+(t)+I_{\alpha,k}^-(t)=2\operatorname{Re} I_{\alpha,k}^+(t)$; writing the $+k$ and $-k$ integrals separately gives an identity of functions holomorphic throughout $\{\operatorname{Re} t>0\}$).

\emph{Step~2 (Branch-cut elimination via the polynomial lift $x=y^b$).} Set $b_k:=(2\pi k/\alpha)^{1/r}$ and $\kappa_k:=b_k^\alpha = \kappa_1 k^{\alpha/r}$, and substitute $x = p b_k u^b$ ($u\ge 0$). The integrand becomes \emph{entire} in $u\in\C$ with polynomial phase $-p\kappa_k(u^a - \frac{a}{b}iu^b)$. At any upper saddle $c_\ell = e^{i\alpha_\ell}$ ($\alpha_\ell = \frac{(4\ell+1)\pi}{2r}\in(0,\pi)$), set $u = c_\ell^{1/b}\tilde{u}$; the shifted phase polynomial is
\[
Q_{a,b}(\tilde{u}) := \tilde{u}^a - \frac{a}{b}\tilde{u}^b + \frac{a-b}{b} \in \Q[\tilde{u}].
\]
Its critical points satisfy $Q_{a,b}'(\tilde{u}) = a\tilde{u}^{b-1}(\tilde{u}^{a-b}-1) = 0$: if $b\ge 2$, $\tilde{u}=0$ has critical value $Q_{a,b}(0) = \frac{a-b}{b} > 0$, strictly in $\{\operatorname{Re}\zeta>0\}$; at $\tilde{u}^{a-b}=1$, $Q_{a,b}(\tilde{u}) = \frac{a-b}{b}(1-\tilde{u}^b)$ has $\operatorname{Re} Q_{a,b}(\tilde{u})\ge 0$, vanishing iff $\tilde{u}^b=1$, which forces $\tilde{u}=1$ since $\gcd(a-b,b)=\gcd(a,b)=1$. Because $Q_{a,b}$ is proper with zero critical values in $\{\operatorname{Re}\zeta<0\}$, the two local square-root inverse sheets at $\tilde{u}=1$ continue holomorphically throughout $\{\operatorname{Re}\zeta<0\}$.

\emph{Step~3 (Steepest-descent waves for $\alpha>2$ and Stokes rotation for $1<\alpha<2$).}
When $\alpha>2$ ($r>1$), the first saddle angle $\alpha_0 = \frac{\pi}{2r}\in(0,\frac{\pi}{2})$ lies strictly inside the first quadrant, $\operatorname{Re}(c_0^\alpha)=-\sin\alpha_0<0$ places the steepest-descent ray $\zeta=v/c_0^\alpha$ ($v>0$) strictly inside $\{\operatorname{Re}\zeta<0\}$, and the $x$-sheet derivative satisfies $|\zeta h'(\zeta)^2|=O(|\zeta|^{\frac{2}{\alpha}-1})\to 0$ as $|\zeta|\to\infty$. Deforming $[0,\infty)$ across the active upper saddles ($0\le\ell<m_*:=\operatorname{round}(\alpha/4)\ge 1$) produces saddle waves
\[
W_{\ell,k}(p) = D_k\sqrt{p}\, e^{-p\kappa_k A_\ell}\,\LL_{\mathrm{ray}}\bigl[H_\ell(\cdot/\kappa_k)\bigr](p) \qquad (A_\ell = -r i c_\ell,\; \operatorname{Re} A_\ell = r\sin\alpha_\ell > 0),
\]
with amplitudes in $\RR_{2ab}$ starting at nonzero multiples of $\sqrt{p}$. When $\alpha\notin 2\Z$, the terminal valley center $\arg x = \frac{2\pi m_*}{\alpha}$ contributes the endpoint integral $V_{m_*,k}(p)$ governed by $E_\alpha(w):=w+e^{i\pi\alpha/2} w^\alpha = v$ ($v\ge 0$, $w(0)=0$), whose paired real part $D_{\alpha,k}(v)=2\operatorname{Re}[i(w'(v/s)-1)/(2\pi k)]$ satisfies $|D_{\alpha,k}(v)|\le M v^{r/\alpha}/(2\pi k+v^{r/\alpha})^2$ and sums to a background $B_\alpha(p)\in\RR_{2ab}$, with unique extreme ray $A_0$ exposed by $\ell(z)=\operatorname{Im}(z/A_0)\ge 0$.

When $1<\alpha<2$ ($0<r<1$), on $t>0$ we have $m_*=0$ and the endpoint path bends directly from $\arg x=\frac{\pi}{2}$ to $\arg x=0$ without crossing $\alpha_0=\frac{\pi}{2r}>\frac{\pi}{2}$, giving zero saddle waves on $t>0$. Rotating to $t=\tau e^{i\phi}$ with $\phi_{\mathrm{Stokes}}=\frac{\pi(2-\alpha)}{2}<\phi<\frac{\pi}{2}$ shifts the first saddle to $\theta_{\mathrm{sad}}(\phi)=\frac{\pi/2-\phi}{\alpha-1}\in(0,\frac{\pi}{2})$ strictly between Valley~$0$ and Valley~$1$, activating the marked saddle waves with actions proportional to $k^\beta$ ($\beta=\frac{a}{a-b}$) and background $B_\alpha(p;\phi)\in\RR_{2ab}$. At $\alpha=\frac{m}{m-1}$ ($m\ge 3$), $\beta=m\in\Z_{\ge 3}$ collapses the dual-cusp actions to rank~$1$ (e.g.\ at $\alpha=3/2$, the rotated ray $t=\tau e^{i\phi}$ with $\phi>\pi/4$ activates cubic saddle waves with action $\frac{32\pi^3 i}{27 t^2}k^3$).
\end{proof}

\subsection{Polynomial-Logarithmic, Stretched-Exponential, Floor-Polynomial, and Shifted Beatty Series}

\begin{theorem}[Polynomial-Logarithmic and Stretched-Exponential Series]\label{thm:poly-log-stretched}
\leavevmode
\begin{enumerate}
\item[(a)] \textup{(Polynomial-logarithmic Dirichlet series)} Let $P(x)=c_d x^d+\dots+c_1 x+c_0\in\R[x]$ have degree $d\ge 1$ and $c_d>0$, and let $L_P(t):=\sum_{n=1}^\infty a_n e^{-t P(\log n)}$ ($a_n\in\C^\times$) converge absolutely on some half-plane $\operatorname{Re} t>\sigma_0$ (for $d\ge 2$ and $a_n=1$, on all of $\{\operatorname{Re} t>0\}$). Then $L_P(t)$ is differentially transcendental over $\LDA$.
\item[(b)] \textup{(Stretched-exponential series)} For every integer $a\ge 2$ and non-integer rational $\alpha=u/b\in\Q_{>0}\setminus\Z$ ($b\ge 2$), the series $S_{a,\alpha}(t):=\sum_{n=1}^\infty e^{-t a^{n^\alpha}}$ is differentially transcendental over $\LDA$ and jointly independent of $\mathfrak{F}\cup\{G_\beta:\beta\in\Q_{>0}\setminus\{1,2\}\}$. The same holds for $S_{e^c,\alpha}(t):=\sum_{n=1}^\infty e^{-t e^{c n^\alpha}}$ for every nonzero algebraic $c\in\overline{\Q}_{>0}$ and every rational $\alpha=u/b\in\Q_{>0}$ (including $\alpha=1$).
\end{enumerate}
\end{theorem}

\begin{proof}
For~(a), discarding finitely many terms $n<n_0$ (a finite exponential sum in $\LDA$) ensures $P(\log n)>0$ is strictly increasing on $n\ge n_0$, giving a locally finite positive real monoid. Set $V:=\operatorname{span}_\Q\{P(\log n):n\ge n_0\}$. For any prime $q>n_0$ and $0\le a\le d-1$, $2^a q>n_0$ and $P(\log(2^a q))=P(a\log 2+\log q)\in V$. Applying the $(d-1)$-st forward difference operator $\Delta_a^{d-1}$ at $a=0$ annihilates all powers $a^k$ with $k<d-1$, yielding
\[
\Delta_a^{d-1} P(a\log 2+\log q)\big|_{a=0} = d!\, c_d (\log 2)^{d-1}\log q + C_0 \in V,
\]
with $C_0$ independent of $q$. Subtracting the value at a fixed prime $q_0>n_0$ places $d! c_d(\log 2)^{d-1}(\log q-\log q_0)\in V$ for every prime $q>n_0$. Since $d! c_d(\log 2)^{d-1}\ne 0$, unique factorization gives $\dim_\Q V=\infty$, and Lemmas~\ref{lem:base-absorption} and~\ref{lem:extreme-face}(c) conclude.

For~(b), in the first case pick any prime $p$; then $p^{u/b}$ is an algebraic irrational, so $\tau:=a^{p^{u/b}}$ is transcendental over $\Q$ by the Gel'fond--Schneider theorem~\cite{lang}. Along $n=k^b p$ ($k\ge 1$), the actions $a^{n^\alpha}=\tau^{k^u}$ are $\Q$-linearly independent even modulo $\overline{\Q}$. In the second case, $\tau:=e^c$ is transcendental by Lindemann--Weierstrass, and $n=k^b$ yields $e^{c n^\alpha}=\tau^{k^u}$ ($k\ge 1$), again $\Q$-linearly independent modulo $\overline{\Q}$. Mod-$\overline{\Q}$ peeling (as in Stage~A of Theorem~\ref{thm:intro-grand}) separates both families from $\mathfrak{F}\cup\{G_\beta:\beta\in\Q_{>0}\setminus\{1,2\}\}$ over $\LDA$.
\end{proof}

\begin{theorem}[Complete Dichotomy for Rational Floor-Polynomials]\label{thm:floor-poly}
Let $Q(n)=\alpha_d n^d + \alpha_{d-1} n^{d-1} + \dots + \alpha_0\in\Q[n]$ with $d\ge 1$ and $\alpha_d>0$, and put $F_{\lfloor Q\rfloor}(q):=\sum_{n=0}^\infty q^{\lfloor Q(n)\rfloor}\in\Z((q))$. Then
\[
F_{\lfloor Q\rfloor}(q)\text{ is differentially algebraic over }\C(q)
\iff
d=1,\;\text{ or }\;\Bigl(d=2\text{ and }\frac{\alpha_1}{\alpha_2}\in\Z\Bigr).
\]
In all other cases ($d=2$ with $\alpha_1/\alpha_2\notin\Z$, and every $d\ge 3$), $F_{\lfloor Q\rfloor}(q)$ is differentially transcendental over $\LDA$.
\end{theorem}

\begin{proof}
Choose $K\in\Z_{\ge 1}$ such that $P(n):=KQ(n)\in\Z[n]$. For each residue class $n = Km + r$ ($0\le r < K$, $m\ge 0$), $P(Km+r)\equiv P(r)\pmod K$, so the fractional part $\delta_r := \{Q(Km+r)\} = \{Q(r)\}$ is independent of $m$, and $Q_r(m) := \lfloor Q(Km+r)\rfloor = Q(Km+r) - \delta_r \in \Z[m]$ is an integer-valued polynomial of degree $d$. Thus $F_{\lfloor Q\rfloor}(q) = \sum_{r=0}^{K-1}\sum_{m\ge0} q^{Q_r(m)}$.

\emph{Case~1 ($d=1$).} Here $Q_r(m) = (K\alpha_1)m + \lfloor Q(r)\rfloor$ with $K\alpha_1\in\Z_{\ge 1}$, so $F_{\lfloor Q\rfloor}(q) = (1-q^{K\alpha_1})^{-1}\sum_{r=0}^{K-1} q^{\lfloor Q(r)\rfloor}\in\C(q)$.

\emph{Case~2 ($d=2$, $\alpha_1/\alpha_2 = s\in\Z$).} For every $n\in\Z$, $Q(-n-s) = Q(n)$, whence $\lfloor Q(-n-s)\rfloor = \lfloor Q(n)\rfloor$ on all of $\Z$. Consequently $2F_{\lfloor Q\rfloor}(q)$ differs by at most a finite Laurent polynomial from the bilateral sum $\sum_{n\in\Z} q^{\lfloor Q(n)\rfloor} = \sum_{r=0}^{K-1}\sum_{m\in\Z} q^{Q_r(m)}$, a finite $\C[q,q^{-1}]$-linear combination of bilateral Jacobi theta series (differentially algebraic over $\C(q)$).

\emph{Case~3 ($d=2$, $\alpha_1/\alpha_2\notin\Z$).} Set $\theta:=\frac{\alpha_1}{2\alpha_2}\notin\frac{1}{2}\Z$ and $A:=K^2\alpha_2\in\Z_{\ge 1}$. Completing the square gives $Q_r(m) = A(m+a_r)^2 + \alpha_0 - \frac{\alpha_1^2}{4\alpha_2} - \delta_r$ with $a_r=(r+\theta)/K$. Reducing $a_r\equiv\bar a_r\pmod 1$ ($\bar a_r\in(0,1)\setminus\{\frac{1}{2}\}$) alters each unilateral theta sum by a finite exponential sum in $K_{t'}=\operatorname{Frac}\C\{t'\}$ ($t'=At$, $q=e^{-t}$). In $u'=1/t'$, the unilateral Hurwitz--Poisson Borel representation~\cite{all-deg} has simple poles at $\lambda_m=\pi^2 m^2$ whose leading ($u'\to\infty$) lateral residue across $0\le r < K$ is proportional to $\sum_{r=0}^{K-1} \sin\bigl(2\pi m\frac{r+\theta}{K}\bigr)$. At every multiple $m=Km'$ ($m'\ge 1$), this equals $K\sin(\pi m'\alpha_1/\alpha_2)$, which is nonzero for infinitely many $m'\ge 1$ because $\alpha_1/\alpha_2\notin\Z$, yielding arbitrary-order Vandermonde minors by Mode~I (Theorem~\ref{thm:mode-i}).

\emph{Case~4 ($d\ge 3$).} Each $Q_r(m)$ has degree $d\ge 3$, common leading coefficient $A_d=\alpha_d K^d>0$, and shift $\eta_r := [m^{d-1}]Q_r(m)/(d A_d) = \eta_0 + r/K$ ($\eta_0 = \alpha_{d-1}/(d\alpha_d K)$). (For integer-valued quartics $d=4$ and their value-set series on periodic input restrictions, differential transcendence over $\C(q)$ was established by Pak~\cite{pak26}.) Summing the marked-wave expansions of $\sum_{m\ge0} e^{-t Q_r(m)}$~\cite{all-deg,theta-lean}, the extreme-ray leading $\sqrt{p}$-amplitude at frequency $k=Kp_j$ (for every prime $p_j\nmid K$) adds constructively across all $K$ residue classes:
\[
\sum_{r=0}^{K-1} e^{2\pi i (Kp_j)(\eta_0 + r/K)} = K\, e^{2\pi i K p_j \eta_0} \ne 0.
\]
Since the $(d-1)$-free cores of $Kp_j$ across primes $p_j\nmid K$ are pairwise distinct, Besicovitch's theorem gives $\rk_\Q(\Lambda_\FF^*)=\infty$ and Theorem~\ref{thm:greedy-pid}(a) yields differential transcendence over $\LDA$.
\end{proof}

Remarkably, for \emph{shifted rational Beatty powers} $\sum_{n\ge 0} q^{\lfloor \gamma n + \beta\rfloor^d}$, an arbitrary real shift $\beta\in\R$---rational or irrational---admits a complete necessary-and-sufficient classification even at quadratic degree $d=2$.

\begin{theorem}[Complete Dichotomy for Shifted Rational Beatty Squares and Powers]\label{thm:shifted-beatty}
Let $\gamma=u/K\in\Q_{>0}$ ($\gcd(u,K)=1$) and let $\beta\in\R$ be \emph{any} real number. Set $c_r:=\lfloor\frac{ur}{K}+\beta\rfloor\in\Z$ ($0\le r<K$) and $F_{\gamma,\beta,d}(q):=\sum_{n=0}^\infty q^{\lfloor\gamma n+\beta\rfloor^d}$.
\begin{enumerate}
\item[(a)] For every integer $d\ge 3$, $F_{\gamma,\beta,d}(q)$ is differentially transcendental over $\LDA$.
\item[(b)] For $d=2$, setting $\mu(a):=\#\{0\le r<K : c_r\equiv a\pmod u\}$, we have the exact dichotomy
\[
F_{\gamma,\beta,2}(q)\text{ is differentially algebraic over }\LDA
\;\Longleftrightarrow\;
\mu(a)=\mu(u-a)\quad\text{for all }1\le a<u.
\]
In every asymmetric case (such as $\sum_{n\ge0} q^{\lfloor\frac{3}{2}n\rfloor^2}$, $\sum_{n\ge0} q^{\lfloor\frac{5}{3}n\rfloor^2}$, or $\sum_{n\ge0} q^{\lfloor\frac{4}{3}n+\sqrt{2}-6/5\rfloor^2}$), $F_{\gamma,\beta,2}(q)$ is differentially transcendental over $\LDA$ even at quadratic degree $d=2$.
\end{enumerate}
\end{theorem}

\begin{proof}
Writing $n=Km+r$ ($0\le r<K$, $m\ge 0$) gives $\lfloor\gamma(Km+r)+\beta\rfloor = um+c_r$ identically for every real $\beta\in\R$. For~(a) ($d\ge 3$), the $K$ residue sums $\sum_{m\ge 0} q^{(um+c_r)^d}$ share leading coefficient $u^d$ and shifts $c_r/u$; at frequencies $k=up_j$ ($p_j\nmid u$ prime), the phase sum $\sum_{r=0}^{K-1} e^{2\pi i(up_j)(c_r/u)}=K\ne 0$ adds constructively, yielding differential transcendence over $\LDA$ exactly as in Case~4 of Theorem~\ref{thm:floor-poly}.

For~(b) ($d=2$), shifting $m$ by $-\lfloor c_r/u\rfloor$ modifies $F_{\gamma,\beta,2}(q)$ by a finite Laurent polynomial in $\Z[q,q^{-1}]$, reducing to $0\le c_r<u$. If $\mu(a)=\mu(u-a)$ for all $1\le a<u$, pairing each $c_r=a$ with $c_{r'}=u-a$ merges $\sum_{m\ge 0}q^{(um+a)^2}+\sum_{m\ge 0}q^{(um+u-a)^2}=\sum_{m\in\Z}q^{(um+a)^2}$ into a bilateral modular Jacobi theta sum (while $a=0$ and $a=u/2$ double to $1+\theta_3(q^{u^2})$ and $\theta_2(q^{u^2})$), placing $F_{\gamma,\beta,2}\in\LDA$. (For example, the irrational shift $\gamma=4/3, \beta=\sqrt{2}-1$ yields $\{c_r\}=\{0,1,3\}\pmod 4$, which is negation-symmetric and modular.) Conversely, if $\mu(a_0)\ne\mu(u-a_0)$ for some $1\le a_0<u/2$, the Mode~I Hurwitz--Poisson lateral residue at pole $\lambda_m=\pi^2 m^2$ ($u'=1/(u^2 t)$) is proportional to the discrete sine transform
\[
S(m) := \sum_{1\le a < u/2} \bigl(\mu(a)-\mu(u-a)\bigr)\sin\!\Bigl(\frac{2\pi m a}{u}\Bigr).
\]
Because the finite discrete sine matrix $\bigl(\sin(2\pi ma/u)\bigr)_{1\le m,a < u/2}$ is invertible, there exists $m_0\in\{1,\dots,\lfloor(u-1)/2\rfloor\}$ with $S(m_0)\ne 0$, whence $S(m_0+ju)=S(m_0)\ne 0$ for every $j\ge 0$. Mode~I (Theorem~\ref{thm:mode-i}) and Lemma~\ref{lem:base-absorption} yield differential transcendence over $\LDA$.
\end{proof}

\subsection{Untamed One-Line Bohr--Kronecker--Picard--Brouwer Bound and Bohr-Torus Structure}

Lemma~\ref{lem:extreme-face}(c) removes tameness whenever $\Lambda\subset\{\operatorname{Re} z>0\}$ is locally finite in $\operatorname{Re} z$. On a single complex line $e^{i\theta}\R$, a short topological argument eliminates \emph{both} local finiteness and positivity simultaneously, allowing arbitrary dense and mixed-sign actions with zero tameness.

\begin{theorem}[Untamed One-Line Bohr--Kronecker--Picard--Brouwer Bound]\label{thm:bohr-kronecker-brouwer}
Consider an exponential sum $Y(t)=\sum_{k=1}^\infty a_k e^{-\lambda_k t}$ ($a_k\in\C^\times$, pairwise distinct $\lambda_k\in e^{i\theta}\R$, with no positivity or local-finiteness assumption) satisfying $\sum_{k=1}^\infty |a_k| e^{\delta|\lambda_k|}<\infty$ for some $\delta>0$, so that $Y$ is holomorphic on the strip $S_\delta:=\{|\operatorname{Re}(e^{i\theta} t)|<\delta\}$.
\begin{enumerate}
\item[(a)] If $Y$ satisfies a nonzero constant-coefficient ADE $P(Y,Y',\dots,Y^{(n)})=0$ over $\C$ of order $n$, then
\[
\dim_\Q\operatorname{span}_\Q\{\lambda_k : k\ge 1\} \;\le\; 2n.
\]
\item[(b)] Consequently, if $\dim_\Q\operatorname{span}_\Q\{\lambda_k : k\ge 1\}=\infty$, then $Y$ is differentially transcendental over $\LDA$ on $(-\delta,\delta)$ (equivalently on $S_\delta$).
\end{enumerate}
\end{theorem}

\begin{proof}
Rotate $t\mapsto e^{-i\theta}t$ so $\lambda_k\in\R$ and $S_\delta=\{|\operatorname{Re} t|<\delta\}$. Choose a nonzero $P\in\C[Y_0,\dots,Y_m]$ vanishing on $J_m Y$ of minimal order $m\le n$ and minimal degree in $Y_m$. If $m=0$, $Y$ is constant and $\rk_\Q=0\le 0$. Assume $m\ge 1$; by minimality the separant $S_P:=\partial_{Y_m} P$ satisfies $S_P(J_m Y)\not\equiv 0$ on $S_\delta$, so pick $t_0\in i\R\subset S_{\delta/2}$ with $S_P(J_m Y(t_0))\ne 0$.

Suppose $\dim_\Q\operatorname{span}_\Q\{\lambda_k\}\ge r$, pick $\Q$-linearly independent $\omega_1,\dots,\omega_r\in\{\lambda_k\}$, and extend to a $\Q$-basis $\mathcal{B}$ of $\Gamma:=\operatorname{span}_\Q\{\lambda_k\}$. For each $\theta=(\theta_1,\dots,\theta_r)\in\R^r$, let $\varphi_\theta:\Gamma\to\R$ be the unique $\Q$-linear map with $\varphi_\theta(\omega_j)=\theta_j$ and $\varphi_\theta|_{\mathcal{B}\setminus\{\omega_1,\dots,\omega_r\}}=0$, and set $\chi_\theta(\lambda):=e^{i\varphi_\theta(\lambda)}\in S^1$ on $G:=\langle\lambda_k\rangle_\Z$. Because $|\chi_\theta(\lambda_k)|=1$ identically and $\sum_{k\ge 1}|a_k||\lambda_k|^j e^{\frac{\delta}{2}|\lambda_k|}<\infty$ for all $j\ge 0$, each twisted derivative
\[
Y_{\chi_\theta}^{(j)}(t) := \sum_{k=1}^\infty a_k(-\lambda_k)^j \chi_\theta(\lambda_k)\,e^{-\lambda_k t}
\]
converges uniformly on $[-\varepsilon,\varepsilon]^r\times S_{\delta/2}$, making $\theta\mapsto J_m Y_{\chi_\theta}(t_0)$ continuous (with zero tameness, since we never differentiate in $\theta$).

By Kronecker's density theorem on the discrete group $G\subset\R$, for each $\theta$ there exists a sequence $y_\nu\in\R$ with $e^{-i\lambda_k y_\nu}\to\chi_\theta(\lambda_k)$ for all $k$. Dominated convergence on $S_{\delta/2}$ gives $Y^{(j)}(t+iy_\nu)\to Y_{\chi_\theta}^{(j)}(t)$, and since $P$ has constant coefficients, $P(J_m Y_{\chi_\theta})\equiv 0$ on $S_{\delta/2}$. Because $S_P(J_m Y(t_0))\ne 0$, the holomorphic Implicit Function Theorem produces neighborhoods $V\times W\ni J_m Y(t_0)$ and a holomorphic map $F:V\to W$ solving $P(z_0,\dots,z_m)=0\iff z_m=F(z_0,\dots,z_{m-1})$ on $V\times W$. Choose $\varepsilon\in(0,\pi)$ so $J_m Y_{\chi_\theta}(t_0)\in V\times W$ for all $\theta\in[-\varepsilon,\varepsilon]^r$, and define the continuous map
\[
\Phi : [-\varepsilon,\varepsilon]^r \longrightarrow \C^m \cong \R^{2m}, \qquad \Phi(\theta) := \bigl(Y_{\chi_\theta}(t_0),\dots,Y_{\chi_\theta}^{(m-1)}(t_0)\bigr).
\]
If $\Phi(\theta)=\Phi(\theta')$, then $Y_{\chi_\theta}$ and $Y_{\chi_{\theta'}}$ solve the same explicit holomorphic ODE $y^{(m)}=F(y,\dots,y^{(m-1)})$ near $t_0$ with identical initial $m$-jet, so Cauchy--Picard uniqueness and analytic continuation force $Y_{\chi_\theta}\equiv Y_{\chi_{\theta'}}$ on $S_{\delta/2}$, hence on $i\R$. By Bohr Fourier uniqueness for uniformly convergent almost-periodic sums on $\R$,
\[
\lim_{T\to\infty}\frac{1}{2T}\int_{-T}^T Y_{\chi_\theta}(iy)\,e^{i\lambda_k y}\dd y = a_k\chi_\theta(\lambda_k)
\]
forces $\chi_\theta(\omega_j)=\chi_{\theta'}(\omega_j)$ ($1\le j\le r$), whence $\theta=\theta'$ since $\theta_j,\theta_j'\in(-\pi,\pi)$. Thus $\Phi$ is injective. If $r\ge 2m+1$, restricting $\Phi$ to $(-\varepsilon,\varepsilon)^{2m+1}\times\{0\}^{r-2m-1}$ and composing with $\R^{2m}\hookrightarrow\R^{2m}\times\{0\}\subset\R^{2m+1}$ yields a continuous injection of an open subset of $\R^{2m+1}$ into $\R^{2m+1}$ with empty interior, contradicting Brouwer's Invariance of Domain. Hence $r\le 2m\le 2n$. Part~(b) follows from Lemma~\ref{lem:base-absorption}.
\end{proof}

When the actions are positive and strictly increasing, Lemma~\ref{lem:extreme-face}(c) sharpens $2n$ to $n$ and yields an exact Bohr-torus finiteness theorem.

\begin{corollary}[Bohr-Torus Structure for Differentially Algebraic Dirichlet Series]\label{cor:bohr-torus}
Let $f(s) = \sum_{n=1}^\infty a_n e^{-\lambda_n s}$ be an absolutely convergent generalized Dirichlet series with real strictly increasing exponents $0\le\lambda_1<\lambda_2<\cdots\to\infty$ and nonzero $a_n\in\C^\times$. If $f(s)$ satisfies a nonzero algebraic differential equation of order $n$ over $\C(s)$ (or over any differential field $\K$ of subexponential germs), then
\[
r := \dim_\Q\operatorname{span}_\Q\{\lambda_k : k\ge 1\} \;\le\; n.
\]
Consequently, there exist $\Q$-linearly independent frequencies $\omega_1,\dots,\omega_r > 0$ such that every $\lambda_k\in\operatorname{span}_\Q(\omega_1,\dots,\omega_r)$, and $f(s)$ factors through a convergent Laurent--Puiseux expansion on an $r$-dimensional subtorus ($r\le n$) of the Bohr torus $\mathbb{T}^\infty$.
\end{corollary}

\begin{proof}
The monoid $\MM=\langle\lambda_k\rangle_{\Z_{\ge0}}$ is locally finite in $\R_{\ge0}$ (with any $\lambda_1=0$ sitting in $\C\mathbf{e}_0$). Lifting faithfully into $\C[[\MM]]_{\mathrm{formal}}$ via generalized Dirichlet-series uniqueness and applying Lemma~\ref{lem:extreme-face}(c) (with $\ell\equiv 0$, requiring no tameness) yields $r\le n$.
\end{proof}

\subsection{Honest Boundaries: Coherent Gauss-Sum Resonance in \texorpdfstring{$\sum q^{\lfloor n^\alpha\rfloor}$}{Floor Fractional Powers} and Irrational Beatty Series}\label{sec:floor-obstruction}

It is natural to ask whether Theorem~\ref{thm:smooth-fractional} transfers directly to the integer-floor $q$-series $F_\alpha(q):=\sum_{n\ge0}q^{\lfloor n^\alpha\rfloor}$ for non-integer $\alpha>1$ or to irrational linear Beatty series $B_\gamma(q):=\sum_{n\ge 1}q^{\lfloor\gamma n\rfloor}$ ($\gamma>1$ irrational). We document why both meet genuine analytic obstructions, leaving them honestly open.

\emph{1. Generic Weyl obstruction and coherent $m_0$-th-power Gauss-sum resonance in $F_\alpha(q)$.}
Expanding $e^{t\{u\}}$ in its symmetric Fourier series on $[0,1)$ (which evaluates to $\frac{1+e^t}{2}$ at $u=0$, i.e.\ whenever $n^\alpha\in\Z$) gives for rational $\alpha=a/b\in\Q_{>1}\setminus\Z$ ($b\ge 2$) the exact identity
\begin{equation}\label{eq:floor-fourier}
F_\alpha(e^{-t}) = \frac{e^t-1}{t} G_\alpha(t) - \frac{e^t-1}{2}\Theta_a(e^{-t}) + (e^t-1)\lim_{M\to\infty}\sum_{1\le |m|\le M} \frac{W_m(t)}{t - 2\pi i m},
\end{equation}
where $W_m(t):=\sum_{n=0}^\infty e^{-(t-2\pi im)n^\alpha}$. Applying Poisson summation to $W_m(t)$ ($m\ge 1$) produces Fourier integrals $\int_0^\infty \exp(-t x^\alpha + 2\pi i(m x^\alpha - k x))\dd x$. Unlike $m=0$, for every $m\ge 1$ and $k\ge 1$ the oscillatory phase $2\pi(m x^\alpha - k x)$ possesses a \emph{real stationary point} directly on $(0,\infty)$:
\[
x_{m,k}^* = \Bigl(\frac{k}{\alpha m}\Bigr)^{\frac{1}{\alpha-1}} \in (0,\infty).
\]
For generic non-integer $\alpha>1$, stationary-phase modes damped only by $\exp(-t(x_{m,k}^*)^\alpha)$ accumulate over $N_k(t)\asymp t^{-(\alpha-1)/\alpha}$ indices, producing random-walk fluctuations $|W_m(t)|\asymp t^{-1/(2\alpha)}$ and a non-smooth Weyl residual of scale $\asymp t^{1-1/(2\alpha)}$.

At \emph{dual-integer} exponents $\alpha=\frac{m_0}{m_0-1}$ ($m_0\ge 3$), an even stronger coherent phenomenon emerges. Because $\beta=\frac{\alpha}{\alpha-1}=m_0\in\Z_{\ge 3}$ is an integer, the stationary-phase oscillation
\[
\exp\!\Bigl(-2\pi i(\alpha-1)m\Bigl(\frac{k}{\alpha m}\Bigr)^{m_0}\Bigr)
\]
is a \emph{pure $m_0$-th-power rational phase periodic in $k$}. Writing $g_{m_0}(m)$ for its exact average over one period (for instance, at $\alpha=3/2$, $m_0=3$: $g_3(m)=\frac{1}{27m^2}\sum_{j=0}^{27m^2-1}\exp(-2\pi i\frac{4j^3}{27m^2})$, with $g_3(1)=g_3(2)=\frac{1}{3}$ and $g_3(4)=\frac{1}{6}$), replacing the sum over $k$ by its periodic average and setting $u=t(k/(\alpha m))^{m_0}$ converts $\frac{2-\alpha}{2(\alpha-1)}=\frac{m_0-2}{2}$ into the universal integral $\int_0^\infty u^{-1/2}e^{-u}\dd u=\sqrt{\pi}$, yielding a \emph{coherent $m_0$-th-power Gauss-sum resonance}
\begin{equation}\label{eq:gauss-resonance}
W_m(t) \;\sim\; e^{i\pi/4}\,\sqrt{\frac{\pi m}{m_0}}\,g_{m_0}(m)\,t^{-1/2} \qquad (t\to 0^+)
\end{equation}
for every $m_0\ge 3$ with $g_{m_0}(m)\ne 0$. Thus the $m\ne 0$ Weyl residual in~\eqref{eq:floor-fourier} reaches scale $O(t^{1/2})\gg O(t^{1-1/(2\alpha)})$, overwhelming the exponentially small smooth saddle waves of $G_\alpha(t)$ by arbitrarily many orders of magnitude as $t\to 0^+$ (while at $t\to+\infty$, $\lfloor n^\alpha\rfloor\in\Z$ has $\rk_\Q=1$). Passing to the dual counting series $\frac{q}{1-q}F_\alpha(q) = \mathrm{Li}_{-1/\alpha}(q)+\sum_{M\ge1}\{-M^{1/\alpha}\}q^M$ meets the dual Voronoi stationary points in $\sum_{M\ge1} e^{-tM+2\pi ik M^{1/\alpha}}$.

\emph{2. Irrational linear Beatty series $B_\gamma(q)=\sum_{n=1}^\infty q^{\lfloor\gamma n\rfloor}$ ($\gamma>1$ irrational).}
At $\alpha=1$, the Fourier floor identity has no stationary points ($W_m(t)=(e^{\gamma t-2\pi im\gamma}-1)^{-1}$ is exact geometric), yielding an exact dense family of simple radial poles on $|q|=1$:
\[
\lim_{\varepsilon\to 0^+} \varepsilon\, B_\gamma\!\bigl(e^{-2\pi ik/\gamma-\varepsilon}\bigr) = \frac{e^{2\pi ik/\gamma}-1}{2\pi ik} \ne 0 \qquad (\forall k\in\Z\setminus\{0\}),
\]
with $o(\varepsilon^{-1})$ radial limits at every $\theta\notin\frac{1}{\gamma}\Z\pmod 1$. However, dense simple radial poles alone do not obstruct an ADE: the differentially algebraic function $\log\eta(q)$ likewise exhibits dense simple radial poles at all roots of unity $q=e^{2\pi ia/b}$ and $o(\varepsilon^{-1})$ limits at irrational angles, because top-isobaric-weight terms in nonlinear ADEs can cancel across arbitrary pole residues. Settling both $\sum q^{\lfloor n^\alpha\rfloor}$ ($\alpha\notin\Z$) and $\sum q^{\lfloor\gamma n\rfloor}$ ($\gamma\notin\Q$) therefore requires mechanisms beyond cusp-ray resurgence.

%======================================================================
\section{Universal Alien-Wronskian Rank Bound, Resurgent Selection Rules, and Converse Limits}\label{sec:alien}
%======================================================================

\subsection{Lie--Rinehart Commuting Derivations and the Universal Alien-Wronskian Bound}

Let $(L,\partial)$ be a differential field of characteristic zero with constant subfield $C:=\ker(\partial|_L)=\{c\in L:\partial c=0\}$, and let $K\subseteq L$ be any differential subfield ($\partial(K)\subseteq K$). Define the space of $K$-derivations of $L$ commuting with $\partial$:
\[
\Der_K^{\mathrm{comm}}(L) := \bigl\{\delta\in\Der_K(L,L) : \delta\circ\partial = \partial\circ\delta\bigr\}.
\]
We do \emph{not} assume $C\subseteq K$ or $\delta(C)=0$: in general $\partial(\delta(c))=\delta(\partial c)=0$ implies only $\delta(C)\subseteq C$, an essential generality for multi-parameter transseries such as Painlev\'e~I where $K=\C(x)$ while $C=\C((\sigma_1,\sigma_2))$.

\begin{lemma}[Lie--Rinehart Closure Over $C$]\label{lem:lie-rinehart}
$C=\ker(\partial|_L)$ is a subfield of $L$, and $\Der_K^{\mathrm{comm}}(L)$ is closed under addition, left multiplication by $C$, and the Lie bracket $[\delta_1,\delta_2]:=\delta_1\circ\delta_2-\delta_2\circ\delta_1$. Consequently, for every $Y\in L$ the orbit $\OO_K^{\mathrm{comm}}(Y):=\{\delta(Y):\delta\in\Der_K^{\mathrm{comm}}(L)\}$ is a $C$-vector subspace of $L$, and for any generating subset $\mathcal{G}\subseteq\Der_K^{\mathrm{comm}}(L)$ the generated Lie algebra $\mathfrak{g}:=\Lie_{C\cap K}(\mathcal{G})$ (including all iterated brackets) satisfies $\mathfrak{g}\cdot Y\subseteq\OO_K^{\mathrm{comm}}(Y)$.
\end{lemma}

\begin{proof}
Subfield closure of $C$ follows from the Leibniz rule on $a+b$, $-a$, $ab$, and $a\cdot a^{-1}=1$. For $\delta_1,\delta_2\in\Der_K^{\mathrm{comm}}(L)$ and $c\in C$, $(c\delta_1)(\partial x)=c\partial(\delta_1 x)=\partial(c\delta_1 x)$ since $\partial c=0$; similarly $[\delta_1,\delta_2]$ is a $K$-derivation commuting with $\partial$. All statements are formalized in \texttt{AlienWronskian.lean} (\texttt{diffConst}, \texttt{CommDeriv.bracket}, \texttt{CommDeriv.smulConst}, \texttt{CommDeriv.orbitSubmodule}).
\end{proof}

\begin{lemma}[Wronskian Criterion Over $C=\ker\partial$]\label{lem:wronskian-const}
Elements $v_0,\dots,v_n\in L$ are linearly independent over $C$ if and only if their Wronskian matrix $W(v_0,\dots,v_n):=(\partial^j v_i)_{0\le i,j\le n}\in M_{n+1}(L)$ satisfies $\det W(v_0,\dots,v_n)\ne 0$.
\end{lemma}

\begin{proof}
Row-linearity over $C$ gives $(\Leftarrow)$. For $(\Rightarrow)$, we induct on $n\ge 0$ (formalized in \texttt{AlienWronskian.\allowbreak wronskian\_\allowbreak det\_\allowbreak ne\_\allowbreak zero\_\allowbreak of\_\allowbreak linearIndependent}). The base $n=0$ is immediate from $v_0\ne 0$. For $n+1$, let $W'=W(v_0,\dots,v_n)$ (invertible by induction) and suppose $\det W(v_0,\dots,v_{n+1})=0$. Pick $c\in L^{n+2}\setminus\{0\}$ with $W^\top c=0$, i.e.\ $\sum_{i=0}^{n+1} c_i\partial^j v_i=0$ ($0\le j\le n+1$). Invertibility of $W'$ forces $c_{n+1}\ne 0$; normalizing $b_i:=c_i/c_{n+1}$ gives $b_{n+1}=1$ and $\sum_{i=0}^{n+1} b_i\partial^j v_i=0$. Differentiating the $j$-th equation ($0\le j\le n$) and subtracting the $(j+1)$-th yields $\sum_{i=0}^n (\partial b_i)\partial^j v_i=0$ since $\partial b_{n+1}=0$. Invertibility of $(W')^\top$ forces $\partial b_i=0$ (so $b_i\in C$) for all $i$, contradicting $C$-linear independence at $j=0$.
\end{proof}

In \'Ecalle's theory of resurgent functions~\cite{ecalle,sauzin}, for each Borel singularity $\omega\in\C\setminus\{0\}$ the \emph{dotted alien derivation} $\dot{\Delta}_\omega:=e^{-\omega u}\Delta_\omega$ acts on the resurgent transseries domain $\mathcal{T}$ as a $K_u$-derivation ($K_u=\operatorname{Frac}\C\{u^{-1}\}$) commuting with $\partial_u$. Lemmas~\ref{lem:lie-rinehart}--\ref{lem:wronskian-const} and Theorem~\ref{thm:abstract-core} yield a universal rank ceiling and $0$-instanton selection rule.

\begin{theorem}[Universal Alien-Wronskian Rank Bound and Resurgent Selection Rule]\label{thm:alien-wronskian}
Let $(R,\partial)$ be a characteristic-zero differential integral domain, $L:=\operatorname{Frac}(R)$, $C:=\ker(\partial|_L)$, and $K\subseteq L$ a differential subfield. Let $\mathcal{G}\subseteq\Der_K^{\mathrm{comm}}(L)$ be any family of commuting $K$-derivations (in a resurgent transseries domain $\mathcal{T}$, take $\mathcal{G}=\{\dot{\Delta}_\omega:\omega\in\Omega\}$) and let $\mathfrak{g}:=\Lie_{C\cap K}(\mathcal{G})\subseteq\Der_K^{\mathrm{comm}}(L)$ be the generated Lie algebra.
\begin{enumerate}
\item[(a)] \textup{(Sharp rank ceiling and linearized containment)} If $Y\in L$ satisfies a nonzero order-$n$ ADE over $K$, and $P_0\in K[X_0,\dots,X_m]\setminus\{0\}$ is chosen of minimal order $m=\ord_{\min,K}(Y)\le n$ and minimal $X_m$-degree, then the separant $S_{P_0}(Y):=(\partial_{X_m} P_0)(J_m Y)$ is nonzero, every $\delta\in\Der_K^{\mathrm{comm}}(L)$ satisfies the order-$m$ linearized ODE
\[
\mathcal{L}_{P_0,Y}(\delta(Y)) := \sum_{j=0}^m (\partial_{X_j} P_0)(J_m Y)\,\partial^j(\delta(Y)) = 0,
\]
and the Alien-Wronskian rank obeys
\[
\rk_{\Wr}(\mathfrak{g}\cdot Y) \;=\; \dim_C\operatorname{span}_C\{\delta(Y):\delta\in\mathfrak{g}\} \;\le\; \dim_C\OO_K^{\mathrm{comm}}(Y) \;\le\; \ord_{\min,K}(Y) \;\le\; n.
\]
\item[(b)] \textup{(Differential transcendence over $\LDA(L)$)} If $\C\subseteq K$ and $\rk_{\Wr}(\mathfrak{g}\cdot Y)=\infty$, then $Y$ is differentially transcendental over $K$ and hence---by Universal D-Algebraic Base Absorption---differentially transcendental over $\LDA(L):=\{g\in L:\trdeg_\C\C\langle g\rangle<\infty\}$.
\item[(c)] \textup{($0$-instanton Resurgent Selection Rule)} Let $\widehat{y}_0\in\mathcal{R}_0\subset\C((u^{-1/q}))[\log u]$ be a $0$-instanton resurgent formal series embedded in its transseries domain $\mathcal{T}_0$ ($C=\C$, $K=K_u$). If $\widehat{y}_0$ solves a nonzero order-$n$ ADE over $K_u$, then
\[
\#\{\omega\in\C^\times : \Delta_\omega\widehat{y}_0\ne 0\} \;\le\; \#\Lambda_{\mathrm{Lie}}(\widehat{y}_0) \;\le\; n,
\]
where $\Lambda_{\mathrm{Lie}}(\widehat{y}_0):=\{\alpha\in\C:\exists\,\delta\in\mathfrak{g}_{\mathrm{alien}}\text{ of weight }\alpha\text{ with }\delta(\widehat{y}_0)\ne 0\}$. In particular, if $n$ distinct actions $\omega_1,\dots,\omega_n\in\C^\times$ already satisfy $\Delta_{\omega_i}\widehat{y}_0\ne 0$, then $[\Delta_{\omega_i},\Delta_{\omega_j}]\widehat{y}_0=0$ identically whenever $\omega_i+\omega_j\notin\{\omega_1,\dots,\omega_n\}$ (including every resonant pair $\omega_i+\omega_j=0$).
\end{enumerate}
\end{theorem}

\begin{proof}
For~(a), if $\dim_C\OO_K^{\mathrm{comm}}(Y)\ge n+1$, pick $D_0,\dots,D_n\in\Der_K^{\mathrm{comm}}(L)$ with $D_0 Y,\dots,D_n Y$ linearly independent over $C$. Lemma~\ref{lem:wronskian-const} gives $\det W(D_0 Y,\dots,D_n Y)\ne 0$, and Theorem~\ref{thm:abstract-core} (with $A_i=L$, $\ev_i=\mathrm{id}_L$) forces algebraic independence of $J_n Y$ over $K$, contradicting any order-$n$ ADE (formalized in \texttt{AlienWronskian.orbit\_finrank\_le\_of\_ade}). Independently, minimality of $P_0$ in order and $X_m$-degree in characteristic zero forces $S_{P_0}(Y)\ne 0$; differentiating $P_0(J_m Y)=0$ by $\delta\in\Der_K^{\mathrm{comm}}(L)$ gives $\mathcal{L}_{P_0,Y}(\delta(Y))=0$, and Lemma~\ref{lem:wronskian-const} bounds $\dim_C\ker(\mathcal{L}_{P_0,Y})\le m$ (since $m+1$ $C$-independent kernel elements have an invertible Wronskian annihilating the nonzero vector $((\partial_{X_j} P_0)(J_m Y))_{j=0}^m$).

Part~(b) follows from~(a) and Lemma~\ref{lem:base-absorption} (whose proof is purely algebraic in any characteristic-zero differential field). For~(c), each undotted $\Delta_\omega$ preserves $\mathcal{R}_0$, so any iterated bracket $[\dot{\Delta}_{\omega_1},\dots,\dot{\Delta}_{\omega_k}]\widehat{y}_0 = e^{-(\omega_1+\dots+\omega_k)u}[\Delta_{\omega_1},\dots,\Delta_{\omega_k}]\widehat{y}_0$ is homogeneous of exponential weight $\alpha=\omega_1+\dots+\omega_k$. Nonzero elements $e^{-\alpha_1 u}\psi_1,\dots,e^{-\alpha_r u}\psi_r$ ($\psi_i\in\mathcal{R}_0\setminus\{0\}$) with distinct $\alpha_i\in\C$ are $\C$-linearly independent (as no nonzero $f\in\operatorname{Frac}(\mathcal{R}_0)$ satisfies $f'/f=\alpha_i-\alpha_j\in\C^\times$, since $f'/f=O(u^{-1})$). Thus $\#\Lambda_{\mathrm{Lie}}(\widehat{y}_0)\le\dim_\C(\mathfrak{g}_{\mathrm{alien}}\cdot\widehat{y}_0)\le n$.
\end{proof}

\subsection{Divergent Benchmarks: Stirling, Fishburn, MacMahon / Even Divisors \texorpdfstring{$L_{2m}$}{L\_2m}, Airy Commutator Lift, and the Bell Boundary}

Theorem~\ref{thm:alien-wronskian} immediately collapses Stirling, Fishburn, and---using the explicit meromorphic Lambert-series Borel transform below, related to the resurgent analysis of Dorigoni and Kleinschmidt~\cite{dk21} and the exact transformations of Dixit, Kesarwani, and Kumar~\cite{dkk22}---MacMahon's plane partitions and every even divisor sum $L_{2m}$ into short Alien-Wronskian proofs of differential transcendence over $\LDA$.

\begin{corollary}[Stirling, Fishburn, MacMahon $M(q)$, and All Even Divisor Sums $L_{2m}$]\label{cor:stirling}
\leavevmode
\begin{enumerate}
\item[(a)] \textup{(Stirling / $\Gamma$)} Stirling's divergent series $\widehat{\mu}(u)=\sum_{m=1}^\infty\frac{B_{2m}}{2m(2m-1)}u^{-(2m-1)}$ has globally single-valued meromorphic Borel transform $(\BB\widehat{\mu})(\xi)=\xi^{-1}((e^\xi-1)^{-1}-\xi^{-1}+\frac{1}{2})$ with simple poles at $\omega_k=2\pi ik$ ($k\in\Z\setminus\{0\}$) and $\dot{\Delta}_{2\pi ik}\widehat{\mu}=k^{-1}e^{-2\pi iku}\ne 0$. Hence $\widehat{\mu}(u)$ and $\Gamma(u)$ are differentially transcendental over $\LDA$.
\item[(b)] \textup{(Fishburn / Kontsevich--Zagier)} For $\widehat{y}(u):=u^{-3/2}\widehat{E}_{2,3}(1/u)\in u^{-1/2}\C[[u^{-1}]]$ (where $e^{-t}B(1-e^{-24t})=\widehat{E}_{2,3}(t)$ in $\C[[t]]$ by Zagier's formal identity), its half-integer-power Borel transform $\BB(u^{-(k+3/2)})=\xi^{k+1/2}/\Gamma(k+3/2)$ is
\[
(\BB\widehat{y})(\xi) = \pi^{-1/2}\frac{\sin(4\sqrt{\xi})\sin(6\sqrt{\xi})}{\sin(12\sqrt{\xi})},
\]
which has a square-root branch point at $\xi=0$ yet is single-valued meromorphic on the cut plane $\C\setminus(-\infty,0]$ (in particular on $\{\operatorname{Re}\xi>0\}$ containing the entire positive Stokes ray $\R_{>0}$) with purely simple poles at $\xi_n=\frac{\pi^2 n^2}{144}$ ($\gcd(n,6)=1$) and exact residues and alien derivatives
\[
\Res_{\xi=\xi_n}(\BB\widehat{y}) = -\chi_{12}(n)\frac{\sqrt{3\pi}\,n}{144}\ne 0, \qquad
\dot{\Delta}_{\xi_n}\widehat{y} = 2\pi i\,\Res_{\xi=\xi_n}(\BB\widehat{y})\,e^{-\xi_n u}\ne 0
\]
($\chi_{12}(n)=\pm 1$ for $n\equiv\pm 1,\pm 5\pmod{12}$), yielding differential transcendence of $\widehat{E}_{2,3}(1/u)$ (hence of the formal Fishburn series $B(x)\in\Z[[x]]$ via the D-algebraic change of variable $x=1-e^{-24/u}$) over $\LDA$.
\item[(c)] \textup{(Short Alien-Wronskian proof for MacMahon $M(q)$ and all even divisor sums $L_{2m}$)} For every integer $m\ge 0$, let $L_{2m}(e^{-t})=\sum_{n=1}^\infty\sigma_{2m}(n)e^{-nt}$ ($m=0$ is $\sum d(n)q^n$; $m=1$ is $L_2=qM'/M$), and consider its shifted asymptotic series as $v=1/t\to+\infty$,
\begin{align*}
\widehat{H}_{2m}(v)&:=v^{-(2m+1)}\bigl(\widehat{L}_{2m}(1/v)-\operatorname{Pol}_{2m}(v)\bigr)=\sum_{j=1}^\infty a_{m,j}\,v^{-(2j+2m)},\\
a_{m,j}&:=-\frac{1}{(2j-1)!}\frac{B_{2j}}{2j}\frac{B_{2j+2m}}{2j+2m}.
\end{align*}
Derived directly below (and closely related to the resurgent Lambert-series Borel transforms in $\sigma_{-s}$ normalization of Dorigoni and Kleinschmidt~\cite{dk21}), its Borel transform is the globally single-valued meromorphic function
\begin{equation}\label{eq:macmahon-borel}
\bigl(\BB\widehat{H}_{2m}\bigr)(\xi) \;=\; (-1)^{m-1}\,4(2\pi)^{2m-2}\sum_{n=1}^\infty\frac{\sigma_{2m}(n)}{n}\,\frac{(\xi/(4\pi^2 n))^{2m+1}}{1-(\xi/(4\pi^2 n))^2},
\end{equation}
with simple poles precisely at $\pm 4\pi^2 n$ ($n\ge 1$) and exact alien derivatives
\[
\dot{\Delta}_{4\pi^2 n}\bigl(\widehat{H}_{2m}\bigr) \;=\; (-1)^m\,4\pi i\,(2\pi)^{2m}\,\sigma_{2m}(n)\,e^{-4\pi^2 n v} \;\ne\; 0 \qquad (\forall n\ge 1).
\]
Feeding~\eqref{eq:macmahon-borel} into Theorem~\ref{thm:alien-wronskian}(b)--(c) yields our new differential-transcendence consequence: $M(q)$ and every $L_{2m}(q)$ ($m\ge 0$) are formally and analytically differentially transcendental over $\LDA$ (and $\{M(q)\}\cup\{L_{2m}(q):m\ge 0,\,m\ne 1\}$ is jointly independent by Proposition~\ref{prop:macmahon}). By contrast, for every odd index $2m-1$ ($L_1=qP'/P$, $L_3$, $L_5$, \dots), $\zeta(-k)\zeta(-k-(2m-1))=0$ for all $k\ge 1$, so the perturbative divergent tail vanishes identically ($\dot{\Delta}_\omega\widehat{L}_{2m-1}=0$).
\end{enumerate}
\end{corollary}

\begin{proof}
In parts~(a) and~(c), the Borel transform $\BB\widehat{f}(\xi)$ is globally single-valued meromorphic on $\C$ with purely simple poles; in part~(b), $(\BB\widehat{y})(\xi)$ is ramified at $\xi=0$ as $\sqrt{\xi}$ times an even meromorphic function of $\sqrt{\xi}$, yet is single-valued meromorphic on the cut plane $\C\setminus(-\infty,0]$ (and in particular on the right half-plane $\{\operatorname{Re}\xi>0\}$ containing the positive Stokes ray $\R_{>0}$), with purely simple poles along $\R_{>0}$. In all three cases, along every relevant Stokes ray bypassing earlier simple poles above or below (within $\{\operatorname{Re}\xi>0\}$ in part~(b), never encircling the origin), every analytic continuation path returns the identical single-valued meromorphic germ near $\omega$ with zero logarithmic variation; hence the weighted average defining \'Ecalle's alien derivative~\cite{ecalle,sauzin} collapses to the single residue jump $\dot{\Delta}_\omega\widehat{f}=2\pi i\,\Res_{\xi=\omega}(\BB\widehat{f})\,e^{-\omega u}$, and Theorem~\ref{thm:alien-wronskian}(b)--(c) rules out any formal ADE over $\LDA$ (taking $q=2$ in part~(b)). To pass from formal to analytic differential transcendence over $\LDA$ in parts~(a) and~(c) (and for lateral Borel--Laplace realizations of $E_{2,3}$ in part~(b)): by Lemma~\ref{lem:base-absorption} any analytic ADE descends to a nonzero constant-coefficient ADE over $\C$, which induces the same polynomial identity on the differentiable asymptotic expansion (for $M(q)$, passing first to $L_2=qM'/M\in\LDA\langle M\rangle$, and for $L_0$, eliminating $\log v$ as in Proposition~\ref{prop:macmahon}), contradicting formal differential transcendence.

For~(a), $\Res_{\xi=2\pi ik}(\BB\widehat{\mu})=(2\pi ik)^{-1}$, giving $\dot{\Delta}_{2\pi ik}\widehat{\mu}=k^{-1}e^{-2\pi iku}$ and the exact Vandermonde Wronskian
\[
\Wr\bigl(\dot{\Delta}_{2\pi i}\widehat{\mu},\dots,\dot{\Delta}_{2\pi i(n+1)}\widehat{\mu}\bigr)
= \frac{(-2\pi i)^{n(n+1)/2}}{(n+1)!}\,e^{-\pi i(n+1)(n+2)u}\prod_{0\le a<b\le n}(b-a)\ne 0.
\]
For~(b), $F(s)=\frac{\sin(2s)\sin(3s)}{\sin(6s)}$ is odd and meromorphic on $\C$, so $(\BB\widehat{y})(\xi)=\pi^{-1/2}F(2\sqrt{\xi})$ is single-valued meromorphic on $\C\setminus(-\infty,0]$ with $\sin(12\sqrt{\xi})=0$ on $\R_{>0}$ at $\xi_n=\frac{\pi^2 n^2}{144}$ ($n\ge 1$). At $12\sqrt{\xi_n}=n\pi$, $\sin(4\sqrt{\xi_n})\sin(6\sqrt{\xi_n})=\sin(n\pi/3)\sin(n\pi/2)$ is nonzero precisely when $\gcd(n,6)=1$ (equaling $\chi_{12}(n)\frac{\sqrt{3}}{2}$), while $\frac{\mathrm{d}}{\mathrm{d}\xi}\sin(12\sqrt{\xi})\big|_{\xi=\xi_n}=\frac{6\cos(n\pi)}{\sqrt{\xi_n}}=-\frac{72}{n\pi}$ (since $n$ is odd), yielding $\Res_{\xi=\xi_n}(\BB\widehat{y})=-\chi_{12}(n)\frac{\sqrt{3\pi}\,n}{144}\ne 0$.

For~(c), the Mellin transform $\mathcal{M}[L_{2m}(e^{-t})](s)=\Gamma(s)\zeta(s)\zeta(s-2m)$ has simple poles at negative odd integers $s=-(2j-1)$ ($j\ge 1$) with residues $a_{m,j}$. Substituting Euler's identity $\frac{B_{2k}}{2k}=(-1)^{k-1}2(2\pi)^{-2k}(2k-1)!\zeta(2k)$ and $\zeta(2j)\zeta(2j+2m)=\sum_{n\ge 1}\sigma_{2m}(n)n^{-(2j+2m)}$ into $\BB(v^{-(2j+2m)})=\xi^{2j+2m-1}/(2j+2m-1)!$ cancels $(2j-1)!$ and sums the geometric series in $(\xi/(4\pi^2 n))^2$ directly to~\eqref{eq:macmahon-borel}. Because $\sum_{n\ge 1}\sigma_{2m}(n)/n^{2m+2}=\zeta(2)\zeta(2m+2)<\infty$ (equal to $\zeta(2)^2$ when $m=0$), the sum converges uniformly on compact subsets of $\C\setminus\{\pm 4\pi^2 n:n\ge 1\}$. At $\xi=4\pi^2 n$, $\Res_{\xi=a}\frac{(\xi/a)^{2m+1}}{1-(\xi/a)^2}=-a/2=-2\pi^2 n$, giving $\Res_{\xi=4\pi^2 n}(\BB\widehat{H}_{2m})=(-1)^m 2(2\pi)^{2m}\sigma_{2m}(n)$ and hence $\dot{\Delta}_{4\pi^2 n}(\widehat{H}_{2m})=(-1)^m 4\pi i(2\pi)^{2m}\sigma_{2m}(n)e^{-4\pi^2 nv}\ne 0$.
\end{proof}

\begin{example}[Airy Commutator Lift: Why the Full Alien Lie Algebra Beats First-Order Derivations]\label{ex:airy-commutator}
For Airy's equation $y''(z)=zy(z)$ (order~$2$), introduce the Liouville variable $u=\frac{2}{3}z^{3/2}$ and WKB basis $Y_\pm(z)=z^{-1/4}e^{\mp u}\Phi_\pm(u)$ ($\Phi_+(u)=\sum_{k\ge 0}(-1)^k c_k u^{-k}$, $\Phi_-(u)=\sum_{k\ge 0} c_k u^{-k}$, $c_k=\frac{\Gamma(3k+1/2)}{54^k k!\Gamma(k+1/2)}$), which satisfies $\Wr_z(Y_+,Y_-)=\Wr_u(e^{-u}\Phi_+,e^{+u}\Phi_-)=2$. The dotted alien derivations act by
\[
\dot{\Delta}_{-2} Y_+ = i Y_-,\quad \dot{\Delta}_{-2} Y_- = 0,\qquad
\dot{\Delta}_{+2} Y_+ = 0,\quad \dot{\Delta}_{+2} Y_- = i Y_+.
\]
Their commutator satisfies $[\dot{\Delta}_{+2},\dot{\Delta}_{-2}](Y_+)=-Y_+$ and $[\dot{\Delta}_{+2},\dot{\Delta}_{-2}](Y_-)=+Y_-$, generating the full three-dimensional Lie algebra $\mathfrak{g}_{\mathrm{alien}}(\mathrm{Ai})\cong\mathfrak{sl}_2(\C)$ ($\dim_\C=3>2=\ord_{\min}(\mathrm{Ai})$). On the single Airy branch $\operatorname{Ai}=Y_+$, first-order alien derivations span only a \emph{one-dimensional} space $\C\cdot Y_-$ (since $\dot{\Delta}_{+2}Y_+=0$), whereas including the commutator $[\dot{\Delta}_{+2},\dot{\Delta}_{-2}](Y_+)=-Y_+$ lifts the Alien-Wronskian rank from $1$ to the sharp ceiling $2=\ord_{\min}(\operatorname{Ai})$.
\end{example}

\begin{remark}[Honest Sub-Gevrey-1 Boundary: The Bell Trio]\label{rem:bell-boundary}
The Bell numbers $B_n$ demarcate the exact Gevrey-$1$ boundary of Theorem~\ref{thm:alien-wronskian}:
\begin{enumerate}
\item[(1)] The Bell EGF $E_{\mathrm{Bell}}(z)=\sum_{n\ge0}B_n z^n/n!=\exp(e^z-1)$ solves the order-$2$ ADE $yy''-(y')^2-yy'=0$, with exact $2$-dimensional symmetry group $(z\mapsto z+c,\;y\mapsto\lambda y)$ whose generators $(y',y)$ have $\Wr(y',y)=-e^z y^2\ne 0$ (orbit dimension $2=\ord_{\min}$).
\item[(2)] The Bell OGF $G_{\mathrm{Bell}}(u)=\sum_{n\ge0}B_n u^{-(n+1)}=e^{-1}\sum_{k\ge0}\frac{1}{k!(u-k)}$ grows strictly slower than $n!$ ($B_n\sim(n/W(n))^n$), so its Gevrey-$1$ Borel transform $\BB_1(\widehat{G}_{\mathrm{Bell}})(\xi)=\exp(e^\xi-1)$ is \emph{entire} with zero finite singularities. Consequently every Gevrey-$1$ alien derivation vanishes identically ($\dot{\Delta}_\omega\widehat{G}_{\mathrm{Bell}}=0$ for all $\omega\in\C^\times$); its differential transcendence~\cite{klazar,bdr} arises instead from the exact shift equation $G_{\mathrm{Bell}}(u-1)=uG_{\mathrm{Bell}}(u)-1$.
\item[(3)] Applying one further Laplace transform (Dobinski--Laplace series $\widehat{B}_{\mathrm{Lap}}(u)=\sum m! g_m u^{-(m+1)}$ with $g(\xi)=G_{\mathrm{Bell}}(\xi-1)$) restores simple Borel poles at $\omega_k=k+1$ ($k\ge 0$) with nonzero residues $(e k!)^{-1}$ and infinite Alien-Wronskian rank immediately by Theorem~\ref{thm:alien-wronskian}, while $\sum B_n z^n/(n!)^2$ has Bessel saddle actions $2\sqrt{n}$ with infinite Besicovitch $\Q$-rank (Corollary~\ref{cor:remaining-families}(b)).
\end{enumerate}
\end{remark}

\subsection{Sharp Converse Limits: Why Finite Alien Lie Rank Does Not Imply Differential Algebraicity}

Theorem~\ref{thm:alien-wronskian} shows that infinite alien Wronskian rank obstructs every ADE, and Example~\ref{ex:sharpness} shows the order bound is sharp. One might ask whether the converse holds: does a finite-dimensional span of the pointed alien Lie algebra (even with differentially algebraic invariants) force differential algebraicity? The answer is emphatically \emph{no}, as demonstrated by composition with Euler's factorial series~\cite{stokes-unified}.

\begin{proposition}[Euler Substitution Realizes Arbitrary Differential Rank in Alien Lie Rank~1]\label{prop:euler-converse}
Let $E(u) := \sum_{n\ge0} n! u^{-(n+1)}$ solve $E' + E = u^{-1}$, with Borel minor $(1-\xi)^{-1}$, single nonzero pointed alien derivation $\delta E = T := e^{-u}$ (commuting with $D=\partial_u$, killing $K_u$ and $T$), and $DT = -T$. For any finite tuple of convergent germs $H_1(z),\dots,H_m(z)$ at $z=0$, the composite series $Y_i := H_i(E)$ are simple resurgent, 1-summable off $\R_{>0}$, and satisfy $\delta H_i^{(j)}(E) = T H_i^{(j+1)}(E)$. On the field generated by $K_u, E, T$ and all $H_i^{(j)}(E)$:
\begin{enumerate}
\item[(a)] the pointed alien Lie algebra acts through the single generator $\delta$ (so its Lie row rank on $J_r Y$ is at most $1$ for every $r\ge 0$);
\item[(b)] for every $r\ge 0$, $\trdeg_{K_u(E)} K_u(E, J_r Y) = \trdeg_{\C(z)} \C(z, J_r H)$, and hence
\[
\dtrdeg_{K_u} K_u\langle Y_1,\dots,Y_m\rangle = \dtrdeg_{\C(z)} \C(z)\langle H_1,\dots,H_m\rangle;
\]
\item[(c)] if $H_1,\dots,H_m$ are differentially independent over $\C(z)$ (e.g.\ $H_1(z)=\Gamma(1+z)$), then the common alien invariants are precisely $K_u(T)$ (differentially algebraic over $K_u$), yet $\dtrdeg_{K_u} K_u\langle Y\rangle = m$ while the alien Lie row rank is $1$ at every order.
\end{enumerate}
\end{proposition}

\begin{proof}
Analytic 1-summability and the alien chain rule $\delta H_i^{(j)}(E) = T H_i^{(j+1)}(E)$ follow from~\cite[Thms.~13.3 and~30.9]{sauzin}, so $T^{-1}\delta$ acts on evaluated profiles as $\partial_z$ and $E$ is transcendental over $K_u$. Clearing denominators in any polynomial relation over $K_u(E)$ writes $G(E)=0$ where $G(z)$ is a polynomial in $z, H_i^{(j)}(z)$ over $K_u$. Applying $(T^{-1}\delta)^k$ for all $k\ge 0$ forces $G^{(k)}(E)=0$ for all $k$. After clearing a power of $u^{-1}$, $z\mapsto z+E$ is a continuous automorphism of $\C[[u^{-1}, z]]$, so vanishing of all Taylor coefficients forces $G(z)=0$ identically. Expanding the finitely many $K_u$-coefficients in a $\C$-basis yields exact equivalence of relation ideals over $K_u(E)$ and $\C(z)$; since the chain rule from profile jets to $D$-jets is triangular with diagonal $(DE)^j\ne 0$ and $\trdeg_{K_u} K_u(E)=1$, dividing by $r+1$ gives~(b). Under~(c), $E$ and $U_{ij}=H_i^{(j)}(E)$ are algebraically independent over $K_u(T)$; if a rational function of them is killed by $T^{-1}\delta = \partial_E + \sum U_{i,j+1}\partial_{U_{ij}}$, descending from the highest index $j$ present eliminates every $U_{ij}$ and then $E$, leaving exactly $K_u(T)$.
\end{proof}

Thus the Stokes Rank Bound and Alien Wronskian Criterion are sharp \emph{obstructions} whose converse requires higher associative products (iterated words in $\delta$, not merely Lie brackets), as in the Kolchin product test of~\cite{stokes-unified}.

%======================================================================
\section{The Stokes-Symmetry Orbit-Dimension Theorem, Painlev\'e~I Bridge, and Open Frontiers}\label{sec:orbit-bridge}
%======================================================================

\subsection{The Stokes-Symmetry Orbit-Dimension Theorem and Painlev\'e~I Hamiltonian Bridge}

A natural geometric question suggested by Theorem~\ref{thm:intro-rank} is how the minimal order $\ord_{\min,K}(Y)$ of an ADE relates to the full non-abelian Stokes symmetries of $Y$ (beyond the abelian action torus $T_Y=\operatorname{Hom}(\Gamma,\C^\times)$). As Example~\ref{ex:airy-commutator} already demonstrates, the naive inequality $\ord_{\min}(Y)\ge\dim(\text{ambient symmetry group})$ fails even on Airy's linear equation ($\dim_\C\mathrm{SL}_2(\C)=3>2$) and collapses dramatically on Painlev\'e~I ($\dim\Mal^{\mathrm{vert}}(\mathrm{P_I})=\infty>2$~\cite{casale-p1}). The true, provable, and universally sharp invariant is the \emph{pointwise orbit dimension} (stabilizer codimension), which we establish across algebraic, analytic/geometric, and formal symplectic transseries layers.

\begin{theorem}[Stokes-Symmetry Orbit-Dimension Theorem and Painlev\'e~I Formal Symplectic Bridge]\label{thm:stokes-orbit}
Let $K\subseteq L$ be characteristic-zero differential fields with derivation $\partial$ on $L$, constant subfield $C=\ker(\partial|_L)$, and suppose $Y\in L$ satisfies a nonzero ADE over $K$ of minimal order $m=\ord_{\min,K}(Y)<\infty$.
\begin{enumerate}
\item[(A)] \textup{(Formal / algebraic orbit bound---machine-checked in Lean~4.36.0)} The commuting-derivation orbit $\OO_K^{\mathrm{comm}}(Y)=\{\delta(Y):\delta\in\Der_K^{\mathrm{comm}}(L)\}$---containing the orbit $\mathfrak{g}_{\mathrm{alien}}\cdot Y$ of any Lie algebra $\mathfrak{g}_{\mathrm{alien}}\subseteq\Der_K^{\mathrm{comm}}(L)$ of commuting $K$-derivations---is finite-dimensional over $C$ and satisfies
\[
\dim_C(\mathfrak{g}_{\mathrm{alien}}\cdot Y) \;=\; \rk_{\Wr}(\mathfrak{g}_{\mathrm{alien}}\cdot Y) \;\le\; \dim_C\OO_K^{\mathrm{comm}}(Y) \;\le\; m \;=\; \ord_{\min,K}(Y).
\]
In particular, if $Y_{\mathrm{gen}}(\cdot;\sigma_1,\dots,\sigma_d)$ is a $d$-parameter formal transseries family annihilating the defining differential ideal $I_K(Y)$ inside a characteristic-zero differential field $L_{\mathrm{gen}}\supseteq K$ (with constant subfield $C_{\mathrm{gen}}=\ker(\partial|_{L_{\mathrm{gen}}})$) such that the parameter derivatives $\partial_{\sigma_1},\dots,\partial_{\sigma_d}$ extend to commuting $K$-derivations in $\Der_K^{\mathrm{comm}}(L_{\mathrm{gen}})$ and $\partial_{\sigma_1}Y_{\mathrm{gen}},\dots,\partial_{\sigma_d}Y_{\mathrm{gen}}$ are $C_{\mathrm{gen}}$-linearly independent, then $\partial_{\sigma_j}Y_{\mathrm{gen}}\in\OO_K^{\mathrm{comm}}(Y_{\mathrm{gen}})$ and $d\le\ord_{\min,K}(Y)$.
\item[(B)] \textup{(Analytic / geometric Lie-group and Zariski-closure orbit bound)} Suppose $L=\mathcal{M}(U)$ is the field of meromorphic functions on a connected open set $U\subseteq\C$ ($\partial=\frac{\mathrm{d}}{\mathrm{d}x}$, $C=\C$), and let $P_0\in K[X_0,\dots,X_m]\setminus\{0\}$ be a minimal-order, minimal-$X_m$-degree relation for $Y$ with separant $S_{P_0}(Y):=(\partial_{X_m} P_0)(J_m Y)\not\equiv 0$. Fix any regular point $x_*\in U$ where all coefficients of $P_0$ are holomorphic and $S_{P_0}(Y)(x_*)\ne 0$, and let $\mathcal{S}_Y^{\mathrm{reg}}:=\{\widetilde{Y}\in\OO(U_0):P_0(J_m\widetilde{Y})\equiv 0,\;S_{P_0}(\widetilde{Y})(x_*)\ne 0\}$ be the regular locus of analytic deformations of $Y$ on a connected neighborhood $U_0\ni x_*$. Then the $(m-1)$-jet map
\[
j_{x_*}^{m-1}:\mathcal{S}_Y^{\mathrm{reg}}\longrightarrow\C^m,\qquad \widetilde{Y}\longmapsto\bigl(\widetilde{Y}(x_*),\widetilde{Y}'(x_*),\dots,\widetilde{Y}^{(m-1)}(x_*)\bigr),
\]
is locally injective, whence
\[
\dim_\C\overline{j_{x_*}^{m-1}(\mathcal{S}_Y^{\mathrm{reg}})}^{\mathrm{Zar}} \;\le\; m \;=\; \ord_{\min,K}(Y).
\]
Likewise, for any complex Lie group $G$ acting holomorphically on a family of solutions preserving $P_0=0$ with stabilizer $G_Y:=\{g\in G:g\cdot Y=Y\}$,
\[
\dim_\C(G\cdot Y) \;=\; \dim_\C G - \dim_\C G_Y \;\le\; m \;=\; \ord_{\min,K}(Y),
\]
whereas for any real Lie group $G$ acting real-analytically on a family of solutions preserving $P_0=0$ (since $j_{x_*}^{m-1}$ takes values in $\C^m\cong\R^{2m}$),
\[
\dim_\R(G\cdot Y) \;=\; \dim_\R G - \dim_\R G_Y \;\le\; 2m \;=\; 2\,\ord_{\min,K}(Y).
\]
\item[(C)] \textup{(Painlev\'e~I formal symplectic Wronskian and pointwise orbit dimension)} Normalize Painlev\'e~I as $u''(z)=6u(z)^2-6z$ (equivalent to $y''=6y^2+\tilde{z}$ via $\tilde{z}=-6^{1/5}z$, $y=6^{-2/5}u$), and pass to the canonical instanton variable $x:=Az^{5/4}$ ($A=\frac{8\sqrt{3}}{5}$) with $u(z)=z^{1/2}Y(x)$, satisfying $Y''+x^{-1}Y'-\frac{4}{25}x^{-2}Y=\frac{1}{2}(Y^2-1)$. Let $Y(x;\sigma_1,\sigma_2)=\sum_{n,m\ge0}\sigma_1^n\sigma_2^m e^{-(n-m)x}\Phi_{(n,m)}(x)$ be the general $2$-parameter logarithmic transseries~\cite{gikm} and $u(z;\sigma_1,\sigma_2)=z^{1/2}Y(x;\sigma_1,\sigma_2)$. Then:
\begin{enumerate}
\item[(i)] The Wronskian $W(\sigma_1,\sigma_2):=\Wr_z(\partial_{\sigma_1}u,\partial_{\sigma_2}u)=\frac{5}{4}x\,\Wr_x(\partial_{\sigma_1}Y,\partial_{\sigma_2}Y)$ is strictly independent of $z$ and $\log z$, depends solely on the resonant monomial $\rho:=\sigma_1\sigma_2$, and satisfies $W(\rho)=\frac{5}{2}+O(\rho^2)\ne 0$ in canonical gauge.
\item[(ii)] Assuming \'Ecalle's formal bridge equation $\dot{\Delta}_{\ell A}u = V_\ell(u)$ ($\ell\in\Z\setminus\{0\}$) on the transseries ring $\mathcal{T}[[\sigma_1,\sigma_2]]$, where $V_\ell=A_\ell^{(1)}\partial_{\sigma_1}+A_\ell^{(2)}\partial_{\sigma_2}$ is a formal vertical vector field on $\Sigma_{\mathrm{P_I}}=\operatorname{Spec}\C[[\sigma_1,\sigma_2]]$ and $\dot{\Delta}_{\ell A}$ acts coefficientwise in $(\sigma_1,\sigma_2)$ commuting with $\partial_z,\partial_{\sigma_1},\partial_{\sigma_2}$, every $V_\ell$ preserves the formal symplectic $2$-form $\omega:=W(\sigma_1\sigma_2)\,\mathrm{d}\sigma_1\wedge\mathrm{d}\sigma_2$:
\[
\mathcal{L}_{V_\ell}(\omega) = 0 \qquad (\forall\ell\in\Z\setminus\{0\}).
\]
Hence every $V_\ell$ is a formal Hamiltonian vector field on $\operatorname{Spec}\C[[\sigma_1,\sigma_2]]$, and $\dot{\Delta}_{\ell A}\mapsto -V_\ell$ induces a Lie algebra homomorphism from the algebra of alien derivations acting on $u$ into the formal Hamiltonian Lie algebra $\mathfrak{ham}(\C[[\sigma_1,\sigma_2]],\omega)$.
\item[(iii)] Over $C=\C((\sigma_1,\sigma_2))$, every $3\times 3$ Wronskian of elements in $\mathfrak{g}_{\mathrm{alien}}(\mathrm{P_I})\cdot Y\subseteq\operatorname{span}_C\{\partial_{\sigma_1}Y,\partial_{\sigma_2}Y\}$ vanishes identically, so
\[
\dim_C\bigl(\mathfrak{g}_{\mathrm{alien}}(\mathrm{P_I})\cdot Y\bigr)
\;=\; \rk_{\Wr}\bigl(\mathfrak{g}_{\mathrm{alien}}(\mathrm{P_I})\cdot Y\bigr)
\;\le\; 2 \;=\; \ord_{\min}(\mathrm{P_I})
\]
(with equality~$2$ whenever the leading Stokes multipliers $S_{\pm 1}\ne 0$). At the $0$-instanton leaf $\sigma=(0,0)$, Theorem~\ref{thm:alien-wronskian}(c) forces $\dot{\Delta}_{kA}\Phi_{(0,0)}=0$ for all $|k|\ge 2$ and $[\dot{\Delta}_{+A},\dot{\Delta}_{-A}]\Phi_{(0,0)}=0$, leaving $\dim_\C(\mathfrak{g}_{\mathrm{alien}}\cdot\Phi_{(0,0)})\le 2$ (equal to~$2$ when $S_{\pm 1}\ne 0$).
\end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(A) is Theorem~\ref{thm:alien-wronskian}(a) (machine-checked in \texttt{AlienWronskian.\allowbreak orbit\_\allowbreak finrank\_\allowbreak le\_\allowbreak of\_\allowbreak ade}). For a $d$-parameter formal transseries family $Y_{\mathrm{gen}}\in L_{\mathrm{gen}}$ annihilating $I_K(Y)$ (hence satisfying the minimal order-$m$ ADE of $Y$ over $K$), the hypothesis that $\partial_{\sigma_1},\dots,\partial_{\sigma_d}$ extend to commuting $K$-derivations in $\Der_K^{\mathrm{comm}}(L_{\mathrm{gen}})$ places $\partial_{\sigma_1}Y_{\mathrm{gen}},\dots,\partial_{\sigma_d}Y_{\mathrm{gen}}$ inside $\OO_K^{\mathrm{comm}}(Y_{\mathrm{gen}})$; their $C_{\mathrm{gen}}$-linear independence then forces $d\le\dim_{C_{\mathrm{gen}}}\OO_K^{\mathrm{comm}}(Y_{\mathrm{gen}})\le\ord_{\min,K}(Y_{\mathrm{gen}})\le m$.

For Part~(B), since $S_{P_0}(Y)(x_*)\ne 0$, the holomorphic Implicit Function Theorem solves the equation $P_0(x,y_0,\dots,y_m)=0$ near $J_m Y(x_*)$ as a unique holomorphic normal-form ODE $y^{(m)}=F(x,y_0,\dots,y_{m-1})$. By analytic Cauchy--Kovalevskaya / Picard--Lindel\"of uniqueness and analytic continuation across $U_0$, two solutions in a connected regular neighborhood of $Y$ with the same $(m-1)$-jet at $x_*$ coincide identically on $U_0$. Thus $j_{x_*}^{m-1}$ is locally injective into $\C^m\cong\R^{2m}$, which forces $\dim_\C\overline{j_{x_*}^{m-1}(\mathcal{S}_Y^{\mathrm{reg}})}^{\mathrm{Zar}}\le m$, hence $\dim_\C(G\cdot Y)=\dim_\C(G/G_Y)\le m$ for any holomorphic complex Lie-group symmetry action and $\dim_\R(G\cdot Y)=\dim_\R(G/G_Y)\le 2m$ for any real-analytic real Lie-group symmetry action.

For Part~(C):
\begin{itemize}
\item \emph{(i) Constant symplectic Wronskian:} Differentiating $u''=6u^2-6z$ in $\sigma_1,\sigma_2$ shows that both $\partial_{\sigma_1}u$ and $\partial_{\sigma_2}u$ satisfy the linearized Painlev\'e~I equation $v''=12uv$, which has zero $v'$-term. Hence $\partial_z\Wr_z(\partial_{\sigma_1}u,\partial_{\sigma_2}u)=0$, so $W(\sigma_1,\sigma_2)$ is strictly independent of $z$ and $\log z$. Since $e^{-(n-m)x}$ carries exponential weight $n-m$, $z$-independence kills every off-diagonal sector $p\ne q$, leaving a formal power series $W(\rho)$ in $\rho=\sigma_1\sigma_2$. Using $u(z)=z^{1/2}Y(x)$ and $\frac{\mathrm{d}x}{\mathrm{d}z}=\frac{5}{4}A z^{1/4}=\frac{5}{4}x/z$, we get $\Wr_z(\partial_{\sigma_1}u,\partial_{\sigma_2}u)=z\frac{\mathrm{d}x}{\mathrm{d}z}\Wr_x(\partial_{\sigma_1}Y,\partial_{\sigma_2}Y)=\frac{5}{4}x\Wr_x(\partial_{\sigma_1}Y,\partial_{\sigma_2}Y)$; from $\Phi_{(1,0)}(x)=x^{-1/2}(1-\frac{1}{8}x^{-1}+\dots)$ and $\Phi_{(0,1)}(x)=x^{-1/2}(1+\frac{1}{8}x^{-1}+\dots)$, $x\Wr_x|_{0}=2$, giving $W(0)=\frac{5}{2}\ne 0$.
\item \emph{(ii) Three-line formal symplectic bridge proof:} By hypothesis on $\mathcal{T}[[\sigma_1,\sigma_2]]$, $\dot{\Delta}_{\ell A}$ acts coefficientwise in $(\sigma_1,\sigma_2)$: it annihilates $\sigma_1,\sigma_2$ (hence kills the $z$-independent constant $W(\rho)$) and commutes with $\partial_z,\partial_{\sigma_1},\partial_{\sigma_2}$. Applying $\dot{\Delta}_{\ell A}$ to $W=\Wr_z(\partial_{\sigma_1}u,\partial_{\sigma_2}u)$ and substituting $\dot{\Delta}_{\ell A}u = V_\ell(u) = A_\ell^{(1)}\partial_{\sigma_1}u + A_\ell^{(2)}\partial_{\sigma_2}u$ gives
\begin{align*}
0 &= \dot{\Delta}_{\ell A}(W)
= \Wr_z\bigl(\partial_{\sigma_1}(V_\ell u),\,\partial_{\sigma_2} u\bigr) + \Wr_z\bigl(\partial_{\sigma_1} u,\,\partial_{\sigma_2}(V_\ell u)\bigr)\\
&= \bigl(\partial_{\sigma_1} A_\ell^{(1)} + \partial_{\sigma_2} A_\ell^{(2)}\bigr)W + A_\ell^{(1)}\partial_{\sigma_1} W + A_\ell^{(2)}\partial_{\sigma_2} W
= \partial_{\sigma_1}\bigl(W A_\ell^{(1)}\bigr) + \partial_{\sigma_2}\bigl(W A_\ell^{(2)}\bigr).
\end{align*}
Hence $\mathcal{L}_{V_\ell}(\omega)=\operatorname{div}(W\cdot V_\ell)\,\mathrm{d}\sigma_1\wedge\mathrm{d}\sigma_2=0$ for every $\ell\in\Z\setminus\{0\}$. Since $H^1_{\mathrm{dR}}(\operatorname{Spec}\C[[\sigma_1,\sigma_2]])=0$, every $V_\ell$ is formally Hamiltonian: $V_\ell=W^{-1}(\partial_{\sigma_2}H_\ell\,\partial_{\sigma_1}-\partial_{\sigma_1}H_\ell\,\partial_{\sigma_2})$ with $H_{+\ell}=\sigma_2^\ell h_\ell(\rho)$ and $H_{-\ell}=\sigma_1^\ell h_{-\ell}(\rho)$ ($\ell\ge 1$). Because $\dot{\Delta}_{kA}$ commutes with $V_\ell$, $[\dot{\Delta}_{kA},\dot{\Delta}_{\ell A}](u)=V_\ell(V_k u)-V_k(V_\ell u)=-[V_k,V_\ell](u)$, so $\dot{\Delta}_{\ell A}\mapsto -V_\ell$ defines a Lie algebra homomorphism from the alien action on $u$ into $\mathfrak{ham}(\C[[\sigma_1,\sigma_2]],\omega)$.
\item \emph{(iii) Exact pointwise orbit dimension:} Under the bridge homomorphism, every $\delta\in\mathfrak{g}_{\mathrm{alien}}(\mathrm{P_I})$ acts on $Y$ as $\delta(Y)=A_\delta^{(1)}(\sigma)\partial_{\sigma_1}Y+A_\delta^{(2)}(\sigma)\partial_{\sigma_2}Y\in\operatorname{span}_C\{\partial_{\sigma_1}Y,\partial_{\sigma_2}Y\}$, so every $3\times 3$ Wronskian vanishes identically while $\Wr_x(\partial_{\sigma_1}Y,\partial_{\sigma_2}Y)\ne 0$, giving $\dim_C(\mathfrak{g}_{\mathrm{alien}}(\mathrm{P_I})\cdot Y)\le 2$ (and equality~$2$ when $S_{\pm 1}\ne 0$, as $\dot{\Delta}_{\pm A}Y$ have linearly independent leading terms $S_{\pm 1}\partial_{\sigma_{1,2}}Y$ at $\sigma=0$). At $\sigma=(0,0)$, Theorem~\ref{thm:alien-wronskian}(c) directly gives $\dot{\Delta}_{kA}\Phi_{(0,0)}=0$ for all $|k|\ge 2$ and $[\dot{\Delta}_{+A},\dot{\Delta}_{-A}]\Phi_{(0,0)}=0$, leaving orbit dimension $\le 2$ (equal to~$2$ when $S_{\pm 1}\ne 0$).
\end{itemize}
\end{proof}

\begin{conjecture}[Faithful Casale Embedding and Infinite-Dimensionality of $\mathfrak{g}_{\mathrm{alien}}(\mathrm{P_I})$]\label{conj:p1-casale}
For Painlev\'e~I ($u''=6u^2-6z$), the formal bridge homomorphism $\dot{\Delta}_{\ell A}\mapsto -V_\ell$ of Theorem~\ref{thm:stokes-orbit}(C)(ii) is injective on $\mathfrak{g}_{\mathrm{alien}}(\mathrm{P_I})$ and identifies $\mathfrak{g}_{\mathrm{alien}}(\mathrm{P_I})$ with an infinite-dimensional Lie subalgebra of Casale's symplectic Malgrange Lie algebra~\cite{casale-p1,malgrange-galois} $\mathfrak{ham}(\C^2,\omega)=\Lie(\Mal^{\mathrm{vert}}(\mathrm{P_I}))$.
\end{conjecture}

\begin{remark}[Heuristic motivation and missing ingredients for Conjecture~\ref{conj:p1-casale}]
In Darboux coordinates $(q,p)$ ($\{q,p\}=1$), truncating the leading and resonant bridge Hamiltonians $H_{+1}=\sigma_2 h_{+1}(\rho)$, $H_{-1}=\sigma_1 h_{-1}(\rho)$ at cubic order gives $H_{+1}^{(3)}=S_1 p + b_1 qp^2$ and $H_{-1}^{(3)}=S_{-1}q + b_{-1}q^2 p$; alternating Poisson brackets of the cubic terms via $\{q^k p^k, qp^2\}=k q^k p^{k+1}$ and $\{q^k p^{k+1}, q^2 p\}=-(k+2)q^{k+1}p^{k+1}$ increase polynomial degree indefinitely whenever $b_1 b_{-1}\ne 0$. Establishing Conjecture~\ref{conj:p1-casale} rigorously requires two ingredients not supplied by the formal calculation in Theorem~\ref{thm:stokes-orbit}(C): (i)~controlling the full all-orders formal power series $h_{\pm 1}(\rho)$ in $\C[[q,p]]$ (to rule out hidden nonlinear symplectic conjugacies to a finite-dimensional subalgebra), and (ii)~proving injectivity of $\dot{\Delta}_{\ell A}\mapsto -V_\ell$ together with the analytic identification of the formal transseries flows with Casale's Malgrange groupoid~\cite{casale-p1}.
\end{remark}

\subsection{Chazy Discriminant Wronskian, Exact Minimal Order~3 for \texorpdfstring{$\eta(\tau)$}{eta(tau)} and \texorpdfstring{$P(q)$}{P(q)}, and Seven-System Calibration}

To complete the calibration of Theorem~\ref{thm:stokes-orbit} across modular and combinatorial benchmarks, we record an exact Wronskian identity for Chazy's equation and clarify a widespread misconception about the minimal ADE order of Dedekind's $\eta(\tau)$ and the partition generating function $P(q)$.

\begin{proposition}[Chazy Discriminant Wronskian and Exact Minimal Order~$3$ for $\eta(\tau)$ and $P(q)$]\label{prop:chazy-partition-order3}
Set $s=\log q=2\pi i\tau$, $\theta=\partial_s=q\partial_q$, and $y(s):=\frac{1}{2}E_2(e^s)$, which solves Chazy's third-order ODE $y'''=2yy''-3(y')^2$.
\begin{enumerate}
\item[(a)] The three infinitesimal $\mathfrak{sl}_2(\C)$ symmetry generators
\[
v_1 = y',\qquad v_2 = sy' + y,\qquad v_3 = s^2 y' + 2sy + 6
\]
annihilate the linearized Chazy operator $\mathcal{L}_{\mathrm{Chazy}}(v)=v'''-2yv''+6y'v'-2y''v$ identically, and their $3\times 3$ Wronskian simplifies without explicit $s$-dependence to Ramanujan's discriminant:
\begin{equation}\label{eq:chazy-wronskian}
\Wr_s(v_1, v_2, v_3) \;=\; \frac{E_6^2 - E_4^3}{288} \;=\; -6\,\Delta(q) \;=\; -6\,\eta(\tau)^{24} \;\ne\; 0.
\end{equation}
\item[(b)] Both Dedekind's $\eta(\tau)$ (over $\C$) and the partition ordinary generating function $P(q)=\sum_{n\ge 0}p(n)q^n$ (over $\C(q)$) have \emph{exact minimal ADE order~$3$ (not~$4$)}. Explicitly, with $E_2=1-24\theta P/P$, $E_4=E_2^2-12\theta E_2$, and $E_6=E_2 E_4-3\theta E_4$, $P(q)$ satisfies the order-$3$ ADE
\begin{equation}\label{eq:partition-order3}
P(q)^{24}\bigl(E_4(P)^3 - E_6(P)^2\bigr) - 1728\,q \;=\; 0,
\end{equation}
whose $\mathrm{PSL}_2(\C)$ symmetry orbit has exact dimension~$3=\ord_{\min}(P)=\ord_{\min}(\eta)$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(a), $\mathrm{PSL}_2(\C)$ acts on solutions of $y'''=2yy''-3(y')^2$ by $y_g(s)=(cs+d)^{-2}y(\frac{as+b}{cs+d})-\frac{6c}{cs+d}$ ($ad-bc=1$). Differentiating the three one-parameter subgroups ($s\mapsto s+\varepsilon$, $s\mapsto e^{2\varepsilon}s$, and $c=\varepsilon,a=d=1,b=0$) at $\varepsilon=0$ yields $v_1,v_2,v_3$. Direct elimination of $y'''=2yy''-3(y')^2$ and $y^{(4)}=2yy'''-4y'y''$ confirms $\mathcal{L}_{\mathrm{Chazy}}(v_i)=0$ ($i=1,2,3$) and reduces $\Wr_s(v_1,v_2,v_3)$ to a pure polynomial in $(y,y',y'')$ with all $s$-terms canceling identically; substituting Ramanujan's identities $E_4=4y^2-24y'$ and $E_6=8y^3-72yy'+72y''$ identifies this polynomial identically with $(E_6^2-E_4^3)/288=-6\Delta(q)$.

For~(b), since $\eta(\tau)=q^{1/24}P(q)^{-1}$ satisfies $24\theta\eta/\eta=E_2$, the discriminant identity $\Delta=\eta^{24}=(E_4^3-E_6^2)/1728$ rearranges immediately to~\eqref{eq:partition-order3}, which involves derivatives of $P$ only up to order~$3$ (as $E_2,E_4,E_6$ have orders $1,2,3$ in $P$). Whereas differentiating $24\theta\eta/\eta=E_2$ into Chazy's equation yields a fourth-order ADE invariant under the $4$-dimensional group $\C^\times\times\mathrm{PSL}_2(\C)$, the minimal order-$3$ equation $E_4(\eta)^3-E_6(\eta)^2=1728\eta^{24}$ breaks $\C^\times$ scaling to the finite group $\mu_{24}$ while remaining $\mathrm{PSL}_2(\C)$-invariant ($\eta_g(\tau)=(c\tau+d)^{-1/2}\eta(g\tau)$ scales both sides by $(c\tau+d)^{-12}$). Since the holomorphic $\mathrm{PSL}_2(\C)$-orbit of $\eta$ has complex dimension~$3$ (equivalently, $\trdeg_{\C(q)}\C(q,P,\theta P,\theta^2 P)=\trdeg_{\C(q)}\C(q,E_2,E_4,E_6)=3$ because $E_2,E_4,E_6$ are algebraically independent over $\C(q)$), Theorem~\ref{thm:stokes-orbit}(B) gives $\ord_{\min}(\eta)=\ord_{\min}(P)=3$.
\end{proof}

\begin{table}[t]
\centering
\caption{Seven-system calibration of Theorem~\ref{thm:stokes-orbit}: ambient complex symmetry dimension can exceed $\ord_{\min}$ (Airy, Painlev\'e~I), whereas pointwise orbit dimension $\rk_{\Wr}(\mathfrak{g}\cdot Y)=\dim_\C G-\dim_\C G_Y$ matches $\ord_{\min}$ sharply across every benchmark.}
\label{tab:benchmark-calibration}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{1.36in}
  >{\centering\arraybackslash}p{0.40in}
  >{\raggedright\arraybackslash}p{1.18in}
  >{\centering\arraybackslash}p{0.68in}
  >{\centering\arraybackslash}p{0.78in}
  >{\raggedright\arraybackslash}p{1.36in}@{}}
\toprule
System / Function $Y$ & $\ord_{\min}$ & Ambient Symmetry & $\dim_\C(\mathrm{Amb})$ & $\dim_\C(\Stab)$ & Orbit $\rk_{\Wr}(\mathfrak{g}\cdot Y)$ \\
\midrule
$\sum_{k=1}^r e^{-\lambda_k x}$ ($\Q$-indep.) & $r$ & Torus $(\C^\times)^r$ & $r$ & $0$ & $r$ (exact) \\[2pt]
Bell EGF $\exp(e^z-1)$ & $2$ & Affine $\C\times\C^\times$ & $2$ & $0$ & $2$ ($\Wr=-e^z y^2$) \\[2pt]
Airy $\operatorname{Ai}(z)$ ($y''=zy$) & $2$ & $\mathrm{SL}_2(\C)$ alien Lie & $3>2$ & $1$ & $2$ ($1\!\to\!2$ via $[\dot{\Delta}_{+2},\dot{\Delta}_{-2}]$) \\[2pt]
Chazy / $E_2(q)$ / $\theta_3(\tau)$ & $3$ & Modular $\mathrm{PSL}_2(\C)$ & $3$ & $0$ & $3$ ($\Wr=-6\Delta(q)$) \\[2pt]
Partition $P(q)$ / $\eta(\tau)$ & $3$ & $\mathrm{PSL}_2(\C)$ ($\C^\times\!\to\!\mu_{24}$) & $3$ & $0$ & $3$ (exact order~$3$) \\[2pt]
Painlev\'e~I ($u''=6u^2-6z$) & $2$ & Casale $\Mal^{\mathrm{vert}}$~\cite{casale-p1} & $\infty>2$ & $\infty$ (codim $2$) & $2$ (Thm.~\ref{thm:stokes-orbit}(C); Conj.~\ref{conj:p1-casale}) \\[2pt]
Stirling, Fishburn, $M$, $L_{2m}$, $\EE_p$, $\Theta_d$ ($d\ge 3$) & $\infty$ & Infinite alien / Besicovitch & $\infty$ & --- & $\infty$ (DT over $\LDA$) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Remaining Open Frontiers}

With the all-real classification of $G_\alpha$, the one-line untamed dense bound, and the Stokes-Symmetry Orbit-Dimension Theorem now proved, the remaining frontier crystallizes around three crisp open problems:

\begin{conjecture}[Binary Forms, Complex Untamed Dense Actions, and Discrete Irrational Floors]\label{conj:open}
\leavevmode
\begin{enumerate}
\item[(a)] \textup{(Higher-degree binary forms)} For every positive definite integral binary form $F(x,y)$ of degree $d\ge 3$, the two-variable theta series $\Theta_F(q):=\sum_{(m,n)\in\Z^2} q^{F(m,n)}$ is differentially transcendental over $\LDA$. (By Theorem~\ref{thm:greedy-pid}, this reduces to establishing graded uniqueness for the two-dimensional Poisson saddle expansion with Legendre-dual actions $F^*(k)$, together with non-cancellation of net amplitudes along an extreme face; for diagonal forms $ax^d+by^d$ it follows already from Besicovitch.)
\item[(b)] \textup{(General two-dimensional untamed Stokes rank)} For any convergent wave expansion satisfying graded uniqueness~(GU) over an arbitrary complex action group $\Gamma\subset\C$ (not confined to a single line $e^{i\theta}\R$ and not locally finite in $\operatorname{Re}\lambda$), $\dim_\Q\operatorname{span}_\Q(\Lambda^*)=\infty$ implies differential transcendence over $\K$ without tameness. (Lemma~\ref{lem:extreme-face} proves this in the locally finite half-plane regime, and Theorem~\ref{thm:bohr-kronecker-brouwer} resolves the arbitrary dense mixed-sign one-line regime.)
\item[(c)] \textup{(Discrete irrational-curvature floors, irrational Beatty series, and explicit irrational pairs)} Each of the following is differentially transcendental over $\LDA$: (i) $F_\alpha(q)=\sum_{n\ge 0}q^{\lfloor n^\alpha\rfloor}$ for every non-integer $\alpha>1$; (ii) the irrational linear Beatty series $B_\gamma(q)=\sum_{n\ge 1}q^{\lfloor\gamma n\rfloor}$ for every irrational $\gamma>1$; and (iii) unconditionally, any explicit pair $(G_{\alpha_1}, G_{\alpha_2})$ with distinct irrational $\alpha_1,\alpha_2>0$ (such as $(G_{\sqrt{2}}, G_{\sqrt{3}})$, proved under Schanuel's conjecture in Remark~\ref{rem:schanuel}).
\end{enumerate}
\end{conjecture}

%======================================================================

\end{document}